\documentclass[10pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=0.9in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{enumitem,needspace}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}
\usepackage{xcolor}
\usepackage[pagebackref,colorlinks=true,linkcolor=magenta!75!black,
            citecolor=violet,urlcolor=blue!65!black]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{introtheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\cF}{\mathcal F}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\OO}{\mathrm O}
\newcommand{\UU}{\mathrm U}
\title[Homological theta lifting]{Homological Theta Lifting for Real Reductive Dual Pairs}
\author{Jiawei Yang}
\hypersetup{pdftitle={Homological Theta Lifting for Real Reductive Dual Pairs},pdfauthor={Jiawei Yang}}
\begin{document}
\begin{abstract}
For real classical reductive dual pairs we prove that algebraic theta
homology gives the compact-finite vectors of smooth theta homology in every
degree. In degree zero this proves automatic continuity, including the
quaternionic pairs. We also identify joint Ext with the dual of Schwartz
homology. We compute the projective dimension of the oscillator module
from the zero fiber of its symbol map. Every simple constituent of a
nonzero lift in the highest possible degree occurs in each lower degree
as the irreducible source varies with a fixed character of the invariant center.
For $\UU(n,n)\times\UU(1,1)$, cap product identifies the highest lift
of the trivial representation with the socle of the ordinary lift.
Its two inequivalent discrete series embed in every intervening even degree.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

In the Fock model, the polynomial vectors of the oscillator representation
are dense in the smooth vectors. The inclusion takes a polynomial cycle in
the complex for theta lifting to a smooth cycle. If it bounds a smooth
chain, does it already bound a polynomial chain? Does every smooth homology
class of a fixed target compact type have a polynomial representative?
We prove both assertions and determine exactly which homological degrees
can occur as the source representation varies. We then ask how the irreducible
constituents in different degrees are related. For a family of unitary
pairs, the last nonzero lift is a sum of two irreducible representations.
Both embed in the ordinary lift, which has a unique irreducible quotient.

\subsection{The algebraic and smooth lifts}
Let $(G,G')$ be one of the ordered classical reductive dual pairs listed in
Table~\ref{tab:pdall}, realized in its standard symplectic tensor model.
We use the convention of Bao and Sun \cite[\S1]{BS} for reductive dual pairs.
Thus on a real symplectic space $W$ we have two semisimple real subalgebras
$A,A'\subseteq\operatorname{End}_{\RR}(W)$, stable under the symplectic adjoint
involution and each the centralizer of the other in $\operatorname{End}_{\RR}(W)$.
The two groups are $G=A\cap\Sp(W)$ and $G'=A'\cap\Sp(W)$. The centralizer
condition on the algebras matters in small dimensions. For example,
$\OO_1(\CC)=\{\pm1\}$ commutes with the entire ambient symplectic group,
whereas its partner in the complex tensor model is $\Sp_{2b}(\CC)$.

We call $G$ the source and $G'$ the target, also denoted by $H$. We assume that both defining spaces
have positive dimension and allow zero entries in the signatures. Fix a nontrivial
unitary additive character $\psi$ of $\RR$. Let $\omega$ be the smooth oscillator
representation for $\psi$, with the covering conventions of
\cite[\S2.2, version~2]{GX} explained in Section~\ref{sec:covers}. Let
$\cF\subset\omega$ be the space of polynomials in the Fock model. In a
Schr\"odinger realization this is the inclusion of the span of the Hermite
functions in a Schwartz space.

The two groups act on $\omega$ through their metaplectic inverse images.
We use the same letters for the covers and write $K,K'$ for their maximal
compact subgroups.
A representation of a double cover is genuine if the nonidentity element of the
kernel acts by $-1$. We take genuine coefficients on each relevant cover
or use the equivalent linear model of Section~\ref{sec:covers}.
Write $\mathfrak g=\mathfrak k\oplus\mathfrak p$ and
$\mathfrak h=\mathfrak k'\oplus\mathfrak p'$ for the complexified Cartan decompositions.

Adams, Prasad and Savin \cite[Question~6.3 and (6.4), version~2]{APS17}
assume that the split rank of the source is at most that of the target.
They ask whether the oscillator is projective over the source and whether
all higher Ext groups against irreducibles vanish. They pose these questions
over nonarchimedean fields and suggest their analogues for $(\mathfrak g,K)$-modules.
Theorem~\ref{thm:intro-dimension} answers both for $\cF$.
For $(\GL_a(F),\GL_b(F))$ with $F=\RR,\CC$ or $\HH$, the rank condition
is $a\le b$. Both properties hold precisely when $b\ge 2a-1$.

Let $X$ be a finite-length Harish--Chandra module of the source. Its contragredient
$X^\vee$ consists of the $K$-finite vectors of the algebraic dual. Write $X^\infty$
for the Casselman--Wallach globalization, the smooth representation of moderate
growth with Harish--Chandra module $X$. The full theta lift pairs the oscillator with
the contragredient and takes source coinvariants. Howe's duality theorem \cite{Howe}
assigns to an irreducible $X$ the unique irreducible quotient of this lift when the
lift is nonzero. We study the coinvariants themselves and their higher homology.
For a Casselman--Wallach coefficient $E$ of the source let
\[
 \Theta_i(X)=H_i(\mathfrak g,K;\cF\otimes X^\vee),\qquad
 Z_i(E)=H_i^{\mathcal S}(G,\omega\widehat\otimes E).
\]
Thus the lift of $X^\infty$ in degree zero is $Z_0((X^\vee)^\infty)$. The completed
tensor product here and below is projective.

Over nonarchimedean fields Adams, Prasad and Savin \cite{APS17} study the
alternating sum of the smooth parts of the source Ext groups.
Over the reals Chen and Sun
\cite{CS} identify Schwartz homology with relative Lie algebra homology of smooth
vectors. Geng and Xue \cite[Theorems~1.1--1.3, version~2]{GX} prove that all the
$Z_i(E)$ are Casselman--Wallach for Casselman--Wallach $E$, and establish induction
formulas for their alternating sum. Their finiteness theorem ensures that the
quotient topologies on the smooth homology groups are Hausdorff. We use this fact
to compare the individual groups in the two models.

\subsection{Comparison in every degree}
For a compact group $J$ let $V_{J\text{-finite}}$ denote the vectors whose
$J$-translates span a finite-dimensional space.

\begin{introtheorem}\label{thm:intro-smooth}
For every pair in Table~\ref{tab:pdall}, every finite-length source
Harish--Chandra module $X$ and $i\geq0$, inclusion of the polynomial chains induces
a natural isomorphism of target Harish--Chandra modules
\[
 \Theta_i(X)\ \xrightarrow{\ \sim\ }\
 Z_i((X^\vee)^\infty)_{K'\text{-finite}} .
\]
In particular, $\Theta_i(X)$ has finite length.
\end{introtheorem}

We prove Theorem~\ref{thm:intro-smooth} in Theorem~\ref{thm:compare}. In
degree zero it identifies the full algebraic lift with the $K'$-finite vectors
in the full smooth lift. For the higher degrees we use the same comparison
map on the relative chain complexes. Its compatibility with the second Lie
algebra action will also give the comparison for the product group.

Already in degree zero the comparison identifies the smooth and algebraic
occurrence graphs. In particular it settles the case
$(\Sp(p,q),\OO^*(2r))$ with $p+q>r$ in the automatic continuity
conjectures of Bao and Sun \cite[Conjecture~1.2]{BS} and Sun and Zhu
\cite[Conjecture~4.2]{SZ20}. The reason is that restriction includes the
smooth graph in the algebraic graph. The comparison gives the same set
of sources for both, and Howe duality gives a unique target for each
source. We give the argument in Corollary~\ref{cor:quaternionic-occurrence}.

\subsection{The degrees in which theta lifting occurs}
Filter $\cF$ by polynomial degree. The action of $Y\in\mathfrak p$ increases degree
by at most two. Its part of degree two is multiplication by a quadratic polynomial
$q_Y$ on the complex Fock coordinate space $\mathbb W$. Let
$\mu:\mathbb W\to\mathfrak p^*$ be given by $\mu(w)(Y)=q_Y(w)$. The zero fibre
is cut out by $\dim\mathfrak p$ equations, one for each vector of a basis of
$\mathfrak p$. Let
\[
 d=\dim\mathfrak p-\operatorname{codim}_{\mathbb W}\mu^{-1}(0).
\]
We compute projective dimension and source Ext in the category of all compatible
$(\mathfrak g,K)$-modules with locally finite $K$-action. This category contains
$\cF$ itself.

Let $Z=Z(U(\mathfrak g))^K$. We take invariants because the component
group of $K$ can act on the center of $U(\mathfrak g)$. A simple source
module has a character of $Z$. Let $\operatorname{Irr}_\chi(\mathfrak g,K)$
denote the irreducible source Harish--Chandra modules on which $Z$ acts by
$\chi$, with the prescribed action of the covering kernel.

\begin{introtheorem}\label{thm:intro-dimension}
For every ordered pair in Table~\ref{tab:pdall},
\begin{align*}
 \operatorname{pd}_{(\mathfrak g,K)}\cF
 &=\dim\mathfrak p-\operatorname{codim}_{\mathbb W}\mu^{-1}(0)=d,\\
 \{i\ge0:\Theta_i(X)\ne0\text{ for some irreducible }X\}
 &=\{0,1,\ldots,d\}.
\end{align*}
Let $X_d$ be any irreducible source module with
$\Theta_d(X_d)\ne0$, let $\chi$ be its character of $Z$, and let $\sigma$
be any irreducible constituent of $\Theta_d(X_d)$. With brackets denoting
composition multiplicity, we have
\[
 \{i\ge0:[\Theta_i(X):\sigma]>0
       \text{ for some }X\in\operatorname{Irr}_\chi(\mathfrak g,K)\}
       =\{0,\ldots,d\}.
\]
The following conditions are equivalent.
\begin{enumerate}
\item The functor $M\mapsto H_0(\mathfrak g,K;\cF\otimes M)$ is exact on
finite-length source modules.
\item The oscillator module $\cF$ is projective over $(\mathfrak g,K)$.
\item $d=0$.
\item For a basis $Y_1,\ldots,Y_s$ of $\mathfrak p$, the quadrics
$q_{Y_1},\ldots,q_{Y_s}$ form a regular sequence in $\CC[\mathbb W]$.
\end{enumerate}
\end{introtheorem}

The source $X$ may vary with $i$, while $\chi$ and $\sigma$ stay fixed.
For every finite-length $X$ the
algebraic dual of $\Theta_i(X)$ is
$\operatorname{Ext}^i_{(\mathfrak g,K)}(\cF,X)$ by Lemma~\ref{lem:ext-dual}.
Thus the same interval gives the degrees of nonzero source Ext as $X$ varies.
Theorem~\ref{thm:pdall} computes the projective dimension and proves the
criterion for exactness. Corollary~\ref{cor:all-degrees} first keeps a
single $K'$-type fixed. Once finite length is known, we choose one type
in each simple constituent of a lift. These types detect every nonzero
submodule. Lemma~\ref{lem:theta-efface} and Corollary~\ref{cor:fixed-constituent}
then give the assertion for $\sigma$.
Corollaries~\ref{cor:smooth-bound} and~\ref{cor:fixed-constituent}
give the corresponding results for $E\mapsto Z_i(E)$.
In this covariant convention the same construction gives a universal
homological $\delta$-functor by Corollary~\ref{cor:theta-universal}.

Here and in Table~\ref{tab:pdall} let $x_+=\max(x,0)$ and
\begin{align*}
 h_{a,b}(t)&=\max\{uv:u,v\in\mathbb Z,\ 0\le u\le a,\ 0\le v\le b,\
                                  u+v=(a+b-t)_+\},\\
 s_a(t)&=\binom{(a-\lceil t/2\rceil)_++1}{2},\qquad
 c_a(t)=\binom{(a-t)_+}{2}.
\end{align*}
\begin{table}[htbp]
\centering\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\hline
$G$ & $G'$ & $d$\\
\hline
$\mathrm U(p,q)$ & $\mathrm U(P,Q)$ & $h_{p,q}(P)+h_{p,q}(Q)$\\
$\mathrm O(p,q)$ & $\operatorname{Sp}_{2r}(\mathbb R)$ & $h_{p,q}(r)$\\
$\operatorname{Sp}(p,q)$ & $\mathrm O^*(2r)$ & $h_{2p,2q}(r)$\\
$\operatorname{Sp}_{2r}(\mathbb R)$ & $\mathrm O(P,Q)$ & $s_r(P)+s_r(Q)$\\
$\mathrm O^*(2r)$ & $\operatorname{Sp}(P,Q)$ & $c_r(P)+c_r(Q)$\\
$\mathrm O_a(\mathbb C)$ & $\operatorname{Sp}_{2b}(\mathbb C)$ & $c_a(b)$\\
$\operatorname{Sp}_{2a}(\mathbb C)$ & $\mathrm O_b(\mathbb C)$ & $s_{2a}(b)$\\
$\mathrm{GL}_a(\mathbb R)$ & $\mathrm{GL}_b(\mathbb R)$ & $s_a(b)$\\
$\mathrm{GL}_a(\mathbb C)$ & $\mathrm{GL}_b(\mathbb C)$ & $h_{a,a}(b)$\\
$\mathrm{GL}_a(\mathbb H)$ & $\mathrm{GL}_b(\mathbb H)$ & $c_{2a}(b)$\\
\hline
\end{tabular}
\caption{The algebraic homological dimension, with the source in the first column.}
\label{tab:pdall}
\end{table}

For the seven families of type~I, Lang \cite[Theorem~6.1, arXiv version~4]{Lang} gave
sufficient conditions for projectivity. For a noncompact source these inequalities
are exactly the conditions for $d=0$ in Table~\ref{tab:pdall}. Indeed, for
$a,b>0$ the three functions $h_{a,b}(t)$, $s_a(t)$ and $c_a(t)$ vanish
precisely for $t\ge a+b-1$, $t\ge 2a-1$ and $t\ge a-1$, respectively.
Theorem~\ref{thm:intro-dimension} also gives the converse and determines
the positive projective dimensions.

For $(\GL_a(F),\GL_b(F))$ let $d_F$ denote the dimension in Table~\ref{tab:pdall}.
In the complex case the two integers with sum $(2a-b)_+$ and largest product differ
by at most one, and both are at most $a$. Thus the last three rows read
\[
 d_{\RR}=\binom{(a-\lceil b/2\rceil)_++1}{2},\qquad
 d_{\CC}=\left\lfloor\frac{(2a-b)_+^2}{4}\right\rfloor,\qquad
 d_{\HH}=\binom{(2a-b)_+}{2}.
\]
Thus $b\ge 2a-1$ is also the exact range for the full theta lift in all
three cases. For the split general linear groups over a nonarchimedean
local field of characteristic zero, Chen, Li, Long, Tang and Zou
\cite[Theorem~1.10, version~1]{CLLTZ25} obtained the same inequality
for projectivity of the smooth Weil representation. Over $\RR,\CC$ and
$\HH$ the formulas above give the dimension on the other side of this
bound. At $b=2a-2>0$, degree one occurs and every higher degree vanishes.
In particular the pair $(\GL_2(F),\GL_2(F))$ has equal split ranks and
projective dimension one.

\subsection{Joint Ext and automatic continuity}

We now take homology with respect to both groups. Let $D=G\times G'$,
$\mathfrak d=\mathfrak g\oplus\mathfrak h$ and $K_D=K\times K'$ on the chosen
covers. For a finite-length Harish--Chandra module $B$ of $D$ let $B^\infty$
be its smooth globalization. Restricting a continuous intertwiner to $\cF$
gives a map into $B$ because each polynomial is $K_D$-finite.

\begin{introtheorem}\label{thm:intro-joint}
For every pair in Table~\ref{tab:pdall}, every finite-length $B$ with the
matching genuine characters and every $i\ge0$, there is a natural isomorphism
\[
 \operatorname{Ext}^i_{(\mathfrak d,K_D)}(\cF,B)
 \simeq H_i^{\mathcal S}(D,\omega\widehat\otimes (B^\vee)^\infty)^* .
\]
The homology is finite dimensional and Hausdorff, and $^*$ denotes its continuous
dual. In degree zero restriction is an isomorphism
\[
 \Hom^{\mathrm{cont}}_D(\omega,B^\infty)
 \xrightarrow{\ \sim\ }\Hom_{\mathfrak d,K_D}(\cF,B).
\]
For a finite-length source module $X$, restriction on the source alone gives
\[
 \Hom_G^{\mathrm{cont}}(\omega,X^\infty)_{K'\text{-finite}}
 \simeq\Hom_{\mathfrak g,K}(\cF,X)_{K'\text{-finite}}
 \simeq\Theta_0(X)^\vee .
\]
The corresponding statement holds with the two groups interchanged.
\end{introtheorem}

For irreducible $X$ and $X'$ let $B=X\boxtimes X'$. The pairs $(X,X')$ for
which the two joint Hom spaces are nonzero form the smooth and algebraic
occurrence graphs, respectively. Bao and Sun proved equality of the graphs and their projections
for pairs without a quaternionic factor of type~I and for
$(\Sp(p,q),\OO^*(2r))$ when $p+q\le r$
\cite[Theorem~1.3 and Proposition~3.2]{BS}.
Corollary~\ref{cor:single-occurrence} gives the assertion on one group.
Theorem~\ref{cor:joint} proves the joint comparison for arbitrary
finite-length $B$ in all degrees.
Corollary~\ref{cor:products} proves the coincidence for arbitrary finite
products of these pairs.

\subsection{The highest lift and the socle of the ordinary lift}
Let $n\ge2$. For $\UU(1,1)$ let $D_{2n}^+$ and $D_{2n}^-$ be the
Harish--Chandra modules of the two discrete series with trivial central
character and respective lowest and highest $\mathrm{SU}(1,1)$ weights
$2n$ and $-2n$. For the pair below we use the splitting in which the
constant polynomial is fixed by $K\times K'$. Let $d_0=n(n-1)$ and let
$\kappa$ be the invariant K\"ahler form scaled to pair the two off-diagonal
blocks by the trace. The socle of a module is the sum of its simple
submodules. Let $\theta(\mathbf1)$ denote the irreducible quotient of
$\Theta_0(\mathbf1)$.

\begin{introtheorem}\label{thm:intro-unitary}
For $(G,G')=(\UU(n,n),\UU(1,1))$ with $n\ge2$, the last nonzero
lift of the trivial source representation occurs in degree $d=2d_0$.
Cap product gives an isomorphism onto the socle of the ordinary lift
\[
 D_{2n}^+\oplus D_{2n}^-\simeq\Theta_{2d_0}(\mathbf1)
 \xrightarrow[\ \sim\ ]{\ \kappa^{d_0}\cap-\ }
 \operatorname{soc}\Theta_0(\mathbf1).
\]
The quotient of $\Theta_0(\mathbf1)$ by this image is $\theta(\mathbf1)$,
of dimension $2n-1$. For every $0\le j\le d_0$ the map
\[
 \kappa^{d_0-j}\cap-\colon
 \Theta_{2d_0}(\mathbf1)\longrightarrow\Theta_{2j}(\mathbf1)
\]
is injective.
\end{introtheorem}

Paul and Tan \cite[Theorem~3.6]{PT99} determined the ordinary lift.
Theorem~\ref{thm:unitary-top} computes the last lift, and
Theorem~\ref{thm:unitary-cap} constructs the maps between the degrees.
In particular the last lift has two inequivalent irreducible quotients.
Each of the two rectangular zero fibers has two components. Of the
four possible products only two contribute source compact invariants.
We compute every $K'$-type in these two summands and the maps between
the types induced by the two noncompact roots.

A different phenomenon occurs for $G=\GL_a(F)$ and $G'=\GL_b(F)$
with $F=\RR,\CC$ or $\HH$. Use the linear action on half-densities
in \eqref{pre:density}. For $b>a$ let $I_{a,b}(E)$ be normalized
induction of $E\boxtimes\mathbf1_{b-a}$ from the standard $(a,b-a)$
parabolic and let $I_{a,a}(E)=E$. Writing $\mathrm{ss}$ for
semisimplification, Corollary~\ref{ep:threshold} gives
\[
 Z_0(E)^{\mathrm{ss}}\simeq
 \begin{cases}
 I_{a,b}(E)^{\mathrm{ss}} & b\ge 2a-1,\\
 I_{a,b}(E)^{\mathrm{ss}}\oplus Z_1(E)^{\mathrm{ss}} & b=2a-2,\ a\ge2 .
 \end{cases}
\]
At $b=2a-2$ the extra term for $E=\mathbf1$ is infinite dimensional
and has no $K'$-fixed vectors. The full lift $Z_0(\mathbf1)$ is then
reducible and indecomposable by Corollary~\ref{thm:critical-trivial}.

\subsection{The proofs}
After the preliminaries in Section~\ref{sec:theta-prelim}, we prove the
dimension formula in Section~\ref{sec:pdall}. The symbols give a Koszul complex whose last possible
homology is in degree $d$. To show that the degree is attained we construct
cycles for the original differential and evaluate their leading terms at points of
$\mu^{-1}(0)$. The point of Lemma~\ref{lem:top-survival} is that a
primitive of higher filtration degree can be lowered until its symbol
would have to bound the given leading term. Every symbol boundary vanishes
on the zero fibre. This test uses only the vanishing of symbol homology
above $d$. It applies both to the critical rank for general linear
groups and to the two summands in Theorem~\ref{thm:intro-unitary}.
To pass from the last degree to the preceding one, we embed a simple coefficient
in a finite-length module so that the induced map kills a chosen extension class. The connecting
map for the quotient then gives a nonzero class one degree lower. Keeping the
construction in a single generalized central character permits iteration.

For the comparison in Section~\ref{sec:compare} we fix one target compact type.
Its multiplicity space carries an action of a larger group $L$ of Hermitian type.
We reduce the problem to generalized Verma modules for $L$ and principal series
for $G$.

The analytic step is to find a holomorphic section of the orbit map
of the complexified solvable group over the bounded domain of $L$.
For a point $Z$ of this domain, Proposition~\ref{lem:solvable} constructs
a matrix $b(Z)$ taking $0$ to $Z$. If $\delta=1-\|Z\|$, then $b(Z)$
and $b(Z)^{-1}$ have polynomial bounds in $\delta^{-1}$. The coordinate
of the split factor in its Lie algebra is $O(\log(2/\delta))$. Thus even
a nonunitary inducing character has at most polynomial growth.
The resulting change of frame turns the differential on the distribution
dual into the holomorphic de Rham differential.
Proposition~\ref{prop:contract} then contracts the complex by radial
integration while preserving polynomial growth.

In Section~\ref{sec:applications} we first take
source homology and then apply the comparison for ordinary modules on the
second group. This gives the joint Ext formula for finite-length coefficients.
Section~\ref{sec:type-two} applies the dimension bound to the
Euler--Poincar\'e formula for type~II. In Section~\ref{sec:unitary-example}
we construct representatives of the two extremal classes in the highest
lift and compute their images under cap product.

\section{Algebraic and smooth theta lifting}\label{sec:theta-prelim}

\subsection{Algebraic and smooth coefficients}
Let $G$ be one of the groups under consideration and $K$ its maximal compact
subgroup, including all components. Write $\mathfrak g,\mathfrak k$ for the
complexified Lie algebras. We also write $H$ for the target $G'$ with complexified
Lie algebra $\mathfrak h$. In a compatible $(\mathfrak g,K)$-module the $K$-action
is locally finite, differentiates to the given $\mathfrak k$-action and satisfies
$k(Yv)=(\operatorname{Ad}(k)Y)kv$. Admissibility means that each irreducible
$K$-type occurs with finite multiplicity. A Harish--Chandra module here is an
admissible module finitely generated over $U(\mathfrak g)$.

A Casselman--Wallach representation is a smooth Fr\'echet representation of
moderate growth whose $K$-finite vectors form a Harish--Chandra module. Moderate
growth means that for each continuous seminorm $p$ there are a continuous
seminorm $q$ and an exponent $N$ with $p(gv)\leq h(g)^N q(v)$, where $h$ is
a group norm. On a finite cover we can take
$h(g)=1+\|\bar g\|+\|\bar g^{-1}\|$ with $\bar g$ the linear image of $g$.

\begin{theorem}\label{thm:cw}
Taking $K$-finite vectors is an exact equivalence from Casselman--Wallach
representations to finite-length Harish--Chandra modules. Its inverse sends $X$
to $X^\infty$. Morphisms between these smooth globalizations have closed image.
\end{theorem}
\begin{proof}
\cite[Theorems~1.1--1.2, arXiv version~1]{Wal22} and \cite[Lemma~2.1]{GX}.
\end{proof}

In particular a map of Harish--Chandra modules extends uniquely to a continuous
map between their globalizations. See also \cite{BK} for the linear case.
Casselman--Wallach spaces are nuclear. We use that a strict short exact sequence
of Fr\'echet spaces remains strict exact after completed tensoring with a nuclear
Fr\'echet space \cite[Lemma~2.3]{GX}. Here strict means that the quotient by the
kernel maps homeomorphically to the image, or equivalently that the image is
closed. Compact invariants preserve such sequences by averaging.

\subsection{Relative homology and its dual}
An almost linear Nash group $A$ admits a Nash homomorphism to a real general
linear group with finite kernel. This includes our finite covers. Let $K_A$
be a maximal compact subgroup and $\mathfrak a,\mathfrak k_A$ the complexified
Lie algebras. For a smooth Fr\'echet representation $V$ of moderate growth,
Schwartz homology is the homology of the coinvariants of a strong projective
resolution, with $H_0^{\mathcal S}(A,V)=V/\sum_{a\in A}(a-1)V$
\cite[Definition~5.12 and Proposition~5.13]{CS}. We take the quotient of cycles
by boundaries with the quotient topology. It is Hausdorff exactly when the
boundaries are closed.

\begin{proposition}\label{prop:schwartz-chains}
For $A$ and $V$ as above, the natural comparison
$H_i(\mathfrak a,K_A;V)\simeq H_i^{\mathcal S}(A,V)$ is a topological
isomorphism in every degree.
\end{proposition}
\begin{proof}
\cite[Theorem~7.7]{CS}.
\end{proof}

For either algebraic or smooth coefficients we take
$C_i(\mathfrak a,K_A;V)=(\bigwedge^i(\mathfrak a/\mathfrak k_A)\otimes V)_{K_A}$,
identified by averaging with invariants. With hats denoting omissions, the
boundary on $X_1\wedge\cdots\wedge X_i\otimes v$ is
\[
 \sum_r(-1)^{r+1}X_{\widehat r}\otimes X_r v+
 \sum_{r<s}(-1)^{r+s+1}[X_r,X_s]\wedge X_{\widehat r,\widehat s}\otimes v .
\]
All Lie algebra factors are projected to the quotient after taking brackets.
For a double complex the inner differential carries the sign $(-1)^i$
in outer degree $i$.

If $A$ is reductive, the quotient $\mathfrak a/\mathfrak k_A$ can be represented
by the noncompact summand of a Cartan decomposition. The bracket of two such
representatives belongs to $\mathfrak k_A$, so the second sum then vanishes.

\begin{lemma}\label{lem:ext-dual}
Let $M$ be any compatible $(\mathfrak g,K)$-module and let $X$ be admissible.
There is a natural identification
\[
 \operatorname{Ext}^i_{(\mathfrak g,K)}(M,X)
 \ \simeq\ H_i(\mathfrak g,K;M\otimes X^\vee)^* ,
\]
where $^*$ is the algebraic dual.
\end{lemma}
\begin{proof}
The relative projective resolution of $M$ has terms
$U(\mathfrak g)\otimes_{U(\mathfrak k)}(\bigwedge^i\mathfrak p\otimes M)$
\cite{KV}. Write $P_i=\bigwedge^i\mathfrak p\otimes M$. Induction adjunction
gives $\Hom_K(P_i,X)$ on applying $\Hom_{\mathfrak g,K}(-,X)$.
On the other hand, the dual of $(P_i\otimes X^\vee)_K$ is
$\Hom_K(P_i,(X^\vee)^*)$. Every image vector is $K$-finite by local finiteness
of $P_i$. Admissibility identifies the $K$-finite part of $(X^\vee)^*$ with $X$,
by ordinary biduality on each finite-dimensional isotypic component. Under this
identification the transpose of the action term on a map $u$ is
$u(Yv)-Yu(v)$, the negative of the relative cochain action. Multiplication by
$(-1)^i$ in degree $i$ gives an isomorphism of complexes. Duality of vector
spaces is exact, so taking cohomology gives the assertion.
\end{proof}

\subsection{The oscillator and its covers}\label{sec:covers}
Let $W$ be the ambient real symplectic space. The oscillator is the smooth
representation of $\operatorname{Mp}(W)$ obtained from the Heisenberg
representation with our fixed central character. Choose a positive compatible
complex structure $J$ on $W$ such that conjugation by $J$ preserves both members of
the dual pair and restricts to their chosen Cartan involutions. In particular,
every element of $\mathfrak p$ anticommutes with $J$, and its oscillator action has
only the degree-raising and degree-lowering quadratic parts.

To see that the two choices can be made simultaneously, let $\beta$ be the
symplectic adjoint on $\operatorname{End}_{\RR}(W)$. By
\cite[Theorem~1.1]{BS}, there is a positive inner product $(\cdot,\cdot)$ whose adjoint
$\alpha$ preserves $A,A'$ and commutes with $\beta$. Write the symplectic form
as $\langle u,v\rangle_W=(u,Sv)$. Then $\alpha(S)=-S$ and
$\beta(x)=S^{-1}\alpha(x)S$, so $\alpha\beta=\operatorname{Ad}(S)$. Since
$(\alpha\beta)^2=1$, the operator $S^2$ is scalar, necessarily $-c^2$ for some
$c>0$. Thus $J=-S/c$ satisfies $J^2=-1$ and $\langle u,Jv\rangle_W=c(u,v)$.
On $\Sp(W)$ conjugation by $J$ is $g\mapsto\alpha(g)^{-1}$. Its restrictions
are Cartan involutions of $G$ and $G'$, and conjugating by the two commuting
groups allows us to realize the prescribed choices.

The two metaplectic inverse images commute, including on the nonidentity
components. Indeed the commutator of two lifts lies in $\{\pm1\}$ because
their images commute. It is constant along paths. By Cartan decomposition
and path lifting it suffices to check lifts of elements of the two maximal
compact subgroups. Both compact subgroups lie in the ambient unitary group
$\UU(W,J)$. Its metaplectic inverse image is
$\{(u,z):u\in\UU(W,J),\ z^2=\det_{\CC}u\}$ with componentwise multiplication.
Indeed $\UU(W,J)$ is a deformation retract of $\Sp(W)$ and the determinant
induces an isomorphism on fundamental groups, so this is the connected double
cover. Lifts of commuting unitary matrices therefore commute.

The structure $J$ also determines a Fock model.
The ambient compact-finite vectors are polynomials times the one-dimensional
space $\varsigma$ of constant vectors, called the vacuum line. Thus
$\cF=\varsigma\otimes\CC[\mathbb W]$ as a graded compact module. The two
off-diagonal blocks relative to the $J$-eigenspaces act by multiplication by
quadrics and by second derivatives. The diagonal blocks preserve degree.
We spell out the pairings in Section~\ref{sec:symbols}.

For a moment write $\widetilde G$ for the pullback to the source of the
metaplectic double cover. A coefficient $E$ matches $\omega$ if its character
on the covering kernel is the inverse of the oscillator character. The diagonal
tensor then descends. Relative chains include the whole compact kernel and
vanish on any nonmatching summand. On the target we use the same convention
when we take joint homology.

The splitting in \cite[\S2.2, version~2]{GX} is taken after pushing out the
central kernel $\{\pm1\}$ to the circle. In the presence of an odd real
orthogonal factor the real symplectic member is still taken on its metaplectic
cover. A splitting over a linear group into the circle extension need not
split the original double cover. Comparing the two actions on a common cover
gives a scalar character $\chi$ by the uniqueness of the Heisenberg intertwiner.
When the new action is linear, $\chi$ is genuine. In these conventions
\begin{equation}\label{eq:twist}
 (\omega\otimes\chi^{-1})\widehat\otimes(E\otimes\chi)
 \ \simeq\ \omega\widehat\otimes E .
\end{equation}
The map cancels the two character lines. It commutes with the action and with
the inclusion of polynomial tensors, so it identifies the relative complexes
in both settings. Tensoring by a character is an exact equivalence with inverse
twist and preserves projectives. Averaging over a finite central kernel
splits its character spaces as exact direct summands, so projective dimension
in a fixed summand agrees with projective dimension in the whole category.
Thus \eqref{eq:twist} preserves projective dimension, exactness and the
degrees of nonzero homology. Twisting on the target relabels the compact types.

For example, for $\UU(p,q)$ paired with $\UU(P,Q)$ let $\epsilon$ be the
parity of $P+Q$. The source cover can be written
$\{(g,z):z^2=\det(g)^\epsilon\}$ and $\chi(g,z)=z$ is genuine
\cite[\S5]{BS}. This describes both parities. In type~II we use the
linear half-density action. For $G=\GL_a(F)$ and $G'=\GL_b(F)$ with
$F=\RR,\CC,\HH$ it is given by
\begin{equation}\label{pre:density}
 ((g,h)f)(x)=d(g)^{-b/2}d(h)^{a/2} f(g^{-1}xh),\qquad
 x\in\Hom_F(F^b,F^a),
\end{equation}
on the Schwartz space of the matrix space. Here $d(g)$ is the absolute
real determinant on the defining space. These exponents are half the
Jacobian exponents of $x\mapsto g^{-1}xh$.
The ratio of the metaplectic action and these linear substitutions is precisely
a scalar character as in \eqref{eq:twist}.

\subsection{The comparison map}
Let $X$ be a finite-length source module and $E=(X^\vee)^\infty$. The inclusions
$\cF\hookrightarrow\omega$ and $X^\vee\hookrightarrow E$ give the maps
\[
 (\textstyle\bigwedge^i\mathfrak p\otimes\cF\otimes X^\vee)^K
 \longrightarrow
 (\textstyle\bigwedge^i\mathfrak p\otimes(\omega\widehat\otimes E))^K .
\]
They commute with the boundary. The source consists of $K'$-finite vectors, so
Proposition~\ref{prop:schwartz-chains} gives a map
$\Theta_i(X)\to Z_i(E)_{K'\text{-finite}}$. We will use the following result
in the conventions of \cite[\S2.2]{GX}.

\begin{proposition}\label{prop:schwartz-finiteness}
For a Casselman--Wallach coefficient $V$ of the source of a real
reductive dual pair with those covering conventions, the groups
$H_i^{\mathcal S}(G,\omega\widehat\otimes V)$ are Casselman--Wallach on
the target and vanish for $i>\dim(G/K)$. In particular their homology
topologies are Hausdorff.
\end{proposition}

\begin{proof}
\cite[Theorem~1.1, arXiv:2601.14832v2]{GX}.
\end{proof}

The tensor product $\omega\widehat\otimes E$ is smooth of moderate growth,
by the estimates on each factor. Formula~\eqref{eq:twist} transports
Proposition~\ref{prop:schwartz-finiteness} to our pullback covers. On the
target, pullback along a finite cover and a character twist preserve the
Casselman--Wallach property. This justifies using the proposition for the
original comparison map.

\subsection{Finite length and the center}
Write $Z_{\mathfrak g}=Z(U(\mathfrak g))$ for the full center. A module is
$Z_{\mathfrak g}$-finite if a finite-codimensional ideal of $Z_{\mathfrak g}$
annihilates it.

\begin{theorem}\label{thm:hc-length}
For a connected real reductive group with maximal compact subgroup $K$, let $V$
be a compatible $(\mathfrak g,K)$-module finitely generated over $U(\mathfrak g)$.
Then admissibility, finite length and $Z_{\mathfrak g}$-finiteness are equivalent.
\end{theorem}
\begin{proof}
\cite[Theorem~2.2.2, arXiv version~3]{AGS15}.
\end{proof}

For a possibly disconnected group let $Z=Z_{\mathfrak g}^K$. The differential
of the adjoint action on the center vanishes, so $K^\circ$ acts trivially.
The finite group $\Gamma=K/K^\circ$ acts on $Z_{\mathfrak g}$, and each $z$
in this algebra satisfies the monic polynomial
$\prod_{\gamma\in\Gamma}(t-\gamma z)\in Z[t]$. Since $Z_{\mathfrak g}$ is a
finitely generated $\CC$-algebra, it is finite over $Z$, and $Z$ is finitely
generated by the Artin--Tate lemma. In particular, if $J\subset Z$ has finite
codimension, both $Z/J^l$ and $Z_{\mathfrak g}/J^lZ_{\mathfrak g}$ are finite
dimensional for every $l\ge1$. Indeed each $J^i/J^{i+1}$ is finite over $Z/J$.
A finitely generated module killed by $J^l$ is therefore admissible and of
finite length for $(\mathfrak g,K^\circ)$ by Theorem~\ref{thm:hc-length}
applied to the identity component. Both conclusions hold for $(\mathfrak g,K)$
as well, since restricting to $K^\circ$ preserves every submodule and every
$K$-intertwiner.

We use Wallach's compact picture of induction from a minimal parabolic.
The following statement specializes his family to a single parameter.

\begin{proposition}\label{prop:principal-global}
Let $G$ be a connected real reductive group of inner type, $K$ a maximal compact
subgroup and $P_0=MAN$ a minimal parabolic with $M=K\cap P_0$. Let $B_0$ be a
finite-dimensional smooth representation of $P_0$. The right translation action
on smooth functions $F:G\to B_0$ satisfying $F(pg)=pF(g)$ is Casselman--Wallach.
Its compact picture consists of the smooth functions on $K$ satisfying
$F(mk)=mF(k)$. The $K$-finite functions form a Harish--Chandra module.
\end{proposition}
\begin{proof}
\cite[Propositions~5.2, 5.3 and F.2, arXiv version~1]{Wal22}.
\end{proof}

\section{The homological dimension of the oscillator representation}
\label{sec:pdall}

We work with the full polynomial oscillator $\mathcal F$ and an ordered real classical dual
pair $(G,H)$, both of whose defining spaces have positive dimension. Zero summands in a
signature are allowed. Write $K,K'$ for the maximal compact groups on the two sides, taking
their inverse images in the oscillator cover when necessary. We take projective dimension in
the category of all compatible $(\mathfrak g,K)$-modules with locally finite compact
action. The matching genuine character is understood in tests by
irreducibles. We may transfer a character twist to the coefficient by
\eqref{eq:twist}. This operation leaves the projective dimension unchanged.

Write $\mathfrak g=\mathfrak k\oplus\mathfrak p$ for the complexified
Cartan decomposition. Give $\mathcal F$ the polynomial degree
filtration, so that $\operatorname{gr}\mathcal F=\varsigma\otimes R$,
where $\varsigma$ denotes the vacuum line and $R=\mathbb C[\mathbb W]$.
The symbols of degree two of the $\mathfrak p$-action give
$\mu^*\colon S(\mathfrak p)\to R$. Let
\[
  d=\dim\mathfrak p-\operatorname{codim}_{\mathbb W}\mu^{-1}(0).
\]
Use $x_+=\max(x,0)$, and let
\begin{align*}
 h_{a,b}(t)&=\max\{uv: 0\leq u\leq a,\ 0\leq v\leq b,\ u+v=(a+b-t)_+,\quad u,v\in\mathbb Z\},\\
 s_a(t)&=\binom{(a-\lceil t/2\rceil)_++1}{2},\qquad
 c_a(t)=\binom{(a-t)_+}{2}.
\end{align*}
Here $\operatorname{Sp}_{2r}$ acts in dimension $2r$, and
$\operatorname{Sp}(p,q)$ uses quaternionic signatures.

\subsection{Projectives and the dimension bound}
For a locally finite $K$-module $D$ let
$\mathcal P(D)=U(\mathfrak g)\otimes_{U(\mathfrak k)}D$.
This module is projective since
$\Hom_{\mathfrak g,K}(\mathcal P(D),-)=\Hom_K(D,-)$ and locally finite compact
modules are semisimple. The Poincar\'e--Birkhoff--Witt theorem (PBW) identifies
$\mathcal P(D)$ with $S(\mathfrak p)\otimes D$ as a compact module. Filtering
$U(\mathfrak g)$ by giving $\mathfrak p$ degree two and $\mathfrak k$ degree
zero makes the associated graded module free over $S(\mathfrak p)$.

For each irreducible target compact type $\tau$ let
$A_\tau=\Hom_{K'}(\tau,\cF)$. The decomposition
$\cF=\bigoplus_\tau A_\tau\otimes\tau$ reduces the problem to these multiplicities.
In the models below $R^{K'}$ is the image of $S(\mathfrak p)$
by the first fundamental theorem of classical invariant theory \cite{Howe}. Indeed
the compact invariants are generated by the pairings of vector and
covector slots, or by the symmetric or alternating pairings of the slots
of a single kind. We take the full orthogonal groups. Thus
$\operatorname{gr}A_\tau$ is finite over $S(\mathfrak p)$ by finiteness
of covariants, with the vacuum character absorbed into the compact test.
The invariant assertion is about the polynomial ring with its linear
action before the vacuum twist.

\begin{lemma}\label{lem:pdresolution}
Each $A_\tau$ has a projective resolution of length at most $d$ whose
terms are induced from finite-dimensional $K$-spaces. In particular
$\operatorname{pd}_{(\mathfrak g,K)}\mathcal F\le d$.
\end{lemma}
\begin{proof}
Choose a basis $Y_1,\ldots,Y_m$ of $\mathfrak p$ and let
$I=(q_{Y_1},\ldots,q_{Y_m})\subset R$. The Koszul complex
$R\otimes\bigwedge^\bullet\mathfrak p$ contracts an exterior slot $Y$
against $q_Y$. It computes $\operatorname{Tor}^{S(\mathfrak p)}_\bullet(R,\CC)$.
Let $h=\operatorname{ht}I=\operatorname{codim}_{\mathbb W}\mu^{-1}(0)$.
After a change of basis the first $h$ quadrics form a regular sequence.
Indeed, if the first $j<h$ are regular, every associated prime of their
quotient has height $j$, since $R$ is Cohen--Macaulay. No such prime
contains $I$. A linear combination of the remaining quadrics avoids
all these primes, since $\CC$ is infinite. Its coefficient vector can be completed to a basis of
the remaining directions, and the resulting quadric extends the regular
sequence by one. The Koszul complex on the first $h$
quadrics now resolves their quotient. Tensoring it with the bounded free
complex on the remaining $m-h$ quadrics shows that homology vanishes
above $m-h=d$. This is the Koszul grade bound of
\cite[Theorem~1.6.17]{BH98} in the present polynomial ring.

Tensoring with $\varsigma$ and taking $\tau$-multiplicities are exact,
so the same bound holds for
$\operatorname{Tor}^{S(\mathfrak p)}_i(\gr A_\tau,\CC)$.
In a minimal graded free resolution all differentials vanish after reduction
modulo the positive-degree ideal. Thus these Tor spaces are the generator
spaces of its terms, and the resolution stops by degree $d$.

Lift a minimal graded free resolution using filtration degree two on
$\mathfrak p$. At each step take homogeneous generators modulo the
positive ideal, lift equivariantly by compact semisimplicity, and map
the corresponding induced projective
$U(\mathfrak g)\otimes_{U(\mathfrak k)} E$ onto the current syzygy.
Give each lifted generator the filtration degree of its symbol.
To see strict surjectivity, take an element of filtration degree $s$ in
the syzygy. Express its symbol in the chosen generators and lift the
polynomial coefficients to $U(\mathfrak g)$ by PBW. Subtracting the
image of this lift leaves an element of degree at most $s-1$.
Iteration terminates since the filtration is bounded below. This gives
a preimage in degree at most $s$. If an element of the induced module
has symbol in the graded kernel, its image has lower degree. Subtract
a preimage of that lower degree to obtain a kernel vector with the
prescribed symbol. Hence the associated graded of the kernel is the
next syzygy.
The graded resolution terminates by the Tor bound, and so does the
lifted one. The direct sum over $\tau$, including the type factors,
proves the projective dimension upper bound.
\end{proof}

\begin{lemma}\label{lem:pdtest}
If $H_d(\mathfrak g,K;\mathcal F\otimes Y)\ne 0$ for some compatible
module $Y$, the same holds for some irreducible Harish--Chandra coefficient.
\end{lemma}
\begin{proof}
For a locally finite $K$-module $D$, induction from the map
$d_0\otimes y\mapsto (1\otimes d_0)\otimes y$ gives the tensor identity
\begin{equation}\label{eq:ind-tensor}
 \mathcal P(D\otimes Y|_K)\longrightarrow\mathcal P(D)\otimes Y,\qquad
 u\otimes(d_0\otimes y)\longmapsto u\cdot((1\otimes d_0)\otimes y),
\end{equation}
where $u$ acts diagonally on the right. Use the PBW filtration above and give
$Y$ degree zero. Every term in which a $\mathfrak p$-factor acts on $Y$ has
lower degree. The graded map is therefore the identity on
$S(\mathfrak p)\otimes D\otimes Y$. The filtrations are exhaustive and bounded
below, so the map is an isomorphism, even for infinite-dimensional $Y$.
Every projective is a summand of an induced module, since the action map
$\mathcal P(M|_K)\to M$ is surjective for every compatible $M$. Thus tensoring
with $Y$ preserves projectives.

Apply this to the resolution of Lemma~\ref{lem:pdresolution} on each target
type. Tensoring over $\CC$ is exact, so taking diagonal coinvariants afterwards
computes relative homology. By \eqref{eq:ind-tensor}, each induced term
$\mathcal P(E)\otimes Y$ gives $(E\otimes Y)_K$ after taking coinvariants.
Choose a target type whose homology in degree $d$ is nonzero. The
resolution ends in degree $d$, so the homology there is the kernel of
the last differential. Write a nonzero element as an invariant tensor
$\sum_j e_j\otimes y_j$ for a basis $(e_j)$ of the inducing space $E$
in degree $d$. Let $Y_0\subset Y$ be the compatible submodule generated by
the $y_j$. The natural map $(E\otimes Y_0)_K\to(E\otimes Y)_K$ is injective
by compact averaging. For $d>0$ the same holds one degree lower. Thus this tensor
already gives a nonzero top class for $Y_0$.

Choose a nonzero coefficient $y=y_j$, and let $N\subset Y_0$ be
the compatible submodule generated by $y$. A simple quotient of $N$
exists by finite generation, and $y$ has nonzero image in it.
The invariant center $Z=Z_{\mathfrak g}^K$ acts on this quotient by a
character by the countable-dimensional Schur lemma. If
$\mathfrak m$ is its kernel, then $y\notin\mathfrak mN$.
Artin--Rees gives
$N\cap\mathfrak m^lY_0\subseteq\mathfrak m N$ for large $l$.
Indeed the Rees ring for the central ideal in $U(\mathfrak g)$ is a
quotient of a polynomial ring in finitely many central indeterminates
over $U(\mathfrak g)$, hence Noetherian. The usual graded submodule
proof applies. The quotient $Y_0/\mathfrak m^lY_0$ is finitely generated
and killed by $\mathfrak m^l$. Since $\mathfrak m$ has codimension one in
$Z$, Theorem~\ref{thm:hc-length} and the finite component argument following
it give admissibility and finite length. The coefficient $y$ survives in the
quotient, so the image of the top tensor is nonzero. No boundary can enter
degree $d$. If every simple factor had zero homology in this degree, the
long exact sequence along a composition series would give the same vanishing
for the quotient. This proves the assertion.
\end{proof}

\subsection{The symbol models}\label{sec:symbols}

Write $\psi(t)=e^{2\pi i s t}$ with $s\in\RR^\times$. We use the polarization
corresponding to the chosen sign of the additive character. The coordinates
below are given for $s>0$. Changing the magnitude of $s$ amounts to rescaling
the Schr\"odinger variables by a positive scalar. Reversing its sign conjugates
the Fock model and interchanges the two eigenspaces used for creation and
annihilation. With the compact coordinates fixed, this conjugates the vacuum
character and negates its weights. We conjugate the coefficient line and
the splitting character at the same time, so their product with the oscillator
and exterior factors is still invariant. Complex conjugation carries cycles
to cycles and boundaries to boundaries. It preserves the codimension of the
null fibre and the nonvanishing of the top classes.

We specify the space of polynomial generators, so points of $\mathbb W$ belong
to the dual space. We use three lists of quadrics.
\begin{itemize}
\item[$\bullet$] A rectangular list has generators
$E\otimes T\oplus F\otimes T^*$ with dimensions $a,b,t$ for $E,F,T$,
and target compact factor $\mathrm U(t)$. The source directions are
$E\otimes F$. In dual coordinates let $A_i\in E^*$ and $B_i\in F^*$ be the rows
of $A\in\operatorname{Mat}_{t,a}(\CC)$ and $B\in\operatorname{Mat}_{t,b}(\CC)$.
The symbol $\sum_{i=1}^t A_i\otimes B_i$ has matrix $A^tB$.
\item[$\bullet$] A symmetric list has generators $E\otimes T$, dimensions
$a,t$, and compact factor $\mathrm O(t)$. The source directions are
$S^2 E$. The symbol is the Gram form of the map $E\to T^*$
for the orthogonal form.
\item[$\bullet$] An alternating list has generators $E\otimes T$, dimensions
$a,2t$, and compact factor $\operatorname{Sp}(t)$. The source
directions are $\bigwedge^2E$. The symbol is the symplectic Gram form.
\end{itemize}
In Table~\ref{tab:pdall}, each summand $h$, $s$ or $c$ records one
rectangular, symmetric or alternating list, respectively. Its subscripts
give the source dimensions and its argument gives the integer $t$. In the unitary row,
use $(E,F)=(\mathbb C^p,(\mathbb C^q)^*)$ for the first list and
$(E^*,F^*)$ for the second, with the target vector and covector
interchanged in the second. In the other two-list rows use
$E=\mathbb C^r$ and then $E^*$. In the complex general linear row
$F=E^*$.

We verify these lists in the Fock model \cite{Howe,LM}. For the complex structure
$J$ of Section~\ref{sec:covers}, each $Y\in\mathfrak p$ satisfies $JYJ^{-1}=-Y$.
Thus $Y$ exchanges the $i$ and $-i$ eigenspaces of $J$ on $W_{\CC}$, and
$d\omega(Y)=M_{q_Y}+D_Y$ with $M_{q_Y}$ multiplication by $q_Y$ and $D_Y$ a
constant coefficient operator homogeneous of order two.
For the real orthogonal--symplectic tensor, $J$ acts on the
symplectic factor by its positive complex structure on the positive
orthogonal summand and by its negative on the other summand. This gives
the two generator spaces
$\mathbb C^p\otimes\mathbb C^r$ and
$\mathbb C^q\otimes(\mathbb C^r)^*$.
In the quaternionic Hermitian--skew-Hermitian tensor, complexification
contracts the two-dimensional matrix factor of
$\mathbb H\otimes_{\mathbb R}\mathbb C=M_2(\mathbb C)$, leaving
the tensor of a symplectic space of dimension $2p+2q$ and an orthogonal
space of dimension $2r$. The same sign operator on the first factor
times the orthogonal complex structure on the second gives the two
eigensummands with $p,q$ replaced by $2p,2q$.
For unitary groups the complexified symplectic space is a tensor and
its dual, and the matching signs select the tensor, opposite signs its
dual. For a complex orthogonal--symplectic tensor viewed over $\mathbb R$,
the two compact factors preserve a real form and a quaternionic
structure, respectively. Their tensor gives an antilinear complex
structure, up to a phase matching the real symplectic form. Its
creation space restricts to the single tensor of their defining modules.

For type~II start with the real cotangent space of
$L=\operatorname{Hom}_{\mathbb D}(\mathbb D^b,\mathbb D^a)$.
The Hilbert--Schmidt metric identifies the creation space with
$L_{\mathbb C}$. In the linear model \eqref{pre:density} both compact
groups act by isometries of $L$ and the density factors are one. Thus
they fix the Gaussian, and the vacuum line is trivial on the full compact
product, including $\OO(a)\times\OO(b)$ when $\mathbb D=\RR$.
The complexification $L_{\mathbb C}$ is a single matrix space for $\mathbb D=\RR$, a
matrix space and its dual for $\mathbb D=\mathbb C$, or a tensor of
symplectic spaces of dimensions $2a,2b$ for $\mathbb D=\mathbb H$.
The off-diagonal block of a source self-adjoint matrix in the two
$J$-eigenspaces pairs its action on $L_{\mathbb C}$ with the
complexified metric. These contractions give exactly the indicated
Gram or rectangular lists, including the central direction.
In type~I, pairing the off-diagonal block with the ambient symplectic
form likewise contracts the target indices. For a rectangular list it
pairs the two opposite-sign sets of variables, and for a Gram list it
uses the form on $T$. These descriptions are up to nonzero scalar
normalizations of the equations. For a zero-sized target factor the
corresponding symbol is zero. The annihilation parts are contractions
of second derivatives with the dual pairings, on the opposite list
in the two-list cases. This also follows by adjunction in the unitary
Fock model. All calculations below are unchanged by those scalars.

\subsection{Dimensions of the null fibres}

The codimension can be computed a list at a time. For a rectangular list the
null fibre consists of pairs $(A,B)$ with $A^tB=0$. On the stratum where
$\operatorname{rank}A=j$, the rank condition has codimension $(t-j)(a-j)$
in $\operatorname{Mat}_{t,a}(\CC)$. For each such $A$, the $b$ columns of $B$
can be chosen independently in $\ker A^t\subseteq\CC^t$, of dimension $t-j$.
Thus the stratum has total codimension
\[
 (t-j)(a-j)+jb=ab-(a-j)(b-t+j).
\]
When $t\leq a+b$, the ranks with $t-j\leq b$ give exactly the admissible
pairs $(u,v)=(a-j,b-t+j)$ in the maximum for $h_{a,b}(t)$. The other ranks
give a nonpositive product. For $t>a+b$ we have $b-t+j<0$ for every
$0\le j\le a$, so $\min_j((t-j)(a-j)+jb)=ab$, attained at $j=a$.
This agrees with $h_{a,b}(t)=0$ and proves the rectangular formula.

For a Gram list let $N=\dim T$
and $\epsilon=1$ in the symmetric case, $-1$ in the alternating case.
The null stratum of rank $k$ has dimension
\[
  ak+k(N-k)-k(k+\epsilon)/2.
\]
Indeed one chooses an isotropic $k$-plane and a surjection to it.
The difference between successive dimensions at $k$ and $k-1$ is
$a+N-3k+(3-\epsilon)/2$, positive up to
$k=\min(a,\lfloor N/2\rfloor)$. Subtracting the resulting codimension
from $a(a+\epsilon)/2$ gives $s_a(N)$ or $c_a(N/2)$.
The lists use disjoint sets of variables, so the null fibre is a product.
Both the numbers of equations and their codimensions add. This gives the
entries of Table~\ref{tab:pdall}.

\begin{example}\label{ex:plane}
For $(\GL_2(\RR),\GL_2(\RR))$ the two columns in $\CC^2$ must be isotropic
and mutually orthogonal. In a Witt basis write them as $(x_i,y_i)^t$ for $i=1,2$.
The three quadrics generate the ideal
\[
 I=(x_1y_1,\ x_1y_2+x_2y_1,\ x_2y_2).
\]
At any nonzero solution both columns belong to the same isotropic line. Thus
the reduced null fibre is the union of the two planes $V(x_1,x_2)$ and $V(y_1,y_2)$.
The scheme-theoretic null fibre is nonreduced. Indeed in $R/I$ we have
$(x_1y_2)^2=-x_1x_2y_1y_2=0$, whereas $x_1y_2$ is outside the span of the three
generators, which is the entire degree-two part of $I$. Only the codimension
enters the dimension formula. Here it is two, so $d=3-2=1$. We construct a
nonzero class in this degree below.
\end{example}

\subsection{Construction and survival of top classes}

For a compatible coefficient $Y$, let $C_i$ be the compact invariants in
$\bigwedge^i\mathfrak p\otimes\mathcal F\otimes Y$. Give $Y$ filtration degree
zero and let $F_sC_i$ consist of chains of polynomial degree at most $s-2i$.
The degree-preserving part of the boundary is the symbol Koszul differential.
Indeed the coefficient action lowers the filtration by two and an oscillator
second derivative lowers it by four. The bracket projects to zero. The following
test will allow us to use the top degree of the symbol complex without assuming
that a filtered spectral sequence degenerates.

\begin{lemma}\label{lem:top-survival}
Let $z\in F_sC_d$ be a cycle. If its image in $\gr_s C_d$ has nonzero value
at some $w\in\mu^{-1}(0)$, then $[z]\ne0$ in $H_d(C_\bullet)$.
\end{lemma}
\begin{proof}
Suppose $\partial y=z$ and let $a$ be the filtration degree of $y$. If $a>s$,
the image of $y$ in $\gr_a C_{d+1}$ is a cycle. The grade bound used in
Lemma~\ref{lem:pdresolution} gives $H_{d+1}(\gr_a C_\bullet)=0$, since
tensoring with $Y$ and taking compact invariants are exact. Lift a primitive
of this symbol to $u\in F_aC_{d+2}$. Then $y-\partial u\in F_{a-1}C_{d+1}$
still has boundary $z$. Repetition gives a primitive in $F_sC_{d+1}$.
Its symbol boundary is a sum of multiples of the coordinates of $\mu$,
which all vanish at $w$. This contradicts the hypothesis.
\end{proof}

To illustrate the test, return to Example~\ref{ex:plane}. In an isotropic
basis of the two-dimensional target space let $x=(x_1,x_2)$ and
$y=(y_1,y_2)$ be the two rows of the matrix. Choose the standard basis
$e_{11},e_{12},e_{22}$ of $S^2\CC^2$ with corresponding quadrics
$2x_1y_1$, $x_1y_2+x_2y_1$, $2x_2y_2$. For the linear half-density
action with trivial coefficient, consider the chain
\[
 z=e_{11}\otimes x_2^2-2e_{12}\otimes x_1x_2+e_{22}\otimes x_1^2 .
\]
This tensor transforms under the source compact group by the square
of the determinant, hence is invariant. Its multiplication boundary is
$2x_1y_1x_2^2-2(x_1y_2+x_2y_1)x_1x_2+2x_2y_2x_1^2=0$.
Every second derivative term contains a derivative in $y$. Thus $z$ is
a cycle, and at $x=(1,0)$, $y=0$ its value is $e_{22}$. Lemma~\ref{lem:top-survival}
proves that $H_1$ is nonzero.

\subsubsection{Cycles for the three lists}
For the general construction we first choose the polynomial and exterior
parts of a degree-$d$ chain. We will then choose a coefficient to cancel the
compact character and make the chain invariant. On a subspace of
$\mathfrak p$ where the symbol form vanishes, contraction of a volume vector
by that form is zero. We choose the subspace to depend on the polynomial
variables, in such a way that the second derivatives vanish as well.

Assume first that every symmetric list has even $N$. We deal with the odd
case by enlarging the target at the end of the next subsection.

For a rectangular list with $t\le a+b$, choose $j+k=t$ realizing the
maximum $uv$ for $u=a-j$, $v=b-k$. Take the kernels $U\subset E$,
$V\subset F$ of the first $j$ rows of $A$ and last $k$ rows of $B$,
respectively. Contract fixed volume vectors of $E,F$ with these rows
to obtain $\alpha\in\det U$, $\beta\in\det V$ on the full-rank locus.
Use the tensor
\[
 Z=\alpha^{\otimes v}\otimes\beta^{\otimes u}
 \in\det(U\otimes V)\subseteq\bigwedge^{uv}(E\otimes F).
\]
Here $\det(U\otimes V)\simeq(\det U)^{\otimes v}\otimes(\det V)^{\otimes u}$
follows by taking determinants of the two change-of-basis matrices. We fix a
sign by ordering the tensor basis lexicographically.
For $u,v>0$ the excluded loci have codimensions $a-j+1=u+1$
and $b-k+1=v+1$ when the rank conditions are nonempty. Thus every
coordinate of $Z$, regular on the locus of full rank, extends to a polynomial
on the affine matrix space by normality. At $u=0$ or
$v=0$ it is the appropriate power of a square determinant, with a
zeroth power equal to one. Its total source character is
$(\det E)^v(\det F)^u$. The symbol vanishes on $U\otimes V$ since
at least one row of each pairing was selected. More explicitly, for
$e\in U$ and $f\in V$, the summand $A_i(e)B_i(f)$ vanishes by its first
factor if $i\leq j$ and by its second factor if $i>j$. Each second derivative
contraction differentiates in an $A_i$ and a $B_i$ with the same index,
whereas the polynomial uses only disjoint sets of indices.
Setting the unused rows to zero gives a null point where $Z\ne0$.
For $t>a+b$ take $Z=1$ and $u=v=0$.

In a Gram list let $N=2l$ and use a Witt basis of $T$. Keep the $l$
rows from one isotropic half. For $l<a$ take their kernel $U$ of
dimension $u=a-l$ and its contracted volume $\alpha$. Use
\[
 Z=\alpha^{\otimes(u+\epsilon)}
 \in
 \begin{cases}
  \det(S^2U) & (\epsilon=1),\\
  \det(\bigwedge^2U)& (\epsilon=-1).
 \end{cases}
\]
The exterior degree is $u(u+\epsilon)/2$. The same extension argument
gives a polynomial of total source character $(\det E)^{u+\epsilon}$.
The Gram form vanishes on $U$, and every derivative contraction uses
an unselected row. As before, setting the other rows to zero realizes a
nonzero value on the null fibre. At $l=a$ in the symmetric case the selected rows give a square
matrix. Use its determinant in exterior degree zero. In all
remaining cases $l\ge a$ use $1$. Thus the determinant exponent is
$(a-l+\epsilon)_+$ throughout.

\subsection{Compact characters and the odd orthogonal factors}

To obtain a relative cycle we must make the total tensor $K$-invariant
and check the coefficient term of its boundary. We first check how the
two lists interact in the oscillator term.

In the two-list cases write $\mathfrak p=\mathfrak p^+\oplus\mathfrak p^-$
for the source summands and let $Z=Z_+\wedge Z_-$ be the product of the
tensors just constructed. For $Y\in\mathfrak p^+$ the oscillator acts by
$d\omega(Y)=M_{q_Y^+}+D_Y^-$, where $M_{q_Y^+}$ multiplies by the symbol on
the first list and $D_Y^-$ differentiates in the second list. The multiplication
part of the boundary contracts $Z_+$ with its symbol and hence vanishes.
For polynomial coefficients $f_+$ of $Z_+$ and $f_-$ of $Z_-$ we have
\[
 D_Y^-(f_+f_-)=f_+D_Y^-f_-=0 .
\]
Indeed every summand of $D_Y^-$ contains a derivative in a row omitted from
$f_-$. This holds also for a square minor in exterior degree zero. If the
second list has no variables, $D_Y^-=0$. For $Y\in\mathfrak p^-$ the
multiplication term contracts $Z_-$, and $D_Y^+(f_+f_-)=f_-D_Y^+f_+=0$
by the same row calculation on the first list.

Include the vacuum in the tensor. To obtain an invariant chain we need a coefficient vector of
inverse compact character killed by the source directions participating
in its exterior tensor. In the one-list cases with orthogonal or
symplectic source compact factors the total character has zero Lie
algebra differential on $\mathfrak k$. It therefore gives a compatible
character with trivial Lie algebra action, including on disconnected
compact groups. For $\GL_a(\CC)$ in the linear model the generator
space is a tensor plus its dual and the vacuum is fixed by $\UU(a)$.
Since $F=E^*$ in this list, the chain has character $\det^{v-u}$.
The coefficient $g\mapsto(\det g/|\det g|)^{u-v}$ cancels this character
and has zero differential on $\mathfrak p$.

For $\OO^*(2)\simeq\UU(1)$ the source is compact and
$\bigwedge^2\CC=0$. The entire relative complex is in degree zero.
Taking the inverse vacuum character as coefficient gives a nonzero
invariant. We henceforth assume $r\geq2$ for the skew-symmetric case.

For the two Gram lists the vacuum exponent on $\mathrm U(r)$ is
$l_+-l_-$, where the two target dimensions are $2l_+,2l_-$ in
complex compact coordinates. This is half the trace on the creation
space. The total exponent is
\[
 x=l_+-l_-+(r-l_++\epsilon)_+-(r-l_-+\epsilon)_+
   =(l_+-r-\epsilon)_+-(l_--r-\epsilon)_+ .
\]
If the positive exterior degree is nonzero then $x\le0$, and if
the negative one is nonzero then $x\ge0$. Take a finite-dimensional
coefficient with a compact line of weight $(-x,\ldots,-x)$ killed by
the positive noncompact directions when $x\le0$, or by the negative
ones when $x\ge0$. Indeed this weight is dominant for the positive
compact roots together with the indicated choice of noncompact roots
in type $C_r$ or $D_r$. Its highest weight vector spans the required
line, since the compact simple coroot pairings vanish. Integral
coordinates give the requisite compact action, up to a component
character of the covering group matching the vacuum. At $x=0$ take
trivial Lie algebra action.

For the unitary pair write $u_+,v_+$ and $u_-,v_-$ for the two
rectangular choices. Let $\epsilon_0\in\{0,1\}$ be the parity of $P+Q$
and use $\chi(g,z)=z$ from Section~\ref{sec:covers}. Work with the linear
oscillator $\omega\otimes\chi^{-1}$, so the common scalar shift on the
two compact factors is $b_0=-\epsilon_0/2$. The total exponents are
\[
 x=b_0+(P-Q)/2+v_+-v_-,\qquad
 y=b_0-(P-Q)/2-u_++u_-.
\]
Both are integers since $P-Q$ has parity $\epsilon_0$. Using
$u_++v_+=(p+q-P)_+$ and $u_-+v_-=(p+q-Q)_+$ gives
$x-y=(P-p-q)_+-(Q-p-q)_+$. Use the extremal line of
weight $((-x)^p,(-y)^q)$, with superscripts denoting repetitions,
in the finite-dimensional $\mathfrak{gl}_{p+q}$-module of dominant
rearrangement.
The line is killed by the upper noncompact block when $x\le y$ and
by the lower when $x\ge y$, exactly as needed whenever the corresponding
exterior degree is nonzero.
Indeed a positive exterior degree in the first list implies $P<p+q$,
and in the second implies $Q<p+q$. If $Y_{\rm lin}$ is the linear
coefficient just constructed, its counterpart for the original oscillator
is $Y_{\rm lin}\otimes\chi^{-1}$ by \eqref{eq:twist}.

In each case the relative bracket term is zero, the oscillator terms
vanish by the two contraction calculations, and the coefficient term
vanishes by the compact line construction. The null points of the lists give a point of the product
null fibre, where the exterior product has nonzero value. Thus
Lemma~\ref{lem:top-survival} applies.

\subsubsection{Odd orthogonal target factors}
Every odd orthogonal target factor in a symmetric list can be
enlarged by one dimension without changing $d$, since
$s_a(2l+1)=s_a(2l+2)$. Do this independently in each odd factor,
retaining the same source. The enlarged symplectic representation
restricted to the source is an orthogonal symplectic direct sum of
the original space and the extra copies. For type~II this is the cotangent direct sum
by columns. Choose compatible polarizations and use the metaplectic double covers on all
three spaces, transferring any scalar twists by \eqref{eq:twist}.

Let $K_{\rm lin}$ be the linear source compact group. Let $K$, $K_{\rm extra}$ and
$K_{\rm enl}$ denote its pullback covers for the original, extra and enlarged spaces.
Over the ambient unitary group the metaplectic cover records a square root of the
determinant on the creation space. Indeed the determinant induces an isomorphism
on fundamental groups and the unitary group is a deformation retract of the
symplectic group. Symplectic block sum multiplies these roots and gives a surjection
\[
 \widehat K=K\times_{K_{\rm lin}}K_{\rm extra}\longrightarrow K_{\rm enl},
 \qquad ((k,z),(k,z'))\longmapsto(k,zz').
\]
The kernel is the diagonal subgroup $\{(1,1),(-1,-1)\}$ of the two central sign
groups. It acts trivially on $\cF\otimes\cF_{\rm extra}$. The vacuum characters multiply,
and the creation and annihilation operators on the two summands act on their respective
factors. This identifies the pullback of the enlarged polynomial oscillator with
$\cF\otimes\cF_{\rm extra}$, with diagonal source Lie algebra action.

Let $Y_1$ be the coefficient constructed for the enlarged pair, pulled back along this
surjection. For restriction to the original cover we use the other kernel
$Z_0=\ker(\widehat K\to K)=\{1\}\times\{\pm1\}$. It acts trivially on $\cF$ and
$\mathfrak p$. Averaging first over $Z_0$ gives, in each degree,
\[
 (\textstyle\bigwedge^i\mathfrak p\otimes\cF\otimes
      \cF_{\rm extra}\otimes Y_1)^{\widehat K}
 \simeq
 (\textstyle\bigwedge^i\mathfrak p\otimes\cF\otimes
      (\cF_{\rm extra}\otimes Y_1)^{Z_0})^K .
\]
This commutes with the differential since the kernel is central and the
Lie algebra action on a tensor product is diagonal. The nonzero top class
therefore survives for the original pair. The new coefficient
$(\cF_{\rm extra}\otimes Y_1)^{Z_0}$ is a compatible module with locally
finite $K$-action. Lemma~\ref{lem:pdtest} then supplies
an irreducible Harish--Chandra coefficient for the original pair.

\subsection{Exactness of the degree-zero theta functor}

Vanishing in all positive degrees implies exactness in degree zero. For the
converse we need to kill individual extension classes by embeddings into
finite-length modules. The restriction on length matters because the
projectives used above are usually of infinite length.

\begin{lemma}\label{lem:efface}
Let $A$ be a finitely generated compatible $(\mathfrak g,K)$-module and let $X$
be a finite-length module. For $i>0$, every class in
$\operatorname{Ext}^i_{(\mathfrak g,K)}(A,X)$ maps to zero under some embedding
$X\hookrightarrow X_1$ into a finite-length module. If
$\mathfrak m^lX=0$ for a maximal ideal $\mathfrak m$ of
$Z=Z(U(\mathfrak g))^K$, one can take $X_1$ annihilated by a power of
$\mathfrak m$.
\end{lemma}
\begin{proof}
Choose a finite-dimensional $K$-stable space of generators of $A$. The induced
projective on this space surjects onto $A$, and its kernel is finitely generated
since $U(\mathfrak g)$ is Noetherian. Iteration gives a projective resolution with
finitely generated terms $P_j$. Let $\Omega^i A$ be the kernel at $P_{i-1}$,
where $P_0$ maps to $A$, and let $\Omega^0 A=A$. By dimension shifting a class
$\xi\in\operatorname{Ext}^i_{(\mathfrak g,K)}(A,X)$ is represented by a map
$\Omega^i A\to X$. Pushing out $0\to\Omega^i A\to P_{i-1}\to\Omega^{i-1}A\to0$
along this map gives the first short exact sequence of its Yoneda extension,
\[
 0\longrightarrow X\xrightarrow{j} E_{i-1}
 \longrightarrow\Omega^{i-1}A\longrightarrow0 .
\]
Here $E_{i-1}$ is finitely generated as a quotient of $P_{i-1}\oplus X$.
Pushing out once more along $j$ splits this sequence, since addition
$E_{i-1}\amalg_X E_{i-1}\to E_{i-1}$ retracts the new inclusion. Hence
$j_*\xi=0$ by the Yoneda product, also when $i=1$.

Let $J\subset Z$ be the product of the kernels of the central characters of the
simple factors of $X$, counted with multiplicity. Then $J$ has finite codimension
and $JX=0$. Artin--Rees as in Lemma~\ref{lem:pdtest} gives
$j(X)\cap J^N E_{i-1}\subseteq Jj(X)=0$ for $N$ sufficiently large. Thus the
composite $X\xrightarrow{j}E_{i-1}\to X_1=E_{i-1}/J^N E_{i-1}$ is injective
and kills $\xi$. Theorem~\ref{thm:hc-length} and the argument following it
give finite length of $X_1$. If $\mathfrak m^lX=0$, use
$J=\mathfrak m^l$ in the same construction. Then $\mathfrak m^{lN}X_1=0$,
so every simple factor of $X_1$ has central character $Z\to Z/\mathfrak m$.
\end{proof}

\begin{theorem}\label{thm:pdall}
For every ordered pair in Table~\ref{tab:pdall}, let $d$ be the number of
source quadrics minus the codimension of their common zero set in $\mathbb W$.
Then
\begin{align*}
 \operatorname{pd}_{(\mathfrak g,K)}\cF
 &=\max\{i:\operatorname{Ext}^i_{(\mathfrak g,K)}(\cF,X)\ne0
                       \text{ for some }X\}\\
 &=\max\{i:H_i(\mathfrak g,K;\cF\otimes X^\vee)\ne0\text{ for some }X\}=d,
\end{align*}
where $X$ ranges over the irreducible Harish--Chandra modules.
In particular, projectivity holds precisely when the symbol quadrics
form a regular sequence. The same condition characterizes exactness of
the full algebraic lift on finite-length modules.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:pdresolution} gives the upper bound. The cycles constructed
above give nonzero homology in degree $d$ for a compatible coefficient, also
after restriction from the enlarged oscillator in the odd cases. By
Lemma~\ref{lem:pdtest} an irreducible coefficient detects this degree.
Write the irreducible coefficient as $X^\vee$. Lemma~\ref{lem:ext-dual} identifies the
dual of the nonzero homology with $\operatorname{Ext}^d_{(\mathfrak g,K)}(\cF,X)$.
This proves both maxima. Since the quadrics are
homogeneous, we can test regularity at the homogeneous maximal ideal of
$R$. Indeed any nonzero graded kernel of multiplication on a successive
quotient survives this localization. The Cohen--Macaulay criterion
\cite[Tag~02JN]{Stacks} identifies regularity with codimension
$\dim\mathfrak p$ of their common zero set, that is, $d=0$.
This includes the empty sequence for a compact source.

Suppose that $Y\mapsto H_0(\mathfrak g,K;\cF\otimes Y)$ is exact on
finite-length modules. Taking a $\tau$-multiplicity, replacing $Y$ by $X^\vee$
and dualizing, Lemma~\ref{lem:ext-dual} gives exactness of
$\Hom_{\mathfrak g,K}(A_\tau,X)$ in $X$. Since $A_\tau$ is finitely generated
by Lemma~\ref{lem:pdresolution}, Lemma~\ref{lem:efface} applies with $A=A_\tau$.
Fix $\eta\in\operatorname{Ext}^i(A_\tau,X)$ with $i>0$. Choose an embedding
$X\hookrightarrow X_1$ killing $\eta$ and let $X_2=X_1/X$. All three modules
have finite length. The long exact sequence contains
\[
 \operatorname{Ext}^{i-1}(A_\tau,X_1)\longrightarrow
 \operatorname{Ext}^{i-1}(A_\tau,X_2)\xrightarrow{\partial}
 \operatorname{Ext}^{i}(A_\tau,X)\longrightarrow
 \operatorname{Ext}^{i}(A_\tau,X_1).
\]
Thus $\eta\in\operatorname{im}\partial$. For $i=1$ the first arrow is surjective by
exactness of $\Hom_{\mathfrak g,K}(A_\tau,-)$. For $i>1$ the second group
vanishes by induction on $i$. In both cases $\eta=0$.
Since $\cF=\bigoplus_\tau A_\tau\otimes\tau$, the Ext groups for $\cF$
are products of these groups tensored with $\tau^*$ and vanish as well.
The computed maximum forces $d=0$. Conversely, when $d=0$ all positive
homology vanishes by Lemma~\ref{lem:pdresolution}, so the long exact
sequence gives exactness in degree zero.
\end{proof}

\subsection{All degrees at a fixed compact type}

We now keep the target type fixed while passing from one nonzero homology
group to the next. The source modules will all have the same character of
$Z=Z(U(\mathfrak g))^K$.

\begin{corollary}\label{cor:all-degrees}
For each ordered pair in Table~\ref{tab:pdall}, there exist an irreducible
$K'$-type $\tau$ and a character $\chi$ of $Z$ such that
\[
 \{i\ge0:\Hom_{K'}(\tau,\Theta_i(X))\ne0
       \text{ for some }X\in\operatorname{Irr}_\chi(\mathfrak g,K)\}
    =\{0,1,\ldots,d\}.
\]
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:pdall} choose a simple module $X_d$ with
$\Theta_d(X_d)\ne0$. Let $\chi$ be its character of $Z$ and choose a
$K'$-type $\tau$ in $\Theta_d(X_d)$. Let $A_\tau=\Hom_{K'}(\tau,\cF)$.
The projection to a compact type is exact and commutes with the relative
differential. For each finite-length $X$, Lemma~\ref{lem:ext-dual} thus gives
\begin{equation}\label{eq:fixed-type}
 \Hom_{K'}(\tau,\Theta_i(X))^*
 \simeq H_i(\mathfrak g,K;A_\tau\otimes X^\vee)^*
 \simeq\operatorname{Ext}^i_{(\mathfrak g,K)}(A_\tau,X).
\end{equation}
The right side vanishes for $i>d$ by Lemma~\ref{lem:pdresolution}. If $d=0$
the choice of $X_d$ proves the claim.

Suppose $1\le i\le d$ and choose a nonzero class
$\xi\in\operatorname{Ext}^i_{(\mathfrak g,K)}(A_\tau,X_i)$ for a simple
$X_i$ of character $\chi$. By Lemma~\ref{lem:pdresolution}, $A_\tau$ is
finitely generated. Apply Lemma~\ref{lem:efface} with $\mathfrak m=\ker\chi$.
It gives an embedding $X_i\hookrightarrow Y$ killing $\xi$, with $Y$ of finite
length and $\mathfrak m^NY=0$ for some $N$. Let $Q=Y/X_i$. The exact sequence
\[
 \operatorname{Ext}^{i-1}(A_\tau,Q)
   \xrightarrow{\partial}\operatorname{Ext}^i(A_\tau,X_i)
   \longrightarrow\operatorname{Ext}^i(A_\tau,Y)
\]
shows that $\xi$ lifts to a nonzero element of the first group. Take a
composition series $0=Q_0\subset\cdots\subset Q_m=Q$. For the first $j$
with $\operatorname{Ext}^{i-1}(A_\tau,Q_j)\ne0$, the exact sequence for
$0\to Q_{j-1}\to Q_j\to Q_j/Q_{j-1}\to0$ gives an injection
\[
 \operatorname{Ext}^{i-1}(A_\tau,Q_j)\hookrightarrow
 \operatorname{Ext}^{i-1}(A_\tau,Q_j/Q_{j-1}).
\]
The simple module $X_{i-1}=Q_j/Q_{j-1}$ is killed by $\mathfrak m^N$,
so its character is $\chi$. The covering kernel acts on $X_{i-1}$ by the
required character, since the nonzero group in \eqref{eq:fixed-type}
requires the characters to match. Descending from $d$ to zero in this way
and using \eqref{eq:fixed-type} proves the assertion.
\end{proof}

\subsection{The trivial coefficient for general linear groups}

For the application in Section~\ref{sec:type-two} we need two facts
about the trivial coefficient of $\GL_a(F)$ with target $\GL_b(F)$.
We first compute the part of the algebraic lift fixed by $K'$ for $b\ge a$.
In the model \eqref{pre:density} the Gaussian is fixed by $K\times K'$.
Let $v_0$ denote its Fock image, the constant polynomial $1$.

\begin{lemma}\label{lem:target-invariants}
Let $F=\RR,\CC$ or $\HH$ and $b\ge a$. The map
\[
 U(\mathfrak g)\otimes_{U(\mathfrak k)}\mathbf1
 \longrightarrow\cF^{K'},\qquad u\otimes1\longmapsto u v_0
\]
is an isomorphism. In particular $\Theta_i(\mathbf1)^{K'}=0$ for $i>0$
and $\dim \Theta_0(\mathbf1)^{K'}=1$.
\end{lemma}
\begin{proof}
Give $\mathfrak p$ degree two in the PBW filtration. Taking $K'$-invariants
commutes with passage to the associated graded. The graded map is
$S(\mathfrak p)\to\CC[\mathbb W]^{K'}$, given by $Y\mapsto q_Y$.
The generators of the invariant ring in Section~\ref{sec:pdall} give
surjectivity. To see injectivity, we realize every element of
$\mathfrak p^*$ as a value of the symbol map.

For $F=\RR$ the symbol is a symmetric Gram matrix. Over $\CC$ any
symmetric form is congruent to $\operatorname{diag}(I_j,0)$ for
$j\le a\le b$, which is realized by $j$ orthonormal columns and zero
columns. For $F=\HH$ the symbol is alternating on $\CC^{2a}$.
A form of rank $2j$ is obtained by using $j$ symplectic pairs in
$\CC^{2b}$ and sending its radical to zero. For $F=\CC$ we obtain
any $a$ by $a$ matrix $C$ as $A^t B$ by taking the first $a$ rows of
$A,B$ to be $I_a,C$ and all other rows zero. Thus there are no polynomial
relations among the symbols. The graded isomorphism lifts to the stated
isomorphism by induction on filtration degree.

The functor of $K'$-invariants is exact on the polynomial complex and
commutes with its differential. Its image is the relative complex for
$\cF^{K'}$, which is induced from the trivial $K$-module and hence
projective. Its degree-zero coinvariants are $\CC$ by induction
adjunction, and its positive homology vanishes by \eqref{eq:ind-tensor}.
\end{proof}

\begin{lemma}\label{lem:critical-cycles}
Let $a\ge2$ and $b=2a-2$. For each of the three choices of $F$ the relative
complex with trivial coefficient has degree-one cycles $f^m z$,
$m\ge0$, whose homology classes are linearly independent.
\end{lemma}
\begin{proof}
We use the rows of Section~\ref{sec:symbols}. In each case we construct
a polynomial vector $z$ in $\mathfrak p\otimes\cF$ and a quadratic
polynomial $f$. Contracting a volume vector by a list of independent
rows gives a nonzero volume vector in their common kernel.

For $F=\RR$ let $E=\CC^a$. Choose a Witt basis of the orthogonal
target space and retain the $a-1$ rows $A_i\in E^*$ in one isotropic
half. Contract a volume vector of $E$ by these rows to obtain
$\alpha\in E$. Let $z=\alpha^2\in S^2E$ and $f=(A_1,A_1)$, where
the pairing is the complex bilinear extension of the source orthogonal
form on covectors. The character of $z$ on $\OO(a)$ is $\det^2=1$.
Take the retained rows to be the first $a-1$ coordinate covectors.

For $F=\CC$ the two source spaces are $E=\CC^a$ and $E^*$.
Retain $A_1,\ldots,A_{a-1}\in E^*$ and $B_a,\ldots,B_{2a-2}\in E$.
Contract volume vectors of $E$ and $E^*$ by these respective lists to
obtain $\alpha\in E$ and $\beta\in E^*$. Let
$z=\alpha\otimes\beta$ and $f=A_1(B_a)$. The determinant characters
cancel. Choose the retained rows to be the first $a-1$ coordinate
covectors and their dual vectors, in the same order.

For $F=\HH$ let $E=\CC^{2a}$. Retain the $b$ rows $A_i\in E^*$ in
one half of a symplectic basis of the target space. Contract a volume
vector of $E$ by these rows to obtain $z\in\bigwedge^2 E$ and let
$f=\langle A_1,A_2\rangle$ for the symplectic form on $E^*$.
The source compact group $\Sp(a)$ preserves the volume vector. Choose the rows
to be independent, starting with a symplectic pair.

In all three cases $f$ is $K$-invariant, so $f^m z$ is a relative
chain. The multiplication part of the boundary is zero. In the Gram
cases each pairing contains a retained row, which kills every vector
in the common kernel. In the rectangular case $A_i(\alpha)=0$ for
$i<a$ and $B_i(\beta)=0$ for $i\ge a$. These polynomial identities
extend from the full rank locus. Each second derivative differentiates
in at least one unused row, even after multiplication by $f^m$. Thus
the chains are cycles.

Set the unused rows equal to zero and take the retained rows as above.
This gives a point of $\mu^{-1}(0)$ at which $z\ne0$ and $f\ne0$.
Since $d=1$, Lemma~\ref{lem:top-survival} applies to any nonzero
finite linear combination of the cycles. Its highest term is a nonzero
multiple of the term with largest $m$, which is nonzero at this point.
\end{proof}

\section{Comparison of algebraic and smooth theta homology}\label{sec:compare}

Let $H=G'$ be the target. Fix an irreducible $K'$-type $\tau$. The
polynomial and smooth multiplicity spaces
$\Hom_{K'}(\tau,\cF)$ and $\Hom_{K'}(\tau,\omega)$ are usually infinite
dimensional. They become a Harish--Chandra module and its globalization when
viewed as representations of the group paired with $K'$. The projection from
the complexified tangent space of the source to the holomorphic tangent space
of the larger group is an isomorphism. We use it to compare the homology
of the two multiplicity spaces with principal series coefficients. If a
character used to realize the source action does not extend to this larger
group, we first transfer it to the source coefficient by \eqref{eq:twist}.

The proof has two reductions. We replace the multiplicity space by modules
induced from the antiholomorphic parabolic of $L$, and the source coefficient
by principal series for $G$. For these two inputs we construct a contracting
homotopy on the smooth side. It identifies the surviving generators with
the polynomial generators in degree zero. We then pass back to both original
modules by exact sequences.

\subsection{The compact partner and a real slice}
Write $G_0$ and $K'_0$ for the linear images of the source and of the target compact
group. Let $L_0$ be the connected linear group in the second column below. It acts on
$W$ commuting with $K'_0$, and the source action factors through a homomorphism
$\iota:G_0\to L_0$. For the three two-list rows we take two copies of the source with
opposite complex structures and use the diagonal map. If one list is absent, the
corresponding copy acts trivially on $W$. This convention keeps both tangent summands.

Let $L\to L_0$ be the identity component of the pullback of $\operatorname{Mp}(W)$ to
$L_0$. Let $K_L$ be the inverse image of the standard maximal compact subgroup and let
$\mathfrak l=\mathfrak p_L^+\oplus\mathfrak k_L\oplus\mathfrak p_L^-$
be the complexified Lie algebra of $L$. We choose the signs so that
$\mathfrak p_L^+$ acts by multiplication and $\mathfrak p_L^-$ by second
derivatives. In a matrix realization with positive and negative subspaces,
a matrix $Z$ represents the graph $\{(Zv,v)\}$. The upper right block
then parametrizes the holomorphic tangent at $Z=0$.
Use
$\operatorname{Mat}_{u,v}$, $\operatorname{Sym}_u$ and $\operatorname{Alt}_u$
for complex rectangular, symmetric and skew matrices, each with its open
operator norm unit ball. On products take the maximum norm. In graph
coordinates let $\vartheta$ be conjugation by the block sign matrix.
For $J_s=\left(\begin{smallmatrix}0&I_s\\-I_s&0\end{smallmatrix}\right)$
let $\sigma_{s,t}(Z)=J_s\overline ZJ_t^{-1}$, and let
$\sigma_{\rm ex}(Z_1,Z_2)=(Z_2^*,Z_1^*)$. Here $*$ denotes conjugate
transpose. The last column specifies the real structure on the upper block.
\[
\begin{array}{c|c|c|c}
 G_0 & L_0 &\mathfrak p_L^+&\sigma(Z)\\ \hline
 \mathrm U(p,q)&\mathrm U(p,q)^2&
 \operatorname{Mat}_{p,q}\oplus\operatorname{Mat}_{q,p}&\sigma_{\rm ex}(Z)\\
 \mathrm{Sp}_{2r}(\mathbb R)&\mathrm{Sp}_{2r}(\mathbb R)^2&
 \operatorname{Sym}_r\oplus\operatorname{Sym}_r&\sigma_{\rm ex}(Z)\\
 \mathrm O^*(2r)&\mathrm{SO}^*(2r)^2&
 \operatorname{Alt}_r\oplus\operatorname{Alt}_r&\sigma_{\rm ex}(Z)\\
 \mathrm O(p,q)&\mathrm U(p,q)&\operatorname{Mat}_{p,q}&\overline Z\\
 \mathrm{Sp}(p,q)&\mathrm U(2p,2q)&\operatorname{Mat}_{2p,2q}&\sigma_{p,q}(Z)\\
 \mathrm O_a(\mathbb C)&\mathrm{SO}^*(2a)&\operatorname{Alt}_a&\overline Z\\
 \mathrm{Sp}_{2a}(\mathbb C)&\mathrm{Sp}_{4a}(\mathbb R)&\operatorname{Sym}_{2a}&
       \sigma_{a,a}(Z)\\
 \mathrm{GL}_a(\mathbb R)&\mathrm{Sp}_{2a}(\mathbb R)&\operatorname{Sym}_a&\overline Z\\
 \mathrm{GL}_a(\mathbb H)&\mathrm{SO}^*(4a)&\operatorname{Alt}_{2a}&\sigma_{a,a}(Z)\\
 \mathrm{GL}_a(\mathbb C)&\mathrm U(a,a)&\operatorname{Mat}_{a,a}& Z^*
\end{array}
\]

\begin{lemma}\label{lem:slice}
In compatible orthonormal graph coordinates the projection
$\mathfrak p\to\mathfrak p_L^+$ is an isomorphism. Its inverse $T$ satisfies
\[
 T(Z)=\begin{pmatrix}0&Z\\ \sigma(Z)^*&0\end{pmatrix},\qquad
 \|T(Z)\|=\max\{\|Z\|,\|\sigma(Z)\|\}=\|Z\|,\qquad T(Z)^3\in\mathfrak p.
\]
In the two-factor cases this equality is understood with respect to the maximum
norm on the full product.
The real tangent projects onto the maximal totally real subspace
$\sigma(Z)=Z$, where $T(Z)$ is self-adjoint.
\end{lemma}
\begin{proof}
In each nonempty single list the creation quadrics of
Section~\ref{sec:pdall} are linearly independent. For rectangular and
symmetric lists a single occupied slot detects each coefficient by
polarization. For the alternating list one symplectic pair of slots
evaluates the alternating form on any two vectors. The quadrics span all the
pairings of the indicated symmetry, giving the projection isomorphism.
Indeed, splitting the creation space and its dual gives the graph
representation of the compact commutant tensored with the defining
compact space in the orthogonal and symplectic cases. For a unitary
compact group one adds the dual graph tensored with the dual space.
In the doubled case let $L_0=L_1\times L_2$, with the two copies of the
source carrying opposite complex structures. Write the complexified tangent
of the source as $\mathfrak p^+\oplus\mathfrak p^-$. The differential of the
diagonal map followed by holomorphic projection is
\[
 \mathfrak p\longrightarrow\mathfrak p_{L_1}^+\oplus\mathfrak p_{L_2}^+,
 \qquad Y^++Y^-\longmapsto(Y^+,Y^-),
\]
since the second holomorphic tangent is $\mathfrak p^-$. This is an isomorphism
even if one list is absent. In that case its copy still occurs in $L_0$ and in
the diagonal map, although its action on $W$ is trivial and all its creation
quadrics are zero. Interchanging the graph summands in the second
copy sends the real diagonal to $(Z_1,Z_1^*)$.

Real tangent operators are self-adjoint.
Thus on complexifying, the lower block is $\sigma(Z)^*$ for the
conjugation fixing the projected real tangent.

For $\mathrm O(p,q)$ the real upper block is real rectangular.
We give the matrix identifications for the remaining rows. All matrices in
the single-list cases can be taken inside the unitary group of the form
$\operatorname{diag}(I,-I)$. For the symmetric and skew-symmetric coordinates
one also preserves the bilinear form
$B_\epsilon=\left(\begin{smallmatrix}0&I\\\epsilon I&0\end{smallmatrix}\right)$,
with $\epsilon=-1$ and $+1$, respectively.

Represent a quaternionic matrix $X+Y\mathbf j$ by
$\left(\begin{smallmatrix}X&Y\\-\overline Y&\overline X\end{smallmatrix}\right)$.
This identifies $\Sp(p,q)$ with the subgroup of $\UU(2p,2q)$ formed by the
block matrices $g$ satisfying
\[
 g\,\operatorname{diag}(J_p,J_q)
   =\operatorname{diag}(J_p,J_q)\overline g .
\]
A real tangent vector has upper block $Z$ with $ZJ_q=J_p\overline Z$ and
lower block $Z^*$. Conversely every such $Z$ gives a tangent vector by
differentiating the two defining forms. This proves the asserted real structure
without a choice of phase.

For the square blocks let $\check g=(g^*)^{-1}$ and let $R$ be a unitary
matrix of the same size as $g$. Consider the change of basis
\[
 C_R=\frac{1}{\sqrt2}\begin{pmatrix}I&I\\ R^{-1}&-R^{-1}\end{pmatrix},
 \qquad
 \iota_R(g)=C_R\begin{pmatrix}g&0\\0&\check g\end{pmatrix} C_R^{-1}
 =\frac12\begin{pmatrix}
 g+\check g &(g-\check g)R\\
 R^{-1}(g-\check g)&R^{-1}(g+\check g)R
 \end{pmatrix}.
\]
Conjugating the Hermitian form by $C_R$ gives
$C_R^*\operatorname{diag}(I,-I)C_R=B_1$, preserved by
$\operatorname{diag}(g,\check g)$. A self-adjoint tangent matrix $S$ of the
source thus gives the graph operator with upper block $Z=SR$ and lower block
$R^{-1}S$.

For type~II we check the polarization in this calculation. Let
$U=\Hom_F(F^b,F^a)$ and identify its real dual with $U$ by the real
Hilbert--Schmidt inner product. On $U\oplus U^*$ the source acts by
$\operatorname{diag}(g,\check g)$ and the positive complex structure is
$J_0=\left(\begin{smallmatrix}0&-I\\I&0\end{smallmatrix}\right)$.
Let $\lambda\in\{i,-i\}$ be the eigenvalue on the creation space.
On the complexification let $D_\lambda=\operatorname{diag}(I,\lambda I)$.
It commutes with the diagonal action, and
\[
 D_\lambda J_0D_\lambda^{-1}=\lambda B_1,\qquad
 (C_R D_\lambda)J_0(C_R D_\lambda)^{-1}
   =\operatorname{diag}(\lambda I,-\lambda I).
\]
The first graph summand is therefore the creation space. The upper
right block maps the annihilation space into it. Here the matrices act
on the source multiplicity spaces, with the identity on the compact
target slots. For $F=\CC$ the second summand of the complexified real
matrix space gives the dual graph. In a bilinear form pairing
the two cotangent summands the extra phase multiplies both off-diagonal
blocks by the same scalar $\lambda$, which leaves its isometry group unchanged.

For $\GL_a(\HH)$ take $R=J_a$ and $gJ_a=J_a\overline g$. We obtain
\[
 C_R^t B_1 C_R=\begin{pmatrix}0&J_a\\-J_a&0\end{pmatrix},
 \qquad g^tJ_a\check g=J_a .
\]
Thus $\iota_R$ embeds $\GL_a(\HH)$ into $\mathrm{SO}^*(4a)$, since the
image is connected. At the tangent level $S^*=S$ and $SJ_a=J_a\overline S$.
Consequently
\[
 Z^t=-J_a\overline S=-SJ_a=-Z,\qquad
 J_a\overline ZJ_a^{-1}=J_a\overline S=Z.
\]
Conversely a skew matrix fixed by $\sigma_{a,a}$ gives the self-adjoint
quaternionic matrix $S=ZJ_a^{-1}$. The graph operator is unitarily conjugate
to $\operatorname{diag}(S,-S)$. It has norm $\|S\|=\|Z\|$, and its cube is
the graph operator for $S^3J_a$.

For the two complex isometry groups we verify the identification with the original
oscillator. Let $V=E\otimes T$ be the complex tensor space. On the two factors let
the matrices of the bilinear forms be $(M,N)=(I_a,J_b)$ for $\OO_a(\CC)$ and
$(M,N)=(J_a,I_b)$ for $\Sp_{2a}(\CC)$. Let $B=M\otimes N$. Then $B^t=-B$ and
$B^2=-I$. In coordinates with real symplectic form $\operatorname{Re}(u^t Bv)$,
the positive complex structure is $u\mapsto-B\overline u$, since pairing $u$
with its image gives $\|u\|^2$. Let $\lambda\in\{i,-i\}$ be its eigenvalue
on the creation space for the chosen character. On complexifying the underlying real
space $W=V_{\RR}$, use the coordinates
\[
 W_{\CC}=V\oplus\overline V\longrightarrow V\oplus V,
 \qquad (x,\overline y)\longmapsto(x,\lambda B\overline y).
\]
The source acts on the second copy by $M\overline gM^{-1}=\check g$, whereas a
compact target element $h$ acts there by $N\overline hN^{-1}=\check h=h$. Thus the
source acts on the multiplicity space by $\operatorname{diag}(g,\check g)$.

In these coordinates the symplectic form has matrix
$\tfrac12\operatorname{diag}(B,-B)$ and the complex structure sends $(x,y)$ to
$\lambda(y,x)$. Applying $C_R$ on the multiplicity space makes the latter
$\operatorname{diag}(\lambda I,-\lambda I)$. Thus the first graph summand is the
creation space, and the upper block acts by multiplication by quadrics. To check
the forms, let $\epsilon=1$, $R=-iI$ in the orthogonal case and $\epsilon=-1$,
$R=iJ_a$ in the symplectic case. Then
\[
 C_R^t B_\epsilon C_R=\operatorname{diag}(iM,-iM).
\]
Consequently the complexified symplectic form in graph coordinates is
$(2i)^{-1}B_\epsilon\otimes N$. Real conjugation before applying $C_R$ sends
$(x,y)$ to $(-\lambda B\overline y,\lambda B\overline x)$. Pairing with this
conjugation gives, up to a nonzero scalar, the Hermitian form with matrix
$B_1\otimes I_T$, hence $\operatorname{diag}(I,-I)\otimes I_T$ in graph coordinates.
Preserving both forms therefore preserves the real structure. This realizes the
stated actions of $\mathrm{SO}^*(2a)$ and $\Sp_{4a}(\RR)$ on $W$. In the orthogonal
case $\det g=\pm1$, so $\det\iota_R(g)=\det g\det\check g=1$ on both components.

For $\Sp_{2a}(\CC)$, $S^tJ_a=-J_a S$ and $S^*=S$, so $Z=iSJ_a$ satisfies
$Z^t=Z$ and $\sigma_{a,a}(Z)=Z$. For $\OO_a(\CC)$ the identities $S^t=-S$ and
$S^*=S$ give the real skew block $-iS$. In the remaining general linear rows use
$R=I$. This gives real symmetric matrices for $\GL_a(\RR)$ and Hermitian matrices
for $\GL_a(\CC)$. In each case the projected real tangent equals
the fixed subspace by real dimension. These calculations include zero
tangent spaces.

Every listed involution preserves the operator norm and satisfies
$\sigma(Z\sigma(Z)^*Z)=\sigma(Z)Z^*\sigma(Z)$. The product inside
$\sigma$ retains the required transpose symmetry in each symmetric or
alternating block. Hence $T(Z)^3=T(Z\sigma(Z)^*Z)$. The norm of an off-diagonal
block matrix is the larger of the norms of its two blocks. For
$\sigma_{\rm ex}$ the two matrices have upper and lower blocks $(Z_1,Z_2)$
and $(Z_2,Z_1)$, respectively. Their maximum norm is therefore
$\max\{\|Z_1\|,\|Z_2\|\}=\|Z\|$. The same block calculation gives the asserted
norm in the single-factor cases.
\end{proof}

\begin{lemma}\label{lem:compact-partner}
Let $A_\tau=\Hom_{K'}(\tau,\cF)$. As an $(\mathfrak l,K_L)$-module it has
finite length and is locally finite under $\mathfrak k_L+\mathfrak p_L^-$.
Its smooth globalization as a representation of $L$ identifies with
$\Hom_{K'}(\tau,\omega)$, compatibly with the original inclusion.
\end{lemma}
\begin{proof}
The action of $L$ commutes with the full inverse image of $K'_0$. Indeed the
linear actions commute, so the commutator with a fixed lift of any element of
$K'_0$ is a continuous map from $L$ to the central sign group. It equals one at the
identity and $L$ is connected. This also treats disconnected orthogonal factors.

We specify how the two source actions are compared. With $\widetilde G\to G_0$
the original metaplectic pullback, let
\[
 G^\sharp=\widetilde G\times_{L_0} L,\qquad
 p:G^\sharp\to\widetilde G,\qquad q:G^\sharp\to L,
\]
where $\widetilde G\to L_0$ is the composite through $\iota$. On this common finite
cover of $G_0$ the two oscillator actions implement the same symplectic maps. Their
ratio is a scalar character $\chi$ by uniqueness of the Heisenberg intertwiner.
Write $p^*\omega_{\widetilde G}=\chi\otimes q^*\omega_L$. For a source coefficient
$Y$ the identification
\[
 q^*\omega_L\otimes(\chi\otimes p^*Y)
    \simeq p^*(\omega_{\widetilde G}\otimes Y)
\]
holds also on polynomials and on completed smooth tensors. The kernel of $p$ acts
trivially on the right. Taking relative chains with the inverse image of the source
compact group therefore gives the original complexes by \eqref{eq:twist}.

In the compact dual pair construction \cite[\S1.2]{EW}, a central
one-parameter subgroup of $K_L$ acts by $e^{it}$ on the creation variables.
In the two-list case the Fock space is the tensor product for the two symplectic
summands. Each linear compact target factor acts on its own summand of $W$.
Use the grading subgroup in each copy with the sign appropriate to its complex structure.
A fixed $K_L$-type thus occurs in only finitely many polynomial degrees.
This gives admissibility. Lemma~\ref{lem:pdresolution} gives finite generation over
$U(\mathfrak g)$ and hence over $U(\mathfrak l)$, so $A_\tau$ has finite length.
The degree filtration gives local finiteness since $\mathfrak p_L^-$ lowers degree
and $\mathfrak k_L$ preserves it.

Each joint $K_L\times K'$ projection is continuous and has finite-dimensional image
on the polynomial space. Density of polynomials in the smooth oscillator shows that
the smooth projection has the same image. The multiplicity $\Hom_{K'}(\tau,\omega)$
inherits smoothness and moderate growth by restriction to $L$, and its compact-finite
part is $A_\tau$. Uniqueness of globalization in Theorem~\ref{thm:cw} gives the
assertion.

For an absent list, the corresponding linear factor and its canonical connected
lift act trivially on the oscillator. Indeed, if $L_j$ is this factor of $L_0$,
its full pullback is $L_j\times\{\pm1\}$, since its symplectic image is the
identity. The lift $l\mapsto(l,1)$ lies in $L$ by connectedness. The element
$(1,-1)$ of the full pullback acts by $-1$. The central kernel of the full
pullback is treated by the genuine-character convention of Section~\ref{sec:covers}.
\end{proof}

In the restriction arguments, $G$ denotes $G^\sharp$ acting through $q$ on
$L$-modules, and $K$ denotes its maximal compact subgroup. If the source is
compact, Lemma~\ref{lem:slice} gives $\mathfrak p_L^+=0$. Thus $L$ is compact,
$A_\tau^\infty=A_\tau$ is finite dimensional and every finite-length source
coefficient is finite dimensional. On each target type the two complexes
coincide in degree zero and vanish in positive degrees.

\subsection{The distribution dual of a generalized Verma module}
\label{sec:holdual}
Let $L$ be a connected finite cover of a product $L_0$ of groups
$\mathrm U(p,q)$, $\mathrm{Sp}(2n,\mathbb R)$ and $\mathrm{SO}^*(2n)$.
Write $K_L$ for the inverse image of the standard maximal compact subgroup,
and use complexified Lie algebras. Choose the holomorphic tangent space
independently on each factor, so that
\[
 \mathfrak l=\mathfrak p_L^+\oplus\mathfrak k_L\oplus\mathfrak p_L^- .
\]
For any finite-dimensional $K_L$-module $E$ let
\[
 P_+(E)=U(\mathfrak l)\otimes_{U(\mathfrak k_L+\mathfrak p_L^-)}E,
 \qquad \mathfrak p_L^- E=0.
\]
The module $P_+(E)$ has finite length. To see this, split $E$ into
irreducible $K_L$-modules. Each summand gives a highest weight module
for a Borel in the inducing parabolic, with a central character, and
admissibility follows from the compact central grading on
$S(\mathfrak p_L^+)\otimes E$.

The modules $P_+(E)$ will supply generators and relations for $A_\tau$.
Even when $A_\tau$ is irreducible, the induced modules in such a presentation
may be reducible. To see the whole induced module in the smooth calculation, we realize the
generating space $E$ by evaluation at the origin. The free PBW directions
give all derivatives of this evaluation. Together they form the space of
finite jets in the dual of a space of holomorphic sections.

Use graph coordinates with $\mathfrak p_L^+$ in the upper right block of
each factor, interchanging the two summands when reversing its complex
structure. For the unitary group these coordinates are rectangular matrices.
For the other groups use the realization inside $\mathrm U(n,n)$ preserving
the complex bilinear form with matrix
$\left(\begin{smallmatrix}0&I\\ \epsilon I&0\end{smallmatrix}\right)$,
where $\epsilon=-1$ for the symplectic group and $\epsilon=1$ for
$\mathrm{SO}^*(2n)$. The coordinates then satisfy $Z^t=-\epsilon Z$.
Write $D\subset\mathfrak p_L^+$ for the product of open operator norm
unit balls in these spaces. Use the maximum of the factor norms and set
$\delta(Z)=1-\|Z\|$. For any finite-dimensional $B$ define
\[
 \mathcal O_{\mathrm{pol}}(D,B)
 =\underset{a\geq 0}{\mathop{\mathrm{ind\,lim}}}\,
 \left\{f\in\mathcal O(D,B):
       \|f\|_a=\sup_{Z\in D}\delta(Z)^a\|f(Z)\|<\infty\right\},
\]
using the indicated norms and integer exponents.

We specify the bundle action, including the convention on covers. Write
$g$ also for the image in $L_0$ of an element of $L$. For each factor let
\[
 s(Z)=\begin{pmatrix}I&Z\\0&I\end{pmatrix},\qquad
 g\cdot Z=(aZ+b)(cZ+d)^{-1},\qquad
 g=\begin{pmatrix}a&b\\c&d\end{pmatrix}.
\]
For a point factor the coordinate is $0$ and the action on it is trivial.
The matrix $s(g\cdot Z)^{-1}g s(Z)$ lies in the lower block parabolic.
Let $j(g,Z)$ be its Levi projection. The Levi is the complexification of
the linear maximal compact subgroup, a product of general linear groups.
Lift $j$ to its universal cover by following a path to $g$ from the
identity, starting the lift at the identity. The representation on $E^*$
extends to this covering Levi by integrating the complexified differential.
Write $J(g,Z)$ for the image of the lift in $\mathrm{GL}(E^*)$.
A loop in $L$ contributes a deck element constant in $Z$. At $Z=0$ this
element acts trivially on $E^*$, since the loop deforms into $K_L$ by
Cartan decomposition and $j(k,0)$ is the linear image of $k$ there.
Thus $J$ is well defined on $L$, holomorphic in $Z$, and satisfies the
cocycle identity by path lifting. The action on sections is
\[
 (\rho(g)f)(Z)=J(g^{-1},Z)^{-1}f(g^{-1}\cdot Z).
\]

Let $B_j$ be the space of degree $j$ homogeneous polynomials on
$\mathfrak p_L^+$ with values in $E^*$, with the supremum norm on
$\overline D$. The homogeneous expansion of $f$ will be denoted by $\sum_j f_j$.
Define a Fr\'echet space $S$ of sequences $u_j\in B_j^*$ by the seminorms
\[
 q_m(u)=\sum_{j\geq0}(1+j)^m\|u_j\|<\infty,\qquad m=0,1,\ldots .
\]

\begin{lemma}\label{lem:rapid-jets}
The space $S$ is nuclear Fr\'echet, and the pairing
$\sum_j u_j(f_j)$ identifies its strong dual $S'_b$ topologically with
$\mathcal O_{\mathrm{pol}}(D,E^*)$.
\end{lemma}
\begin{proof}
If $D$ is a point only $B_0$ occurs. Otherwise the dimensions of $B_j$
grow at most polynomially. Circle projection
on the ball of radius $1-1/(j+2)$ gives the homogeneous coefficient
bound $\|f_j\|\leq C_a(1+j)^a\|f\|_a$. Conversely,
$\sum_{j\geq0}(1+j)^a t^j\leq C_a(1-t)^{-a-1}$ for $0\leq t<1$.
Consequently the growth space is topologically the inductive limit of
the sequence spaces with norms $\sup_j (1+j)^{-a}\|f_j\|$.
The space $S$ is complete as the intersection of the weighted summable
sequence spaces.
It is nuclear since the maps between weighted completions are nuclear
for sufficiently large differences of exponents, using an Auerbach
basis on each finite block and the dimension bound. The pairing
$\sum_j u_j(f_j)$ identifies $S'_b$ with the above inductive limit.
Indeed the continuous dual is the indicated union by the seminorms
$q_m$, and uniform convergence on bounded sets is continuous on every
step. Conversely a seminorm continuous on every step has bounds $b_j$
on the individual unit balls $B_j$ with $b_j\leq C_m(1+j)^{-m}$ for
every $m$. Truncations converge in a larger step, so the seminorm is
bounded by $\sum_j b_j\|f_j\|$. This is uniform convergence on the bounded
subset $\{\|u_j\|\leq b_j\text{ for all }j\}$ of $S$. The continuous
dual of the growth space is in turn $S$, as is seen by testing on
finitely supported sequences in each weighted unit ball.
\end{proof}

\begin{lemma}\label{lem:dual-action}
The bundle action $\rho$ on $\mathcal O_{\mathrm{pol}}(D,E^*)$ induces a
smooth representation $\pi$ of moderate growth on $S$ by contragredience.
For $Y\in\mathfrak l$ one has $d\pi(Y)=-d\rho(Y)^t$.
\end{lemma}
\begin{proof}
Factors for which the corresponding bounded symmetric domain is a point may be
omitted from the following estimates. Their contribution is a finite-dimensional
representation of a compact group and is therefore uniformly bounded. If $D$ is
a point, $\delta(0)=1$ and $S=B_0^*=E$, so the assertion follows by ordinary
finite-dimensional duality. We henceforth consider only the nontrivial factors
of the domain.

Let $h(g)=1+\|g\|+\|g^{-1}\|$ in the linear realization. First work on one
nontrivial factor, suppressing its index. On the closed ball we have
\[
 \|(cZ+d)^{-1}\|\leq\sqrt{2}\,\|g^{-1}\|,\qquad
 I-(g\cdot Z)^*(g\cdot Z)
 =(cZ+d)^{-*}(I-Z^*Z)(cZ+d)^{-1}.
\]
Indeed $g(Zv,v)$ belongs to the closed negative cone, so its norm is
at most $\sqrt{2}\|(cZ+d)v\|$ and at least $\|g^{-1}\|^{-1}\|v\|$.
This proves the first bound, including at the boundary. Preservation of
the form gives the second identity. The minimum eigenvalue of its
right hand side is at least $(1-\|Z\|^2)/\|cZ+d\|^2$, whence
$2\delta(g\cdot Z)\geq \delta(Z)/\|cZ+d\|^2$ on this factor. Now restore
the indices and let $\delta_j(Z_j)=1-\|Z_j\|$. Since
$\|c_jZ_j+d_j\|\le\sqrt{2}\,h(g)$, the maximum norm on the product gives
\[
 \delta(g\cdot Z)=\min_j\delta_j(g_j\cdot Z_j)
 \ge \frac{\min_j\delta_j(Z_j)}{4h(g)^2}
 =\frac{\delta(Z)}{4h(g)^2}.
\]
The Levi blocks of $j$ and their inverses
have norm bounded by $C h(g)$ by the triangular factorization and
boundedness of $s$ and $s^{-1}$ on the closed balls. On each irreducible
summand the lifted Levi representation is a rational representation
times lifted determinant powers with real exponents. Indeed differences
of successive highest weight entries are integral on each special
unitary factor, and the remaining central weights are real by compactness
and rational by finiteness of the cover. The modulus of such a determinant
power is independent of the lift. Bounding determinants and inverse
determinants therefore gives
\[
 \|J(g,Z)^{\pm1}\|\leq C h(g)^N,\qquad
 \|\rho(g)f\|_a\leq C_a h(g)^{N+2a}\|f\|_a .
\]
In particular $\rho$ acts continuously for fixed $g$ on the inductive
limit and its contragredient defines an action $\pi$ on $S$.

Differentiating the graph formula gives vector fields of degree at
most two and fiber coefficients of degree at most one. Let $D_Y$ denote
this first order operator for $Y\in\mathfrak l_{\RR}$. Cauchy's estimate
on a ball of radius $\delta(Z)/2$ bounds $\|D_Y f\|_{a+1}$ by
$C_{a,Y}\|f\|_a$. Applying this twice and using the preceding bound on
$\rho(\exp(tY))$ for $|t|\le1$, Taylor's formula at each $Z$ gives
\[
 \|\rho(\exp(tY))f-f-tD_Y f\|_{a+2}
 \le C'_{a,Y}|t|^2\|f\|_a .
\]
Thus $d\rho(Y)=D_Y$ in the inductive limit. After complex linear extension,
$d\rho(Y)$ maps $B_j$ into the
sum of the blocks of indices $j-1,j,j+1$, omitting negative indices,
with norm at most $C\|Y\|(1+j)$. For the derivative bound use Cauchy's
estimate on the ball enlarged by $1/(1+j)$ and homogeneity. Thus
$T_Y=-d\rho(Y)^t$ acts continuously on $S$ and
$q_m(T_Yu)\leq C_m\|Y\|q_{m+1}(u)$.

Choose a real compact central element $A$ whose infinitesimal action
on the base generates $Z\mapsto e^{it}Z$ simultaneously on all
nontrivial factors. On a fiber summand of $A$-weight $i\alpha$,
$d\rho(A)$ is $i(\alpha-j)$ on $B_j$. For $f_j$ in that block we have
\[
 |(\pi(g)u)(f_j)|\leq C h(g)^N q_0(u)\|f_j\|,
\]
by the estimate for bounded sections and circle projection. Applying
the same argument with $d\rho(A)^r f_j$ and commuting the derivative
through $\rho(g^{-1})$ gives
\[
 |\alpha-j|^r |(\pi(g)u)(f_j)|
 \leq C_r h(g)^{N+2r} q_r(u)\|f_j\|,
\]
since the derivative on $u$ is, up to sign, $T_{\mathrm{Ad}(g^{-1})A}^r$.
These identities may be tested on the substituted polynomials, which
extend holomorphically across the closed ball by the inverse bound
and local lifting of the Levi factor. There are only finitely many
$\alpha$. Combining the two estimates and taking $r=m+2$ proves
\[
 q_m(\pi(g)u)\leq C_m h(g)^{N+2m+4}q_{m+2}(u).
\]
To check smoothness, test the orbit map on each homogeneous block.
The substituted polynomials depend smoothly on $g$ locally in the
supremum norm on the closed ball, so derivatives along
$g\exp(tY)$ pair with $\pi(g)T_Yu$. Repeating gives the same formula
for iterated derivatives. The rapid bounds just proved, with $m$
increased by one, give locally uniform convergence in $q_m$ of the
truncated orbit maps and all these derivatives. Thus $S$ is smooth
of moderate growth and $d\pi(Y)=T_Y$.
\end{proof}

\begin{lemma}\label{lem:holdual}
There is an $L$-equivariant topological identification
\[
 \big(P_+(E)^\infty\big)'_b \ \simeq\ \mathcal O_{\mathrm{pol}}(D,E^*),
\]
where the left side is the strong dual of the Casselman--Wallach
globalization. The inducing space pairs with a section by evaluation at
zero. The complexified infinitesimal action is the differentiated
holomorphic bundle action.
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:rapid-jets} and~\ref{lem:dual-action} it remains to
identify the Harish--Chandra module of $S$.
The compact central grading shows that the $K_L$-finite vectors are
exactly the finite sums of jets at zero. Evaluations transform as $E$
and are annihilated by $\mathfrak p_L^-$. The action of $\mathfrak p_L^+$
on jets is generated by constant coefficient differentiations, as
upper unipotents translate the graph with identity Levi factor.
By the PBW theorem the map from $P_+(E)$ induced by evaluation is an
isomorphism onto the finite jets. Theorem~\ref{thm:cw} now identifies
$P_+(E)^\infty$ topologically with $S$ by extension of the jet map.
Both the extension and its inverse take bounded sets to bounded sets.
Their transposes therefore identify the strong duals homeomorphically,
and Lemma~\ref{lem:rapid-jets} gives the stated topology on the section
space. Under the pairing $\sum_j u_j(f_j)$ the action on the dual is
$\rho$ by Lemma~\ref{lem:dual-action}, and a jet $u_0=e\in E$ pairs with
$f$ by $f(0)(e)$.
\end{proof}

\subsection{Holomorphic solvable coordinates}
We return to the group $L$ of Lemma~\ref{lem:slice} and the common
cover $G^\sharp$ in the proof of Lemma~\ref{lem:compact-partner}.
We write $G$ for this cover and $K$ for the inverse image of the source
maximal compact subgroup, using the coefficient twist there.
Choose an Iwasawa decomposition $G=KAN$ for the Cartan involution fixed in
Lemma~\ref{lem:slice}. Thus $\mathfrak a_{\RR}$ is maximal abelian in
$\mathfrak p_{\RR}$ and $A=\exp\mathfrak a_{\RR}$ is connected. Let $N$ correspond
to a choice of positive restricted roots. Let $P_0=MAN$ be the resulting minimal
parabolic with $M=Z_K(A)$ compact. Let $\mathfrak b=\mathfrak a\oplus\mathfrak n$
be the complexified Lie algebra of $AN$. Let
$\widetilde{\mathcal B}=\widetilde N\rtimes\widetilde A$ be the simply connected
complex group with Lie algebra $\mathfrak b$. Here $\widetilde N$ is the simply
connected nilpotent group of $\mathfrak n$, and the additive group
$\widetilde A=\mathfrak a$ acts through the exponential of the adjoint action.
The real exponential coordinates on $N$ and $A$ identify $AN$ with a real
subgroup of $\widetilde{\mathcal B}$. Let $r$ be the holomorphic matrix
representation of $\widetilde{\mathcal B}$ integrating the infinitesimal
graph action. Its restriction to $AN$ is the given graph action. Conjugation
by $k\in M$ on $AN$ extends to the automorphism of $\widetilde{\mathcal B}$
with differential $\operatorname{Ad}(k)|_{\mathfrak b}$. We denote this
automorphism by $s\mapsto ksk^{-1}$. The orbit map $s\mapsto r(s)\cdot0$
is defined on the open set where the lower right graph blocks are invertible.

The real solvable group $AN$ acts simply transitively on $G/K$. We need
a holomorphic choice of the group element taking the origin to $Z$, with
control up to the boundary of the larger domain $D$. A matrix factorization
on $D$ will produce that choice. The real slice in Lemma~\ref{lem:slice}
will show that the factors lie in the complexified source group.

The one-dimensional case gives the formula behind the construction.
For $\GL_1(\RR)$ acting on a cotangent space, the domain is the disk
and $T(z)=zS$ with $S=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
The split torus acts through $\exp(tS)$, which sends $0$ to $\tanh t$.
Thus $b(z)=\exp((\operatorname{arctanh}z)S)$, using the branch at zero.
The two eigenvalues of $(1-T)(1+T)^{-1}$ are $(1-z)/(1+z)$ and its
reciprocal. Both lie in the right half-plane. The following argument
replaces these two scalar fractions by the diagonal blocks in Gaussian
elimination.

\begin{proposition}\label{lem:solvable}
There is a holomorphic map $\widetilde b:D\to\widetilde{\mathcal B}$ with
$\widetilde b(0)=1$. Let $b=r\circ\widetilde b$. Then $b(Z)\cdot0=Z$, and
$\widetilde b$ is locally inverse to the orbit map $s\mapsto r(s)\cdot0$.
For $k\in M$ we have
\[
 \widetilde b(kZ)=k\widetilde b(Z)k^{-1},\qquad b(kZ)=k b(Z)k^{-1}.
\]
The matrices $b,b^{-1}$ have polynomial growth in $\delta^{-1}$, and the
$\widetilde A$-coordinate of $\widetilde b$ is $O(\log(2/\delta))$.
\end{proposition}
\begin{proof}
The differential at the identity of $s\mapsto r(s)\cdot0$ is the composite
\[
 \mathfrak b\xrightarrow{\operatorname{pr}_{\mathfrak p}}\mathfrak p
 \xrightarrow{\operatorname{pr}_+}\mathfrak p_L^+ .
\]
The first arrow is an isomorphism by the Iwasawa decomposition
$\mathfrak g=\mathfrak k\oplus\mathfrak b$, and the second by Lemma~\ref{lem:slice}.
Thus $dr$ is injective. We identify $\mathfrak b$, and in particular
$\mathfrak n$ and $\mathfrak a$, with their matrix images under $dr$.
Since $\mathfrak a_{\RR}\subseteq\mathfrak p_{\RR}$, Lemma~\ref{lem:slice} shows
that the split algebra acts by commuting self-adjoint matrices in the graph representations.
Its distinct weight spaces are therefore orthogonal. Order them by decreasing value
on an interior point of the positive chamber separating the weights. In these
blocks $N$ is upper unitriangular and $\vartheta(N)$ is lower unitriangular. Let
\[
 T=T(Z),\qquad H_0=(1-T)(1+T)^{-1}.
\]
The norm assertion of Lemma~\ref{lem:slice} gives
\[
 \|H_0\|\le 2/\delta,\qquad
 \operatorname{Re} H_0=(1+T)^{-*}(1-T^*T)(1+T)^{-1}
       \ \ge\ (\delta/2)1 .
\]
All leading blocks are invertible. The block Gaussian decomposition
$H_0=\ell d u$ with unitriangular outer factors therefore exists holomorphically on $D$. Its factors
and inverses have polynomial bounds. In fact every leading block has inverse of norm at most
$2/\delta$, and a Schur complement $D_1-C_1A_1^{-1}B_1$ has the same accretivity bound by testing
the original form on $(-A_1^{-1}B_1v,v)$. This applies to the diagonal pivots in particular. Finite
elimination proves the asserted estimates and defines a holomorphic principal logarithm of $d$.

We show that these ambient blocks give the required group elements. On the real slice
$\operatorname{arctanh}T$ belongs to the real source tangent. Indeed, if $T^{2j+1}$
belongs to the tangent, the coefficient of $s$ in $(T+sT^{2j+1})^3$ is $3T^{2j+3}$ and
lies in the tangent by Lemma~\ref{lem:slice}. Thus all odd powers belong to it and the
series converges in this finite-dimensional space. Hence
$g=\exp(\operatorname{arctanh}T)$ belongs to $G$, and $\vartheta(g)g^{-1}=H_0$. Write $g=b_1k$ by
Iwasawa decomposition with $b_1=n_1a_1\in NA$, $k\in K$. Then
\[
 H_0=\vartheta(n_1)a_1^{-2}n_1^{-1}.
\]
The three factors are lower unitriangular, positive block diagonal and upper
unitriangular, respectively. Uniqueness therefore gives
$\ell=\vartheta(n_1)$, $d=a_1^{-2}$ and $u=n_1^{-1}$ on the real slice.
There $\log u=-\log n_1\in\mathfrak n_{\RR}$ and
$\log d=-2\log a_1\in\mathfrak a_{\RR}$. The unipotent logarithm is a finite
polynomial in $u-1$, and the principal logarithm of $d$ is holomorphic on $D$.
Project these logarithms to the vector space quotients by $\mathfrak n$ and
$\mathfrak a$, respectively. Both projections vanish on the maximal totally
real slice, hence on the connected domain $D$. Applying the same identity
principle to the matrix entries gives, throughout $D$,
\[
 \log u\in\mathfrak n,\qquad \log d\in\mathfrak a,\qquad
 \ell=\vartheta(u)^{-1},\qquad \vartheta(d)=d^{-1}.
\]
Using the identification by $dr$, define
\begin{align*}
 \widetilde b(Z)&=\exp_{\widetilde N}(-\log u(Z))\,
     \exp_{\widetilde A}\bigl(-\tfrac12\log d(Z)\bigr),\\
 b(Z)&=r(\widetilde b(Z))=u(Z)^{-1}\exp\bigl(-\tfrac12\log d(Z)\bigr).
\end{align*}
Both logarithms vanish at $0$, so $\widetilde b(0)=1$. On the real slice the
formula gives $\widetilde b(Z)=n_1a_1$ in the real subgroup $AN$. On every
weight block $d$ is a scalar in the open right half-plane. Both the scalar
and its reciprocal have polynomial bounds, so its principal logarithm is
$O(\log(2/\delta))$. The weights span $\mathfrak a^*$ since $dr$ is injective.
This proves the estimate for the $\widetilde A$-coordinate and the polynomial
bounds for $b$ and $b^{-1}$.

Since $\vartheta$ acts by $-1$ on $\mathfrak a$ and $T\in\mathfrak p$, we obtain
\[
 \vartheta(b)b^{-1}
 =\vartheta(u)^{-1}\exp(\tfrac12\log d)\exp(\tfrac12\log d)u
 =\ell d u=H_0=\vartheta(1+T)(1+T)^{-1}.
\]
It follows that $\vartheta((1+T)^{-1}b)=(1+T)^{-1}b$. The fixed matrices are
block diagonal in graph coordinates. Hence $(1+T)^{-1}b$ preserves the second
coordinate plane and induces an invertible map on it. As $(1+T)(0,v)=(Zv,v)$,
this proves $r(\widetilde b(Z))\cdot0=Z$. The differential of the orbit map
at $\widetilde b(Z)$ is therefore surjective. Since $\dim_{\CC}\mathfrak b=\dim_{\CC}D$,
the inverse function theorem gives the local inverse. Finally $M$ preserves the
weight blocks and the graph blocks. By uniqueness of the Gaussian decomposition,
$u$ and $d$ transform by conjugation under $M$, and so do their logarithms.
The defining exponentials give equivariance in $\widetilde{\mathcal B}$,
and applying $r$ gives the matrix identity.
\end{proof}

\begin{proposition}\label{prop:contract}
For a finite-dimensional smooth $P_0$-module $B$, the complex
\[
 C^\bullet(\mathfrak b;\mathcal O_{\mathrm{pol}}(D,E^*)\otimes B)
\]
contracts continuously and $M$-equivariantly to $E^*\otimes B$ in degree zero by evaluation at the
origin.
\end{proposition}
\begin{proof}
Let $\eta:\widetilde{\mathcal B}\to\GL(B)$ integrate the complexified differential
of the action of $AN$ on $B$. Its restriction to $AN$ is the given representation.
Use $\widetilde b$ and its matrix image $b$ from Proposition~\ref{lem:solvable}.
Since $b(Z)\cdot0=Z$, the matrix $s(Z)^{-1}b(Z)$ preserves the second
coordinate plane. Its Levi projection has a unique lift to the covering
Levi that takes the value $1$ at $Z=0$, since $D$ is contractible.
Write $J(b(Z),0)$ for the action of this lift on $E^*$. On the real slice
it agrees with the earlier cocycle by uniqueness of the lift along $AN$.
Use the frame
\[
 C(Z)=J(b(Z),0)\otimes\eta(\widetilde b(Z)).
\]
All factors are well defined by the based lifts. Both $C$ and $C^{-1}$ have polynomial growth.
Indeed $s(Z)^{-1}b(Z)$ is lower block triangular with polynomial bounds for itself and its inverse,
and the determinant power estimates in the proof of Lemma~\ref{lem:dual-action}
apply to its Levi blocks. The weights of
$\mathfrak a$ in $B$ are a finite set of generalized weights. Positive root spaces raise them, hence
$\mathfrak n$ acts by strictly triangular matrices in a suitable ordering. Its exponential is
polynomial in logarithmic unipotent coordinates. The split action has polynomial bounds by
Proposition~\ref{lem:solvable}, including generalized weights.

Fix $Z\in D$. For $g$ sufficiently close to $1$ in $AN$, both
$\widetilde b(g\cdot Z)$ and $g\widetilde b(Z)$ lie in the same
neighborhood of $\widetilde b(Z)$ on which the orbit map is injective.
Both have image $g\cdot Z$, so they agree. The Levi lifts agree by
continuity from $g=1$. Hence the cocycle identity gives
$C(g\cdot Z)=(J(g,Z)\otimes\eta(g))C(Z)$. In the frame
$C^{-1}f$ the action is thus substitution $Z\mapsto g^{-1}\cdot Z$. For
$\xi_Y(Z)=\frac{d}{dt}|_0\exp(-tY)\cdot Z$ we obtain
\[
 db_Z(\xi_Y(Z))=-Yb(Z),\qquad
 (-db\,b^{-1})_Z(\xi_Y(Z))=Y .
\]
These identities extend by complex linearity to $Y\in\mathfrak b$. The fields
respect brackets since they act by the differentiated representation. For a
cochain $c$ let $\Phi_j c$ be the holomorphic form defined by
\[
 (\Phi_j c)_Z(\xi_{Y_1},\ldots,\xi_{Y_j})
 =C(Z)^{-1}c(Y_1,\ldots,Y_j)(Z).
\]
The action and bracket terms of the cochain differential are then the two
terms of exterior differentiation, so $\Phi_{j+1}d_{\mathfrak b}=d\Phi_j$.

We check continuity in the norms $\|f\|_a=\sup_Z\delta(Z)^a\|f(Z)\|$, using
fixed norms on the finite-dimensional coefficient and exterior spaces.
Cauchy's estimate on the ball of radius $\delta(Z)/2$ about $Z$ gives
$\|df\|_{a+1}\le C_a\|f\|_a$, since $\delta$ is at least $\delta(Z)/2$ there.
In particular $-db\,b^{-1}$ has polynomial growth. The fields $\xi_Y$ have
polynomial coefficients in $Z$ by differentiation of the fractional action.
The matrices $C^{\pm1}$ satisfy
$\|C^{\pm1}f\|_{a+N}\le C'_a\|f\|_a$ for a fixed integer $N$. The formula for
$\Phi_j$ uses $C^{-1}$ and the $j$-th exterior power of the coframe $-db\,b^{-1}$,
and its inverse uses $C$ and the fields $\xi_Y$. Since $j\le\dim\mathfrak b$,
there is an integer $r\ge0$ independent of $a,j$ such that
\[
 \|\Phi_j c\|_{a+r}\le C''_a\|c\|_a,\qquad
 \|\Phi_j^{-1}\alpha\|_{a+r}\le C''_a\|\alpha\|_a.
\]

For a $j$-form with $j>0$ use the radial homotopy
\[
 (h\alpha)_Z(v_1,\ldots,v_{j-1})
 =\int_0^1 t^{j-1}\alpha_{tZ}(Z,v_1,\ldots,v_{j-1})\,dt .
\]
In the operator norm on forms, $\|h\alpha\|_a\le j^{-1}\|\alpha\|_a$ since
$\|Z\|<1$ and $\delta(tZ)\ge\delta(Z)$. Thus $\Phi_{j-1}^{-1}h\Phi_j$ is bounded
from step $a$ to step $a+2r$, hence continuous on the inductive limit. The identity
$dh+hd=1-\mathrm{const}\circ\mathrm{ev}_0$, with $\mathrm{const}$ the inclusion of constants and
$\mathrm{ev}_0$ zero in positive degrees, gives the contraction. Evaluation
is unchanged since $C(0)=1$, and the inclusion in the original complex sends
$v$ to $Z\mapsto C(Z)v$.

For $k\in M$ let $R(k)=J(k,0)\otimes B(k)$, where $B(k)$ denotes the
action on $B$. The Levi factor of $k$ is independent of $Z$. Conjugation
of $\widetilde b(Z)$ by $k$ gives $\widetilde b(kZ)$, so the cocycle identity
and equivariance of $\eta$ under conjugation give
$C(kZ)=R(k)C(Z)R(k)^{-1}$. For the lifted Levi factors this follows by
continuity from $Z=0$, also for $k$ outside the identity component. Since
$k_*\xi_Y=\xi_{\operatorname{Ad}(k)Y}$, the maps $\Phi_j$ intertwine the
$M$-action with its action on forms with constant fibre action $R$. Radial
scaling commutes with $M$, so the contraction is $M$-equivariant.
\end{proof}

\subsection{Evaluation on principal series}
The preceding contraction computes solvable Lie algebra cohomology. We now
explain why the dual complex occurs on smooth relative chains. Evaluation in the
compact picture will also determine the modulus character in the calculation.

Let $B_0$ be a finite-dimensional smooth $P_0$-module. Let $\mathcal I$ be the
smooth induction with $f(gp)=p^{-1}f(g)$ and left translation, and let
$I=\mathcal I_{K\text{-finite}}$. Inversion $F(g)=f(g^{-1})$ identifies these
conventions with those of Proposition~\ref{prop:principal-global}.

To apply the proposition on our covers, let $G_1=G^\circ$. It is reductive
of inner type, since its adjoint image is generated by exponentials of inner
derivations. A finite central cover leaves the Lie algebra unchanged and the
inverse image of a maximal compact subgroup compact. Choose representatives
$x\in K$ for the finite set $G_1\backslash G/P_0$. Restriction to its open
and closed orbits in $G/P_0$ gives
\[
 \mathcal I|_{G_1}\simeq
 \bigoplus_x\operatorname{Ind}_{P_x}^{G_1}(B_x),\qquad
 P_x=G_1\cap xP_0x^{-1},\qquad B_x(p)=B_0(x^{-1}px).
\]
The map on the $x$-summand is $f\mapsto[g\mapsto f(gx)]$. Each $P_x$ is a
minimal parabolic of $G_1$, so Proposition~\ref{prop:principal-global} applies.
Since $K\cap G_1$ has finite index in $K$, the two spaces of compact-finite
vectors coincide. Finite generation is unchanged and admissibility passes to
$K$. Moderate growth on $G_1$ extends to $G$ using finitely many translates.
Thus $\mathcal I$ is Casselman--Wallach, $I$ has finite length, and
$\mathcal I=I^\infty$ by Theorem~\ref{thm:cw}. This applies in particular
when $B_0$ is inflated from $MA$. For the chain calculation let
\[
 \Delta(p)=|\det(\operatorname{Ad}(p)|_{\mathfrak n_{\mathbb R}})|,\qquad
 B_1=B_0\otimes\Delta^{-1}.
\]
\begin{lemma}\label{lem:evaluate-principal}
For a compatible algebraic module $V$ or a smooth nuclear Fr\'echet module $\mathcal V$ there are
evaluation isomorphisms
\begin{align*}
 C_\bullet(\mathfrak g,K;V\otimes I)&\simeq C_\bullet(\mathfrak b;V\otimes B_1)^M,\\
 C_\bullet(\mathfrak g,K;\mathcal V\widehat\otimes\mathcal I)
 &\simeq C_\bullet(\mathfrak b;\mathcal V\otimes B_1)^M.
\end{align*}
\end{lemma}
\begin{proof}
Use compact invariants for coinvariants, restrict to $K$ and evaluate at $1$.
The inverse sends an $M$-invariant value $v$ to the function $k\mapsto kv$, where $K$
acts on the exterior and first coefficient factors. For algebraic $v$ its compact orbit
spans a finite-dimensional space, so this function belongs to the algebraic tensor
product with $I$. In the smooth case the compact picture is the image of the right $M$-averaging
projector on $C^\infty(K,B_0)$. Tensor this projector with the identity and
use $\mathcal V\widehat\otimes C^\infty(K,B_0)
\simeq C^\infty(K,\mathcal V\otimes B_0)$. Evaluation is continuous and
the orbit map $v\mapsto[k\mapsto kv]$ is continuous in the smooth topology
by compactness of $K$ and continuity of the differentiated action. In both
cases the projection $s\colon\mathfrak b\to\mathfrak p$ along $\mathfrak k$
identifies the exterior factors. These maps commute with inclusion of
algebraic chains into smooth chains.

First let $X\in\mathfrak a_{\RR}\oplus\mathfrak n_{\RR}$ and write
$X=s(X)+T_X$ with $T_X\in\mathfrak k_{\RR}$. Let
$A_XZ=s^{-1}[T_X,s(Z)]$. At the identity the left translation of the induced variable
by $\exp(ts(X))$ differentiates along
$\exp(-ts(X))=\exp(tT_X)\exp(-tX)+O(t^2)$.
The second factor contributes $X$ on $B_0$. The first contributes $T_X$ on the
exterior and first coefficient factors by compact invariance. On the first
coefficient its action combines with $s(X)$ to give $X$. Extend this
identity by complex linearity to $\mathfrak b$. For dual bases
$(X_j)$ and $(x_j)$ of $\mathfrak b$ and $\mathfrak b^*$ the exterior
contribution is $\sum_j\iota_{x_j} A_{X_j}$, with $A_{X_j}$ acting by derivations.
Here
\[
 A_X Z-A_Z X=[X,Z],\qquad \operatorname{tr} A_X=0,\qquad
 \sum_j x_j(A_{X_j}Z)=-\operatorname{tr}(\operatorname{ad}_{\mathfrak b} Z).
\]
The first identity follows by taking the $\mathfrak p$-projection of $[X,Z]$ and the
second by compact invariance of an inner product on the real $\mathfrak p$. The first two
give the third by tracing the identity for $A_{X_j}Z-A_ZX_j$. Contraction on a slot
different from the one to which $A_{X_j}$ is applied gives the bracket boundary,
with sign $+[X,Z]$ on $X\wedge Z$ for left modules. Contraction on the same slot
subtracts $\operatorname{tr}(\operatorname{ad}_{\mathfrak b}Z)$ from the action on
the coefficient. This trace is the derivative of $\Delta$, since the action on
$\mathfrak b/\mathfrak n$ has trace zero. This proves the chain assertions.
\end{proof}

\subsection{Dimension shifting in the two variables}
We first pass from principal series to arbitrary finite-length source
coefficients. We will use the same argument on the second group in the
joint comparison. All inductions below
use the convention of Lemma~\ref{lem:evaluate-principal}.

\begin{proposition}\label{prop:casselman}
For a connected source group on the chosen cover, each irreducible
Harish--Chandra module embeds into the Harish--Chandra module of a principal
series induced from a finite-dimensional representation of a minimal Levi.
\end{proposition}
\begin{proof}
\cite[Lemma~2.2, version~2]{GX}.
\end{proof}

\begin{lemma}\label{lem:cone-descent}
Let $C(Y)$ be a functorial chain complex of vector spaces for each finite-length
source module $Y$. Suppose the complexes are bounded in a common interval and
a short exact sequence of coefficients gives a degreewise short exact sequence
of complexes. If $C(I)$ is acyclic for every principal series $I$ induced from
a finite-dimensional minimal Levi representation, then $C(Y)$ is acyclic for
all $Y$.
\end{lemma}
\begin{proof}
An irreducible $Y$ embeds in such an $I$ by Proposition~\ref{prop:casselman}
for connected $G$. For disconnected $G$ let
$G_1=G^\circ$ and $P_1=P_0\cap G_1$. Choose an irreducible quotient of $Y|_{G_1}$ and
embed that quotient in a principal series induced from a finite-dimensional $P_1$-module
$B^\circ$. The composite $Y|_{G_1}\to\operatorname{Ind}_{P_1}^{G_1}(B^\circ)$ is nonzero.
Finite-index Frobenius reciprocity and induction in stages give a nonzero map
from $Y$ into the principal series induced from
$\operatorname{Ind}_{P_1}^{P_0}(B^\circ)$. The latter coefficient is finite-dimensional
because $P_1$ has finite index in $P_0$. We first take these inductions on smooth globalizations
and then pass to compact-finite vectors. The map is injective by irreducibility.
The coefficient is trivial on $N$ since $N\subset P_1$ is normal in $P_0$.
Restriction to $G_1$ preserves finite length here. Indeed
$K\cap G_1$ has finite index in $K$, so admissibility is preserved by
compact induction in finite index, and the enveloping algebra is unchanged.

We prove $H_i C(Y)=0$ for all finite-length $Y$ by descending induction on $i$,
starting above the common bound. For irreducible $Y$ use the exact sequence
$0\to Y\to I\to I/Y\to0$. The long exact sequence contains
\[
 0=H_{i+1}C(I)\longrightarrow H_{i+1}C(I/Y)
 \longrightarrow H_iC(Y)\longrightarrow H_i C(I)=0 .
\]
The middle left group vanishes by induction. A composition series and the long
exact sequences give vanishing in the same degree for every finite-length $Y$.
\end{proof}

For a map $u:C_\bullet\to D_\bullet$ we use the homological mapping cone
$D_i\oplus C_{i-1}$ with boundary $(v,w)\mapsto(dv+u(w),-dw)$. Its homology
vanishes precisely when $u$ induces an isomorphism on homology. A map between
our relative complexes has cone in degrees $0$ through $\dim(G/K)+1$.

\begin{lemma}\label{lem:principal}
Let $P=P_+(E)$ for the larger group $L$. For every finite-length source module $Y$ the comparison
\[
 H_i(\mathfrak g,K;P\otimes Y)
 \longrightarrow
 H_i(\mathfrak g,K;P^\infty\widehat\otimes Y^\infty)
\]
is an isomorphism. Both sides vanish for $i>0$ and are $(E\otimes Y)_K$ in degree zero.
\end{lemma}
\begin{proof}
Restriction to $G$ gives
\[
 U(\mathfrak g)\otimes_{U(\mathfrak k)}E\xrightarrow{\ \sim\ } P .
\]
The map sends generators to generators. On PBW symbols it is induced by the projection in
Lemma~\ref{lem:slice}, since the opposite tangent lowers degree. This proves the algebraic assertion
by \eqref{eq:ind-tensor}. Also $P$ is free over $U(\mathfrak b)$ on $E$ by Iwasawa decomposition.

For $Y=I$ we have $Y^\infty=\mathcal I$ by the argument preceding
Lemma~\ref{lem:evaluate-principal}. Under its two evaluation isomorphisms
the comparison is the inclusion
\[
 C_\bullet(\mathfrak b;P\otimes B_1)^M
 \longrightarrow C_\bullet(\mathfrak b;P^\infty\otimes B_1)^M .
\]
On the left, $P\otimes B_1$ is free over $U(\mathfrak b)$ on $E\otimes B_1$
by the tensor identity. Taking $M$-invariants is exact on these locally
finite modules. Thus inclusion of $(E\otimes B_1)^M$ as degree-zero chains
induces an isomorphism on homology.

Let $D_\bullet$ be the complex on the right. Its terms are complemented
subspaces of finite sums of $P^\infty$, hence nuclear Fr\'echet and reflexive.
Averaging on the dual is the transpose of averaging on chains, by invariance
of Haar measure under inversion. Lemma~\ref{lem:holdual} therefore identifies
the strong dual of $D_\bullet$ with
\[
 C^\bullet(\mathfrak b;\mathcal O_{\mathrm{pol}}(D,E^*)\otimes B_1^*)^M .
\]
The identification includes a factor $(-1)^j$ in degree $j$, since the
transpose of the left-module boundary is the negative of the cochain
differential. Proposition~\ref{prop:contract} gives a continuous contraction
of this dual complex by evaluation at zero. Transposing the homotopy identity
and using reflexivity gives a chain contraction of $D_\bullet$. The transpose
of evaluation includes $(E\otimes B_1)^M$ into $D_0$ as the jets of order zero.
These are exactly the images of the algebraic generators under comparison.
This proves the assertion for $I$.

For general $Y$ let $C(Y)$ be the cone of the map from the algebraic
to the smooth complex. Short exact sequences in $Y$ give short exact
sequences of cones by Theorem~\ref{thm:cw}, strict exactness of completed
tensor products with nuclear Fr\'echet spaces and compact averaging.
Lemma~\ref{lem:cone-descent} therefore gives the comparison.
\end{proof}

For a principal series embedding, Lemma~\ref{lem:cone-descent} reduced
vanishing in degree $i$ to vanishing in degree $i+1$ for a quotient.
To pass from $P_+(E)$ to $A_\tau$ we use a surjection onto the given module.
The long exact sequence will now reduce degree $i$ to degree $i-1$ for
the kernel.

\begin{theorem}\label{prop:qminus-comparison}
Let $\mathfrak q^-=\mathfrak k_L+\mathfrak p_L^-$ and let $A$ be a finite-length
$(\mathfrak l,K_L)$-module locally finite under $\mathfrak q^-$. Globalize $A$ on
$L$ before restriction to $G$. For every finite-length source module $Y$ inclusion
of relative chains induces isomorphisms
\[
 H_i(\mathfrak g,K;A\otimes Y)\longrightarrow
 H_i(\mathfrak g,K;A^\infty\widehat\otimes Y^\infty)
 \qquad(i\ge0).
\]
\end{theorem}
\begin{proof}
Fix $Y$ and let $C(A)$ be the homological mapping cone of the comparison.
It is concentrated in degrees $0$ through $\dim(G/K)+1$. A short exact sequence
in $A$ gives a degreewise short exact sequence of cones by exactness of
globalization, completed tensoring with a nuclear Fr\'echet space and compact
projection.

Choose a finite-dimensional $K_L$-stable generating subspace of $A$. Its
$U(\mathfrak q^-)$-span $E_0$ is finite dimensional by local finiteness and
$K_L$-stable by normalization. The action map gives an exact sequence
\[
 0\longrightarrow A_1\longrightarrow
 \widetilde P(E_0)=U(\mathfrak l)\otimes_{U(\mathfrak q^-)} E_0
 \longrightarrow A\longrightarrow0.
\]
The central grading element of $\mathfrak k_L$ acts with weight $-1$ on
$\mathfrak p_L^-$. Filter $E_0$ in increasing order of its finitely many
weights, so that $\mathfrak p_L^-$ kills each successive quotient. The PBW
theorem gives a finite filtration of $\widetilde P(E_0)$ by the modules
$P_+(E)$ of Lemma~\ref{lem:principal}. They have finite length and acyclic
comparison cones. The same holds for $\widetilde P(E_0)$. The subspaces of
polynomial degree at most $j$ in $S(\mathfrak p_L^+)\otimes E_0$ are stable
under $\mathfrak q^-$, by $[\mathfrak p_L^-,\mathfrak p_L^+]\subset\mathfrak k_L$.
Thus $A_1$ again has finite length and is locally finite under $\mathfrak q^-$.
The long exact sequence gives $H_i C(A)\simeq H_{i-1} C(A_1)$. Repeating this
construction $i+1$ times reaches negative degree, where the cone is zero.
\end{proof}

\subsection{Reassembling the target compact types}
We return to the original source cover and the convention of Section~\ref{sec:covers}.
\begin{theorem}\label{thm:compare}
Let $(G,H)$ be an ordered pair in Table~\ref{tab:pdall} with both defining
spaces of positive dimension. Let $X$ be a finite-length source module of
matching genuine character and let
$\Theta_i(X)=H_i(\mathfrak g,K;\mathcal F\otimes X^\vee)$.
Inclusion of relative chains induces natural isomorphisms of
$(\mathfrak h,K')$-modules
\[
 \Theta_i(X)\ \xrightarrow{\ \sim\ }\
 H_i^{\mathcal S}\bigl(G,\omega\widehat\otimes (X^\vee)^\infty\bigr)_{K'\text{-finite}}
 \qquad (i\geq 0).
\]
Thus all the algebraic lifts have finite length, and Table~\ref{tab:pdall} gives the sharp range for
the smooth functors as well.
\end{theorem}
\begin{proof}
For each target compact type $\tau$, the multiplicity $A_\tau$ is locally
finite for $\mathfrak q^-$ by polynomial degree. The compact algebra preserves
degree and the opposite tangent operators lower it. The Lie algebra of an
absent factor acts by zero. By Lemma~\ref{lem:compact-partner},
the smooth multiplicity is $A_\tau^\infty$. Since the compact group acts
on the first factor, its continuous isotypic projection on the completed
tensor product is $e_\tau\widehat\otimes 1$. Its image is
$\tau\otimes(A_\tau^\infty\widehat\otimes (X^\vee)^\infty)$, as is seen
by splitting off the complemented isotype before tensoring.
To apply Theorem~\ref{prop:qminus-comparison} use the common cover and
$Y=\chi\otimes p^*(X^\vee)$ from Lemma~\ref{lem:compact-partner}. Cancelling the
character lines there gives the comparison on each original target multiplicity.

In particular the homology of each projected smooth complex is finite-dimensional, by
Lemma~\ref{lem:pdresolution} and source admissibility. Let $C_\bullet$ be the full smooth
relative complex and let $e_\tau$ denote its continuous isotypic projector. The projector
commutes with the boundary. Thus a cycle in the isotype which is a boundary in $C_\bullet$
already has a primitive in $e_\tau C_\bullet$, obtained by applying $e_\tau$ to any primitive.
Proposition~\ref{prop:schwartz-finiteness} gives closed boundaries in $C_\bullet$ and
identifies its homology as a Casselman--Wallach module. Compact integration descends through
the homology quotient, so every class in its $\tau$-isotype has a representative in
$e_\tau C_\bullet$. The homology of the projected complex therefore computes exactly
that isotype.

Let $u$ denote the inclusion of the original relative complexes. For a
polynomial cycle $z$ and $Y\in\mathfrak h$, the action on the quotient
satisfies
\[
 Y[u(z)]=[d\omega(Y)u(z)]=[u(Yz)] .
\]
Indeed the orbit map of $u(z)$ takes values in the closed space of cycles,
and differentiation commutes with the continuous quotient map. The same
argument applies to the compact group without differentiation. The formula
uses the original inclusion because $Y$ may change the compact type. The
$K'$-finite vectors are stable under $\mathfrak h$ since
$kYv=(\operatorname{Ad}(k)Y)kv$ and $\mathfrak h$ is finite dimensional.

For a morphism $X_1\to X_2$ both comparisons are
contravariant. The square of coefficient inclusions commutes because the
map $(X_2^\vee)^\infty\to (X_1^\vee)^\infty$ extends $X_2^\vee\to X_1^\vee$.
The induced map on homology is thus natural, independently of the resolutions
and coordinates used to prove that it is an isomorphism.
Taking the algebraic sum of the isotypes gives the asserted
isomorphism and finite length. Vanishing of a Casselman--Wallach
representation is detected by its compact-finite vectors. The sharp
bound therefore follows from Theorem~\ref{thm:pdall}.
\end{proof}

\begin{corollary}\label{cor:smooth-bound}
For each ordered pair in Table~\ref{tab:pdall}, let $E$ be a matching
Casselman--Wallach representation of the source. Then
$Z_i(E)=H_i^{\mathcal S}(G,\omega\widehat\otimes E)=0$ for $i>d$.
There are a target compact type $\tau$ and a character $\chi$ of
$Z(U(\mathfrak g))^K$ such that for each $0\le i\le d$ there is an
$X_i\in\operatorname{Irr}_\chi(\mathfrak g,K)$ with
$\Hom_{K'}(\tau,Z_i((X_i^\vee)^\infty))\ne0$.
The functor $E\mapsto Z_0(E)$ is exact if and only if $d=0$.
\end{corollary}

\begin{proof}
Let $X=(E_{K\text{-finite}})^\vee$. Admissibility identifies $X^\vee$
with $E_{K\text{-finite}}$ by biduality on each compact type. Thus
Theorem~\ref{thm:compare} identifies the $K'$-finite vectors in $Z_i(E)$
with $\Theta_i(X)$. Theorem~\ref{thm:pdall} gives vanishing for $i>d$
and Corollary~\ref{cor:all-degrees} supplies $\tau,\chi$ and the modules $X_i$.
Proposition~\ref{prop:schwartz-finiteness} and Theorem~\ref{thm:cw} show
that passage to $K'$-finite vectors detects both vanishing and exactness.
As $E$ varies, $E_{K\text{-finite}}$ runs through all matching finite-length
source modules by the same equivalence. In degree zero the comparison is
\[
 H_0(\mathfrak g,K;\cF\otimes E_{K\text{-finite}})
 \xrightarrow{\ \sim\ } Z_0(E)_{K'\text{-finite}} .
\]
Thus exactness of $Z_0$ is equivalent to exactness of the algebraic
coinvariant functor, which Theorem~\ref{thm:pdall} characterizes by $d=0$.
\end{proof}

\subsection{Automatic continuity and occurrence graphs}
On the two spaces of source intertwiners $K'$ acts by
precomposition with the inverse action on the oscillator. Restriction
identifies their $K'$-finite parts.

\begin{corollary}\label{cor:single-occurrence}
Let $(G,G')$ be an ordered pair in Table~\ref{tab:pdall}. For every matching
finite-length source module $X$ there are natural isomorphisms
\[
 \Hom_G^{\mathrm{cont}}(\omega,X^\infty)_{K'\text{-finite}}
 \xrightarrow{\ \sim\ }
 \Hom_{\mathfrak g,K}(\cF,X)_{K'\text{-finite}}
 \simeq\Theta_0(X)^\vee .
\]
The first map is restriction. For the full spaces one has
\[
 \Hom_G^{\mathrm{cont}}(\omega,X^\infty)\ne0
 \quad\Longleftrightarrow\quad
 \Hom_{\mathfrak g,K}(\cF,X)\ne0 .
\]
Both assertions hold with the groups interchanged.
\end{corollary}
\begin{proof}
Let $E=(X^\vee)^\infty$ and $V=Z_0(E)$. By Lemma~\ref{lem:smooth-pairing}
below, applied to $G$, a continuous intertwiner corresponds to a continuous
invariant functional on $\omega\widehat\otimes E$, hence to a continuous
functional on the coinvariant quotient $V$. Lemma~\ref{lem:ext-dual}
identifies the algebraic Hom space with $\Theta_0(X)^*$. A continuous
intertwiner $T$ maps $\cF$ into $X$ by $K$-finiteness. In both pairings
the value on $f\otimes v\in\cF\otimes X^\vee$ is $\langle T(f),v\rangle$.
Thus restriction is the transpose of the inclusion
$\Theta_0(X)=V_{K'\text{-finite}}\hookrightarrow V$ of
Theorem~\ref{thm:compare}.

For each $K'$-type $\tau$ let $e_\tau$ be its continuous projector on $V$.
The space $e_\tau V$ is finite dimensional by
Proposition~\ref{prop:schwartz-finiteness}. A $K'$-finite functional on
$\Theta_0(X)$ is supported on finitely many isotypes. Indeed restriction
to finitely many isotypes already separates the finite-dimensional span of
its translates, so this span embeds in a finite sum of their duals.
Projection to any other dual isotype is therefore zero. Each functional
$\lambda$ on $e_\tau V$ extends continuously by $\lambda\circ e_\tau$.
The resulting finite sum of extensions is $K'$-finite and unique by density.
The maps also intertwine $\mathfrak h$, since the action of $Y\in\mathfrak h$
on a functional is precomposition with $-Y$ and the inclusion commutes with
$Y$. Both full spaces vanish exactly when
$\Theta_0(X)=0$, since any nonzero isotype has a nonzero dual. Reversing
the ordered pair gives the same statements for $G'$.
\end{proof}

Let $D=G\times G'$ on the covers, with $K_D=K\times K'$ and
$\mathfrak d=\mathfrak g\oplus\mathfrak h$. Let $\mathcal R^\infty$ and
$\mathcal R^{\mathrm{alg}}$ consist of the pairs of irreducible modules
$(X,X')$ for which the smooth and algebraic joint Hom spaces, respectively,
in Corollary~\ref{cor:quaternionic-occurrence} below are nonzero.

\begin{theorem}\label{thm:howe}
For a real reductive dual pair with its metaplectic covers, the smooth
occurrence graph is the graph of a bijection between the two sets of
irreducible representations occurring on the individual groups.
For each pair of irreducible representations the space of continuous
joint intertwiners has dimension at most one. The corresponding statements
hold for the algebraic graph and algebraic intertwiners.
\end{theorem}
\begin{proof}
\cite[Theorems~2.4 and~4.1, version~1]{SZ20}.
\end{proof}

The next result proves \cite[Conjecture~1.2]{BS} and
\cite[Conjecture~4.2]{SZ20} for the individual pairs in Table~\ref{tab:pdall},
including $(\Sp(p,q),\OO^*(2r))$ with $p+q>r$ in either order.
Corollary~\ref{cor:products} treats products.

\begin{corollary}\label{cor:quaternionic-occurrence}
For every pair in Table~\ref{tab:pdall} the two occurrence graphs and
both projections agree. For irreducible matching factors $X,X'$,
restriction is an isomorphism
\[
 \Hom_D^{\mathrm{cont}}(\omega,X^\infty\widehat\otimes(X')^\infty)
 \ \xrightarrow{\ \sim\ }\
 \Hom_{\mathfrak d,K_D}(\cF,X\boxtimes X').
\]
\end{corollary}
\begin{proof}
Each product compact projector on the completed tensor product is the
tensor product of the two projectors, with finite-dimensional image.
Thus $K_D$-finite vectors belong to $X\boxtimes X'$, so restriction is
well defined. It is injective by density of $\cF$ in $\omega$. Hence
$\mathcal R^\infty\subseteq\mathcal R^{\mathrm{alg}}$.
By Theorem~\ref{thm:howe} the projections to $G$ are the respective
single-group occurrence sets. These agree by
Corollary~\ref{cor:single-occurrence}. For any $(X,X')$ in the algebraic
graph there is therefore an $(X,Y')$ in the smooth graph. Both belong
to the algebraic graph, so $Y'\simeq X'$ by Theorem~\ref{thm:howe}.
This proves equality of graphs and hence of the other projections.
On the common graph both Hom spaces have dimension one by the same
theorem, and off it both vanish. Thus restriction is surjective.
\end{proof}

\subsection{All degrees with a fixed irreducible constituent}
By Theorem~\ref{thm:compare}, each $\Theta_i(X)$ has finite length.
This lets us replace the compact type of Corollary~\ref{cor:all-degrees}
by an irreducible target constituent. For a finite-length target module
$V$ and a simple module $\sigma$ let $[V:\sigma]$ be its composition
multiplicity. As before let $Z=Z(U(\mathfrak g))^K$.

\begin{lemma}\label{lem:theta-efface}
For every matching finite-length source module $X$ there is an embedding
$X\hookrightarrow Y$ into a matching finite-length module such that
$\Theta_i(Y)\to\Theta_i(X)$ is zero for every $i>0$. If
$\mathfrak m^l X=0$ for a maximal ideal $\mathfrak m$ of $Z$, then $Y$
can be chosen annihilated by a power of $\mathfrak m$.
\end{lemma}
\begin{proof}
Only $1\le i\le d$ need be considered by Theorem~\ref{thm:pdall} and
the long exact sequence for a composition series. For each such $i$,
choose one $K'$-type in each simple constituent of $\Theta_i(X)$.
Every nonzero submodule contains a simple submodule, so it contains
one of these types.

For each chosen $(i,\tau)$, formula~\eqref{eq:fixed-type} identifies
$\Hom_{K'}(\tau,\Theta_i(X))^*$ with
$\operatorname{Ext}^i_{(\mathfrak g,K)}(A_\tau,X)$, where
$A_\tau=\Hom_{K'}(\tau,\cF)$. The Ext space is finite dimensional by
admissibility of $\Theta_i(X)$, and $A_\tau$ is finitely generated by
Lemma~\ref{lem:pdresolution}. Choose a basis of each Ext space.
Starting with $X$, apply Lemma~\ref{lem:efface} successively to the
image of each basis element in the current module. At each step one may
project to the matching summand for the covering kernel, since the
embedded module lies in that summand. The lemma also preserves the
condition of being killed by a power of $\mathfrak m$ when imposed.
The composite embedding into the last module $Y$ kills every chosen
class. For an empty list take $Y=X$.

By naturality of \eqref{eq:fixed-type}, the transpose of each induced
map on the chosen multiplicity spaces is zero, hence so is the map.
Since $\Hom_{K'}(\tau,-)$ is exact, the image of
$\Theta_i(Y)\to\Theta_i(X)$ contains none of the chosen types. It is a
target submodule by naturality, so it must be zero.
\end{proof}

\begin{corollary}\label{cor:fixed-constituent}
For every ordered pair in Table~\ref{tab:pdall} choose an irreducible
source module $X_d$ with $\Theta_d(X_d)\ne0$. Let $\chi$ be its
character of $Z$ and let $\sigma$ be any irreducible constituent of
$\Theta_d(X_d)$. Then
\[
 \{i\ge0:[\Theta_i(X):\sigma]>0
       \text{ for some }X\in\operatorname{Irr}_\chi(\mathfrak g,K)\}
 =\{0,1,\ldots,d\}.
\]
The same equality holds for the multiplicity of $\sigma^\infty$ in
$Z_i((X^\vee)^\infty)$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:pdall} supplies $X_d$ and excludes every degree above $d$.
Suppose $i>0$ and $X_i\in\operatorname{Irr}_\chi(\mathfrak g,K)$ satisfies
$[\Theta_i(X_i):\sigma]>0$. Apply Lemma~\ref{lem:theta-efface} to $X_i$
with $\mathfrak m=\ker\chi$ and let $Q=Y/X_i$. The exact sequence
$0\to Q^\vee\to Y^\vee\to X_i^\vee\to0$ gives
\[
 \Theta_i(Y)\xrightarrow{0}\Theta_i(X_i)
 \xrightarrow{\partial}\Theta_{i-1}(Q).
\]
Thus $\partial$ is injective and $[\Theta_{i-1}(Q):\sigma]>0$.
Choose a composition series $0=Q_0\subset\cdots\subset Q_s=Q$ and let
$j$ be the first index with $[\Theta_{i-1}(Q_j):\sigma]>0$. In the exact sequence
\[
 \Theta_{i-1}(Q_j/Q_{j-1})\longrightarrow
 \Theta_{i-1}(Q_j)\longrightarrow\Theta_{i-1}(Q_{j-1})
\]
the last term has multiplicity zero. Additivity of composition multiplicities
on the kernel and image of the second map gives
$[\Theta_{i-1}(Q_j/Q_{j-1}):\sigma]>0$. The simple module
$X_{i-1}=Q_j/Q_{j-1}$ is killed by a power of $\mathfrak m$, hence by
$\mathfrak m$ itself. It has the required covering character and character
$\chi$ of $Z$. Descending to degree zero proves the equality, including
$d=0$ when the initial choice suffices. Theorems~\ref{thm:compare}
and~\ref{thm:cw} identify the composition multiplicities in the two models.
\end{proof}

For the covariant coefficient convention let
$F_i(M)=H_i(\mathfrak g,K;\cF\otimes M)$ on matching finite-length
source modules. The long exact sequences of relative homology make
$F_\bullet$ a homological $\delta$-functor with values in finite-length
target modules.

\begin{corollary}\label{cor:theta-universal}
The homological $\delta$-functor $F_\bullet$ is universal. For any
homological $\delta$-functor $T_\bullet$ between these categories,
each natural transformation $T_0\to F_0$ extends uniquely to a morphism
$T_\bullet\to F_\bullet$.
\end{corollary}
\begin{proof}
Dualizing the embedding of Lemma~\ref{lem:theta-efface} for $X=M^\vee$
gives a surjection $P\to M$ with $F_i(P)\to F_i(M)$ zero for all $i>0$.
Let $N$ be its kernel. Given natural maps $a_j:T_j\to F_j$ through
degree $i-1$, define $a_i(M)$ by
\[
 \partial_F a_i(M)=a_{i-1}(N)\partial_T
 \colon T_i(M)\longrightarrow F_{i-1}(N).
\]
Indeed $\partial_F$ identifies $F_i(M)$ with the kernel of
$F_{i-1}(N)\to F_{i-1}(P)$, and the right side lands there by naturality
and exactness. This also forces uniqueness.

For a map $M\to M'$ and a chosen surjection $P'\to M'$ of the same kind,
replace $P$ by $P\times_{M'}P'$. This still surjects onto $M$ and the
maps on positive homology still vanish since they factor through $F_i(P)$.
Naturality of both connecting maps and injectivity of $\partial_F$ show
that the projection to $P$ leaves $a_i(M)$ unchanged. The projection to
$P'$ gives naturality for $M\to M'$, including independence of the choices
for the identity map. Finally for any exact sequence
$0\to L\to B\to M\to0$, use $P\times_M B\to M$ and project to $B$.
Naturality of the connecting maps under this projection gives
$\partial_F a_i(M)=a_{i-1}(L)\partial_T$ for the given sequence.
\end{proof}

\section{Joint Ext and automatic continuity}\label{sec:applications}

Let $H=G'$ and let $D=G\times H$ on the chosen covers, with maximal
compact subgroup $K_D=K\times K'$ and complexified Lie algebra
$\mathfrak d=\mathfrak g\oplus\mathfrak h$. Let
$\mathfrak k_D=\mathfrak k\oplus\mathfrak k'$. To compute the homology for
$D$ we first take homology for $G$. Theorem~\ref{thm:compare} identifies
the resulting $K'$-finite vectors. It remains to pass from these vectors
to smooth homology for $H$. We also need to identify the continuous dual
in degree zero with the space of joint intertwiners.

\subsection{Invariant pairings and intertwiners}

\begin{lemma}\label{lem:smooth-pairing}
In this lemma $D$ may also be either member of the pair alone, with
$K_D$ its maximal compact subgroup. Let $B$ be a finite-length
Harish--Chandra module of $D$. Pairing a map with
the smooth contragredient identifies $\Hom_D^{\mathrm{cont}}(\omega,B^\infty)$
with the continuous $D$-invariant functionals on
$\omega\widehat\otimes(B^\vee)^\infty$.
\end{lemma}
\begin{proof}
The pairing is nondegenerate, so the map is injective. Conversely let $\ell$
be such a functional. The formula $T(w)(v)=\ell(w\otimes v)$ gives a continuous
equivariant map $T:\omega\to ((B^\vee)^\infty)'_b$. Indeed the seminorms of the
strong dual are given by uniform convergence on bounded subsets, and the
continuous bilinear pairing is bounded by a product of continuous seminorms.

Choose a Hilbert globalization $(\pi,\mathcal H)$ of $B^\vee$ as in
\cite[\S1]{Wal22}, with $K_D$-invariant Hilbert norm. The contragredient
action on $\mathcal H^*$ is strongly continuous. Indeed convolution of dual
vectors with compactly supported smooth densities gives norm-continuous
vectors by translation of the density in $L^1$. They span a dense subspace,
since a vector in $\mathcal H^{**}=\mathcal H$ annihilating them pairs to zero
with every dual vector by an approximate identity. Local boundedness then
gives strong continuity on the whole dual. The two Hilbert actions satisfy
the same moderate growth bound since the operator norm on the dual at $g$
is $\|\pi(g^{-1})\|$ and $h(g^{-1})=h(g)$. On the spaces of smooth vectors,
commuting the derivatives past $g$ introduces only matrix entries of
$\operatorname{Ad}(g^{-1})$ and their products, bounded by powers of $h(g)$.

Each compact isotype of $\mathcal H$ is finite dimensional, and the dual
isotype in $\mathcal H^*$ is its ordinary dual. In either Hilbert space,
projecting the dense space of smooth vectors onto a compact isotype gives
the whole isotype by finite dimensionality.
Thus the smooth vectors of $\mathcal H$ and $\mathcal H^*$ are
$(B^\vee)^\infty$ and $B^\infty$, respectively, by Theorem~\ref{thm:cw}.

Write $\pi^{-\infty}$ for the dual action on $((B^\vee)^\infty)'_b$.
For a compactly supported smooth density $f$ let $\check f$ be its image
under inversion. By continuity in the smooth vector topology, each
distribution vector $\lambda$ satisfies
\[
 |\lambda(v)|\le C_\lambda\sum_{|\alpha|\le m}\|d\pi(Y^\alpha)v\|_{\mathcal H}
\]
for some $m$, where $Y^\alpha$ are ordered monomials in a fixed real Lie algebra
basis. For $u\in\mathcal H$, convolution gives a smooth vector $\pi(\check f)u$.
Transferring $d\pi(Y^\alpha)$ to the density differentiates $\check f$ by left
translations, hence $f$ by right translations. Let $D^\alpha$ denote the
corresponding operators on $f$. For $\operatorname{supp}f\subset Q$ compact,
the norms of $\pi(g)$ are bounded on $Q^{-1}$. Thus the functional
$u\mapsto\lambda(\pi(\check f)u)$ is bounded on $\mathcal H$ and
\[
 \|\pi^{-\infty}(f)\lambda\|_{\mathcal H^*}
 \le C_{\lambda,Q}\sum_{|\alpha|\le m}\|D^\alpha f\|_{L^1}.
\]
The translates $L_g f$ depend smoothly on $g$ with support locally in a fixed
compact set. The estimate therefore gives smoothness of
$g\mapsto\pi^{-\infty}(L_g f)\lambda$ in the Hilbert dual norm. This is the
orbit map of $\pi^{-\infty}(f)\lambda$, so the latter lies in $B^\infty$.

By \cite[Theorem~3.3]{DM}, each $w\in\omega$ is a finite sum of vectors of the
form $\omega(f)w'$. Equivariance gives $T(\omega(f)w')=\pi^{-\infty}(f)T(w')$,
so $T(w)\in B^\infty$. The graph of $T$ in $\omega\times B^\infty$ is closed
because $B^\infty$ embeds continuously and injectively in the distribution
globalization. The closed graph theorem gives continuity of $T\colon\omega\to B^\infty$.
The resulting map gives back $\ell$ on elementary tensors and hence everywhere.
\end{proof}

\subsection{Comparison on the second group}
For joint homology in higher degrees we also need a comparison for two
ordinary finite-length modules on the second group. In the product calculation we can
choose the second group to be linear. This allows us to use the following
comparison for a minimal parabolic subgroup.

\begin{proposition}\label{prop:nilradical-compare}
Let $H$ be the group of real points of a reductive linear algebraic group
over $\RR$ and $\mathfrak n_H$ the complexified nilradical of a minimal
parabolic. For a finite-length Harish--Chandra
$H$-module $V$ the inclusion induces isomorphisms
$H_i(\mathfrak n_H,V)\simeq H_i(\mathfrak n_H,V^\infty)$ for all $i$.
Both homology spaces are finite dimensional. The boundaries in the smooth
complex are closed.
\end{proposition}
\begin{proof}
\cite[Theorem~5.2 and Corollary~5.3, version~1]{LLY}.
\end{proof}

\begin{lemma}\label{lem:second-group}
Let $H$ be a linear real reductive group as in Table~\ref{tab:pdall}, with
maximal compact subgroup $K'$. For finite-length Harish--Chandra modules
$U,V$ the inclusions induce isomorphisms of finite-dimensional spaces
\[
 H_i(\mathfrak h,K';U\otimes V)\simeq
 H_i(\mathfrak h,K';U^\infty\widehat\otimes V^\infty).
\]
\end{lemma}
\begin{proof}
Let $P_0=MAN$ be a minimal parabolic of $H$, with complexified solvable
algebra $\mathfrak b=\mathfrak a\ltimes\mathfrak n_H$ for $AN$. First take
$V=I$ induced from a finite-dimensional $MA$-module $B_0$, inflated to
$P_0$. Let $B_1=B_0\otimes\Delta^{-1}$ as in
Lemma~\ref{lem:evaluate-principal}. Evaluation identifies the map of
relative complexes with
\[
 C_\bullet(\mathfrak b;U\otimes B_1)^M
 \longrightarrow C_\bullet(\mathfrak b;U^\infty\otimes B_1)^M .
\]
On both sides filter by at most $p$ exterior factors in $\mathfrak a$,
placing those factors first. Since $\mathfrak n_H$ is an ideal and acts
trivially on $B_1$, the differential preserving $p$ is $(-1)^p$ times
the nilradical boundary. On the algebraic side averaging is exact on
locally finite $M$-modules. On the smooth side
Proposition~\ref{prop:nilradical-compare} gives closed nilradical boundaries,
so averaging commutes with the quotient from cycles to homology. The
comparison of first pages is therefore
\[
 \Bigl(\textstyle\bigwedge^p\mathfrak a\otimes
 H_q(\mathfrak n_H,U)\otimes B_1\Bigr)^M
 \longrightarrow
 \Bigl(\textstyle\bigwedge^p\mathfrak a\otimes
 H_q(\mathfrak n_H,U^\infty)\otimes B_1\Bigr)^M .
\]
Here $H$ is in its linear algebraic realization and $U^\infty$ is
Casselman--Wallach. If $H$ is a full orthogonal group we can apply
Proposition~\ref{prop:nilradical-compare} on its special orthogonal
subgroup. The nilradical is unchanged, and restriction preserves
admissibility and compact-finite vectors because the compact subgroup
has finite index in $K'$. In all cases the proposition gives an isomorphism
of finite-dimensional spaces. The inclusion commutes
with the full $M$-action and with $\mathfrak a$, which acts on the
nilradical chains by the adjoint action on exterior factors and the given
action on coefficients. These are precisely the terms of the next
differential, including the action on $B_1$. The filtrations are finite,
so comparison and finite dimensionality follow for $I$.

For arbitrary $V$, the cone of the comparison is exact in the coefficient
variable in each degree by Theorem~\ref{thm:cw}, nuclear tensor exactness
and compact averaging. Lemma~\ref{lem:cone-descent} proves the comparison.
For finiteness let $F_i(V)=H_i(\mathfrak h,K';U\otimes V)$. We descend
from $i>\dim\mathfrak p'$, where $F_i=0$. For simple $V$ take an embedding
$V\hookrightarrow I$ as in the proof of Lemma~\ref{lem:cone-descent}.
In the exact sequence
\[
 F_{i+1}(I/V)\longrightarrow F_i(V)\longrightarrow F_i(I)
\]
the outer spaces are finite dimensional by induction and the principal
series case. This gives finiteness for simple $V$ and then for all $V$
by a composition series.
\end{proof}

\subsection{The product group}
We may interchange the factors before taking joint homology. In a pair
with a real symplectic factor take the orthogonal group second. Its vacuum
character on the compact cover has zero differential, since the action on
the creation space is a sum of standard orthogonal actions. Cartan
decomposition identifies the component groups of the full and compact covers,
so this character extends with trivial Lie algebra action and removes the
genuine central sign. For the quaternionic type~I pair take $\Sp(p,q)$ second.
It retracts onto $\Sp(p)\times\Sp(q)$, so it is simply connected and the
metaplectic cover splits over it. The complex symplectic group splits for
the same reason, using its compact symplectic subgroup. For the unitary and
type~II pairs use the genuine characters of Section~\ref{sec:covers}.

More explicitly, if $\chi$ is the character on the second cover, use
$\omega\otimes\chi^{-1}$ and $B^\vee\otimes\chi$ in the homology complexes.
Both descend on the second factor and \eqref{eq:twist} identifies their
tensor with the original tensor. The corresponding Ext calculation twists
$\cF$ and $B$ by the same $\chi^{-1}$. A nonmatching summand on either
cover contributes zero by compact projection and Lemma~\ref{lem:ext-dual}.

\begin{lemma}\label{lem:external-products}
Every irreducible Harish--Chandra module $B$ for $D$ is an external product
$X\boxtimes X'$ of irreducible Harish--Chandra modules. Its globalization
is $X^\infty\widehat\otimes(X')^\infty$.
\end{lemma}

\begin{proof}
Choose a $K'$-type $\tau$ occurring in $B$. Each $K$-type in
$\Hom_{K'}(\tau,B)$ has finite multiplicity by admissibility for $K_D$.
A nonzero finitely generated source submodule in this space has finite
length. Choose a simple submodule $X$, which gives a copy of $X$ in $B$
by evaluation at a nonzero vector of $\tau$. The sum of all copies of
$X$ in $B$ is stable under the target action and hence equals $B$.
As a source module this sum is a direct sum of copies of $X$ after choosing
a maximal independent collection. By finite generation each map from $X$
lands in a finite subsum. Moreover $\operatorname{End}_{\mathfrak g,K}(X)=\CC$,
since any endomorphism has an eigenvector on a nonzero finite-dimensional
$K$-isotype and its eigenspace is a submodule. This proves that evaluation
is an isomorphism
\[
 X\boxtimes X'\longrightarrow B,\qquad
 X'=\Hom_{\mathfrak g,K}(X,B),\qquad x\otimes u\longmapsto u(x).
\]
The target acts by postcomposition. A map $u$ is determined by its
values on a finite set of generators of $X$. Each value lies in a finite-dimensional
$K'$-stable space, so $X'$ is locally $K'$-finite. Irreducibility of $B$ implies irreducibility of
$X'$. A fixed $K$-type in $X$ tests the multiplicities of all $K'$-types
in $X'$, proving admissibility.

The completed external tensor product of the smooth globalizations is a
smooth representation of moderate growth. Projection onto a product compact
type is the tensor product of the two compact projections. Its image is
finite dimensional and agrees with the projection of the dense algebraic
tensor product. Hence the $K_D$-finite vectors form $X\boxtimes X'$.
Theorem~\ref{thm:cw} identifies the globalization.
\end{proof}

\begin{theorem}\label{cor:joint}
Let $(G,H)$ be a pair in Table~\ref{tab:pdall} and let $B$ be a finite-length
Harish--Chandra module of $D=G\times H$. For every $i\ge0$ there are natural
identifications
\begin{align*}
 H_i(\mathfrak d,K_D;\mathcal F\otimes B^\vee)
 &\simeq H_i^{\mathcal S}(D,\omega\widehat\otimes(B^\vee)^\infty),\\
 \operatorname{Ext}^i_{(\mathfrak d,K_D)}(\mathcal F,B)
 &\simeq H_i^{\mathcal S}(D,\omega\widehat\otimes(B^\vee)^\infty)^* .
\end{align*}
The groups are finite dimensional, the Schwartz homology is Hausdorff,
and $^*$ denotes its continuous dual. In degree zero restriction induces
\[
 \Hom^{\mathrm{cont}}_D(\omega,B^\infty)
 \xrightarrow{\ \sim\ }\Hom_{\mathfrak d,K_D}(\mathcal F,B).
\]
\end{theorem}
\begin{proof}
For any $B$ let $u_B$ be the map of relative complexes induced by
$\cF\otimes B^\vee\hookrightarrow\omega\widehat\otimes(B^\vee)^\infty$.
We first compute it for a simple $B=X\boxtimes X'$ using
Lemma~\ref{lem:external-products}. We order the groups and cancel the
matching characters as above so that $H$ is linear. Write $V=(X')^\vee$
and $E=(X^\vee)^\infty$. Duality on each product compact type gives
$B^\vee=X^\vee\boxtimes V$, with globalization $E\widehat\otimes V^\infty$.

Let $A_\bullet=C_\bullet(\mathfrak g,K;\cF\otimes X^\vee)$ and
$S_\bullet=C_\bullet(\mathfrak g,K;\omega\widehat\otimes E)$.
In the exterior algebra of $\mathfrak d/\mathfrak k_D$ place the $p$
target factors before the $q$ source factors. Taking $K$-invariants first
identifies $u_B$ with the map between the total complexes of
\[
 \Bigl(\textstyle\bigwedge^p\mathfrak p'\otimes A_q\otimes V\Bigr)^{K'}
 \longrightarrow
 \Bigl(\textstyle\bigwedge^p\mathfrak p'\otimes
       (S_q\widehat\otimes V^\infty)\Bigr)^{K'} .
\]
On the smooth side the $K$-averaging projector acts only on the source
chains. Its image splits off before completed tensoring. The two Lie
algebras commute, so the total differential is
$\partial_H+(-1)^p\partial_G$. Filter by target degree at most $p$.
The spectral sequences here are those of filtered vector spaces. We
check the topology when passing through a completed tensor product and
on the resulting joint homology.

Let $U_q=H_q(A_\bullet)=\Theta_q(X)$ and
$Z_q=H_q(S_\bullet)=H_q^{\mathcal S}(G,\omega\widehat\otimes E)$.
Write $L_q=\ker(\partial_G:S_q\to S_{q-1})$ and
$R_q=\partial_G S_{q+1}$. Proposition~\ref{prop:schwartz-finiteness}
gives closed boundaries. Hence both sequences
\[
 0\longrightarrow L_q\longrightarrow S_q
 \xrightarrow{\partial_G} R_{q-1}\longrightarrow0,\qquad
 0\longrightarrow R_q\longrightarrow L_q
 \longrightarrow Z_q\longrightarrow0
\]
are strict exact sequences of nuclear Fr\'echet spaces. They remain exact
after completed tensoring with $V^\infty$, tensoring with
$\bigwedge^p\mathfrak p'$ and taking $K'$-invariants. The first sequence
identifies the new cycles and, in degree $q+1$, the new boundaries. The
second identifies their quotient. Thus the map on first pages is
\[
 \Bigl(\textstyle\bigwedge^p\mathfrak p'\otimes U_q\otimes V\Bigr)^{K'}
 \longrightarrow
 \Bigl(\textstyle\bigwedge^p\mathfrak p'\otimes
       (Z_q\widehat\otimes V^\infty)\Bigr)^{K'} .
\]
Before taking $K'$-invariants, the term for a slot $Y\in\mathfrak p'$
sends $[z]\otimes v$ to $[Yz]\otimes v+[z]\otimes Yv$, with the sign
of that slot. The sum over the slots is $K'$-equivariant.
Indeed the target action preserves source cycles and boundaries, and
$Y[z]=[Yz]$ on $Z_q$ by Theorem~\ref{thm:compare}. The identity extends
to the completed tensor product by continuity. Thus the map on second
pages is
\[
 H_p(\mathfrak h,K';U_q\otimes V)\longrightarrow
 H_p(\mathfrak h,K';Z_q\widehat\otimes V^\infty).
\]
Theorem~\ref{thm:compare} identifies $U_q$ with the $K'$-finite vectors
in $Z_q$, so $U_q^\infty\simeq Z_q$ by Theorem~\ref{thm:cw}. The map
is therefore the isomorphism of finite-dimensional spaces in
Lemma~\ref{lem:second-group}. Both filtrations have at most
$\dim\mathfrak p'+1$ steps. Comparison gives isomorphisms on the
successive quotients of the filtrations on homology, hence on homology
itself, which is finite dimensional.

Now let $0\to B_1\to B\to B_2\to0$ be exact. Duality on each compact
type gives $0\to B_2^\vee\to B^\vee\to B_1^\vee\to0$. Globalization is
strict exact by Theorem~\ref{thm:cw}, $\omega$ is nuclear Fr\'echet, and
$K_D$-averaging is exact. Consequently we have an exact sequence of cones
\[
 0\longrightarrow\operatorname{Cone}(u_{B_2})\longrightarrow
 \operatorname{Cone}(u_B)\longrightarrow
 \operatorname{Cone}(u_{B_1})\longrightarrow0 .
\]
If both outer cones are acyclic, so is the middle cone. The corresponding
long exact sequence for the algebraic complexes gives finite dimensionality
of the middle homology from the two outer homologies. Induction along a
composition series now proves both assertions for every $B$. Naturality
follows from the definition of $u_B$ on chains.

To check Hausdorffness, let $C_\bullet$ be the smooth relative complex, let $Z_i(C)$
be its closed space of cycles and let $r_i=\dim H_i(C_\bullet)$. Choose
$s\colon\CC^{r_i}\to Z_i(C)$ lifting a basis of $H_i(C_\bullet)$. The map
\[
 C_{i+1}\oplus\CC^{r_i}\longrightarrow Z_i(C),
 \qquad (x,a)\longmapsto \partial x+s(a)
\]
is a continuous surjection of Fr\'echet spaces and hence open. The inverse
image of the boundaries is $C_{i+1}\oplus0$, a closed subspace. Thus the
boundaries are closed.

By Lemma~\ref{lem:ext-dual} on $D$, the transpose of $H_i(u_B)$ identifies
the dual of smooth joint homology with joint Ext. Since smooth joint
homology is finite dimensional and Hausdorff, all its linear functionals
are continuous. In degree zero its dual consists of the continuous invariant
functionals on $\omega\widehat\otimes(B^\vee)^\infty$. Under
Lemma~\ref{lem:smooth-pairing} the functional of $T:\omega\to B^\infty$
pulls back along $u_B$ to
\[
 f\otimes v\longmapsto\langle T(f),v\rangle,\qquad
 f\in\cF,\quad v\in B^\vee .
\]
Here $T(f)$ is $K_D$-finite, hence belongs to $B$. The identification in
Lemma~\ref{lem:ext-dual} has sign $+1$ in degree zero, so the resulting
intertwiner is exactly $T|_{\cF}$.
\end{proof}

\begin{corollary}\label{cor:products}
For every real reductive dual pair in the convention of \cite[\S1]{BS},
the algebraic and smooth occurrence graphs agree, as do both projections.
Restriction is an isomorphism on joint intertwiners with irreducible target.
\end{corollary}
\begin{proof}
Decompose the symplectic space into the orthogonal sum of the spaces
of the irreducible pairs, as in the reduction after
\cite[Theorem~1.3]{BS}. Pull back each member to the product of the
corresponding metaplectic covers. The kernel on each side consists of
signs $(\epsilon_j)_j$ with $\prod_j\epsilon_j=1$. It acts trivially on
the tensor product of the oscillators. On this product the Fock module
is $\bigotimes_j\cF_j$, and the smooth oscillator is
$\widehat\bigotimes_j\omega_j$ by the Schwartz space description.
A pulled back irreducible joint target has the form $\boxtimes_j B_j$
by Lemma~\ref{lem:external-products}, with the corresponding completed
tensor product for its globalization.

Write $D_j$ for the product of the two covering groups of the $j$th pair
and let $V_j=H_0(\mathfrak d_j,K_{D_j};\cF_j\otimes B_j^\vee)$.
The joint algebraic coinvariants on the product are $\bigotimes_j V_j$.
Indeed the defining relations are the sum of the spaces obtained by
imposing the relations of one factor in its own tensor slot. Each $V_j^*$
has dimension at most one by Lemma~\ref{lem:ext-dual} and
Theorem~\ref{thm:howe}. Thus $V_j$ is finite dimensional, and
Lemma~\ref{lem:ext-dual} identifies the joint algebraic Hom space with
\[
 \bigotimes_j V_j^*
 \simeq \bigotimes_j\Hom_{\mathfrak d_j,K_{D_j}}(\cF_j,B_j).
\]
Every elementary tensor of maps extends by Corollary~\ref{cor:quaternionic-occurrence}
and the completed projective tensor product. The extensions descend through
the two central kernels. Density of the polynomial tensors gives uniqueness.
Consequently the joint graphs agree. By Theorem~\ref{thm:howe} their
projections are the two individual occurrence sets in each model.
\end{proof}

\subsection{The total degree}
In the spectral sequence for joint homology the bound $d$ applies to the
source degree $q$. The total degree $p+q$ can exceed $d$. Take $G=G'=\GL_1(\RR)$ in the linear
model \eqref{pre:density}, where $d=0$ by Table~\ref{tab:pdall}. For the product
Lie algebra use the basis $D_0=(1,1)$ and $Y=(1,-1)$. The diagonal acts trivially,
so for the compact-invariant Gaussian $\phi(x)=e^{-\pi x^2}$ the smooth relative
chain $D_0\otimes\phi$ is a cycle. All boundaries are of the form
$-D_0\otimes Yf$ in degree one. The continuous functional
$\ell(f)=\int_{\RR}|x|^{-1/2}f(x)\,dx$ is invariant under the product group by
the substitution $y=g^{-1}xh$ in \eqref{pre:density}. Hence $\ell(Yf)=0$ while
$\ell(\phi)>0$. This cycle survives and Theorem~\ref{cor:joint} gives
$\operatorname{Ext}^1_{\mathfrak d,K_D}(\cF,\mathbf1\boxtimes\mathbf1)\ne0$.

\section{Exactness and the critical range in type~II}\label{sec:type-two}

We apply the uniform bound to the Euler--Poincar\'e characteristic. When all
positive degrees vanish, the alternating sum determines the composition
factors of the full lift. At the next smaller target rank only the first
homology can contribute a correction.

For $(\GL_a(F),\GL_b(F))$ over $F=\RR,\CC,\HH$ use \eqref{pre:density}.
For $a<b$ let $I_{a,b}(E)$ be normalized induction of $E\boxtimes\mathbf1_{b-a}$
from the standard $(a,b-a)$ parabolic $Q_a$. The normalizing factor
$\delta_{Q_a}^{1/2}$ is the square root of the absolute real determinant of
the adjoint action on the nilradical. Let $I_{a,a}(E)=E$ and $I_{a,b}(E)=0$
for $a>b$. We recall the formula of Geng and Xue in the Grothendieck group
of the Casselman--Wallach category.

\begin{theorem}\label{ep:gx}
For every Casselman--Wallach representation $E$ of $\GL_a(F)$,
\[
 \sum_{j\ge0}(-1)^j[Z_j(E)]=[I_{a,b}(E)].
\]
\end{theorem}
\begin{proof}
\cite[Theorem~1.2 with $t=n$, version~2]{GX}.
\end{proof}

Here $E$ is the coefficient in the tensor product. The norm character
$\nu$ of \cite[\S4]{GX} agrees with $d$ of \eqref{pre:density}. On a diagonal
entry this is the absolute value over $\RR$, its square over $\CC$ and
the square of the reduced norm over $\HH$. The characters agree on
elementary matrices as well. Thus the source action is by $g^{-1}x$ and
the target action by $xh$, with exactly the factors of \eqref{pre:density}.

\begin{corollary}\label{ep:threshold}
Let $E$ be a Casselman--Wallach coefficient of $\GL_a(F)$, with
$F=\RR,\CC,\HH$. Write $A^{\mathrm{ss}}$ for the direct sum of the simple
factors of $A$ with multiplicities. The functor $E\mapsto Z_0(E)$ is exact
if and only if $b\ge2a-1$. In this range $Z_i(E)=0$ for $i>0$ and
$Z_0(E)^{\mathrm{ss}}\simeq I_{a,b}(E)^{\mathrm{ss}}$. In particular,
$Z_0(E)\simeq I_{a,b}(E)$ whenever this induction is irreducible.
For $a\ge2$ and $b=2a-2$, one has $Z_i(E)=0$ for $i>1$, and
\[
 Z_0(E)^{\mathrm{ss}}\simeq
 I_{a,b}(E)^{\mathrm{ss}}\oplus Z_1(E)^{\mathrm{ss}} .
\]
\end{corollary}
\begin{proof}
The entries for $d$ in the last three rows of Table~\ref{tab:pdall} vanish
precisely for
$b\ge2a-1$. Indeed for $\RR$ this means $\lceil b/2\rceil\ge a$,
for $\CC$ it means $(2a-b)_+\le1$, and for $\HH$ it means
$\binom{(2a-b)_+}{2}=0$. At $b=2a-2$ the three entries are one.
Corollary~\ref{cor:smooth-bound} now gives the criterion for exactness and
both vanishing statements. It also gives an irreducible $E$ with $Z_1(E)\ne0$
at $b=2a-2$. In the two ranges the identity of Theorem~\ref{ep:gx} becomes
\[
 [Z_0(E)]=[I_{a,b}(E)]\quad (b\ge2a-1),\qquad
 [Z_0(E)]=[I_{a,b}(E)]+[Z_1(E)]\quad (b=2a-2).
\]
Comparing the multiplicities of each simple constituent gives the stated
isomorphisms of semisimplifications. If $b\ge2a-1$ and the induction is
irreducible, $Z_0(E)$ has length one and is isomorphic to $I_{a,b}(E)$.
\end{proof}

\begin{corollary}\label{thm:critical-trivial}
For $(\GL_a(F),\GL_{2a-2}(F))$ with $a\ge2$ and $F=\RR,\CC$ or $\HH$,
use the half-density action \eqref{pre:density}. Then
\[
 \dim Z_1(\mathbf1)=\infty,\qquad Z_1(\mathbf1)^{K'}=0,\qquad
 Z_j(\mathbf1)=0\quad(j>1).
\]
The full lift $Z_0(\mathbf1)$ is reducible and indecomposable.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:compare} we have
$Z_1(\mathbf1)_{K'\text{-finite}}\simeq\Theta_1(\mathbf1)$.
The independent classes $[f^m z]$ of Lemma~\ref{lem:critical-cycles}
give infinite dimension. Every fixed vector is $K'$-finite, and
$2a-2\ge a$, so Lemma~\ref{lem:target-invariants} gives
$Z_1(\mathbf1)^{K'}=\Theta_1(\mathbf1)^{K'}=0$.
Corollary~\ref{ep:threshold} gives the
vanishing for $j>1$ and the length identity
\[
 \operatorname{length} Z_0(\mathbf1)
 =\operatorname{length} I_{a,2a-2}(\mathbf1)
   +\operatorname{length} Z_1(\mathbf1).
\]
Both summands are positive. For $a=2$ the induction term is the trivial
representation itself. This proves reducibility.

If $Z_0(\mathbf1)$ were a direct sum of two nonzero modules, finite
length would give an irreducible quotient of each summand. Composing
with the projections and the quotient $\omega\to Z_0(\mathbf1)$ would
give two joint quotient maps with trivial source. By
Theorem~\ref{thm:howe} the two targets must be isomorphic. After
identifying them, the maps are linearly independent since they vanish
on opposite summands. This contradicts the multiplicity bound in the
same theorem. The character changes in \eqref{eq:twist} preserve both
uniqueness and multiplicity.
\end{proof}

\section{Failure of higher Howe duality}\label{sec:unitary-example}

We compute the last nonzero lift in Theorem~\ref{thm:intro-unitary} and identify it
with the socle of the ordinary lift by cap product with a power of the K\"ahler form.
Let $n\ge2$ and let
\[
 (G,G')=(\UU(n,n),\UU(1,1)),\qquad
 K=\UU(n)\times\UU(n),\qquad K'=\UU(1)\times\UU(1).
\]
We take the trivial source coefficient. The maximum in $h_{n,n}(1)$
is attained at $(n-1,n)$ and $(n,n-1)$. Thus each rectangular list
contributes $d_0=n(n-1)$ and Table~\ref{tab:pdall} gives $d=2d_0$.

\subsection{The polynomial action and the ordinary lift}

Let $E=\CC^n$ be the defining module of the first source compact
factor and $F=(\CC^n)^*$ the dual defining module of the second.
As in Section~\ref{sec:symbols} we first take $s>0$. The Fock space is
$\cF=\CC[x_i,y_i,x'_i,y'_i:1\le i\le n]$.
We abbreviate each list of variables by its letter. Write $\CC_{(u,v)}$
for the character $(t_1,t_2)\mapsto t_1^u t_2^v$ of $K'$. The generators
transform as follows.
\[
\begin{array}{c|cccc}
 &x&y&x'&y'\\ \hline
 K&E&F&E^*&F^*\\
 K'\text{ weight}&(1,0)&(-1,0)&(0,-1)&(0,1)
\end{array}
\]
Both members admit linear splittings by the even dimensions of their
partners. The determinant of the space of generators is trivial on
$K\times K'$. The vacuum character has half its differential, hence is
trivial on this connected compact group. We use this normalization.

Let $e_{ij}$ and $e'_{ij}$ be the matrix units in positions $(i,n+j)$
and $(n+j,i)$ of $\mathfrak{gl}_{2n}(\CC)$ for $1\le i,j\le n$. They give
bases of the two summands $E\otimes F$ and $E^*\otimes F^*$ of
$\mathfrak p$. We also use them as exterior generators. After scaling
the polynomial coordinates their actions are
\begin{equation}\label{eq:unitary-source}
 X^+_{ij}=x_i y_j-\partial_{x'_i}\partial_{y'_j},\qquad
 X^-_{ij}=x'_i y'_j-\partial_{x_i}\partial_{y_j}.
\end{equation}
Indeed the compact types and the degrees of the two terms give
$a x_i y_j+b\partial_{x'_i}\partial_{y'_j}$ and
$c x'_i y'_j+d_1\partial_{x_i}\partial_{y_j}$. With $E_{ik}$ denoting
a matrix unit, the bracket is
$[e_{ij},e'_{kl}]=\delta_{jl}E_{ik}-\delta_{ik}E_{n+l,n+j}$.
For $j=l$ and $i\ne k$, comparing the bracket of the operators with
the action of $E_{ik}$ gives
\[
 -a d_1 x_i\partial_{x_k}+bc\,x'_k\partial_{x'_i}
 =x_i\partial_{x_k}-x'_k\partial_{x'_i}.
\]
Thus $a d_1=bc=-1$. Replacing $x,x'$ by $a x,c x'$ gives
\eqref{eq:unitary-source}.

Let $p_x=\sum_i x_i x'_i$ and $p_y=\sum_j y_j y'_j$.

\begin{lemma}\label{lem:unitary-ordinary}
For every $r\ge0$ the classes of $p_x^r$ and $p_y^r$ in $\Theta_0(\mathbf1)$ are nonzero.
\end{lemma}
\begin{proof}
Let $P=\sum_i\partial_{x_i}\partial_{x'_i}
+\sum_j\partial_{y_j}\partial_{y'_j}$ and let $\ell(f)=(\exp(P)f)(0)$.
The exponential is a finite sum on each polynomial. The two contractions
are $K$-invariant. Since $[P,x_i]=\partial_{x'_i}$ commutes with $P$,
we obtain $\ell(x_i f)=\ell(\partial_{x'_i}f)$. The same identity holds
with primes interchanged and with $y$ in place of $x$. Applying it twice
gives
\[
 \ell(x_i y_j f)=\ell(\partial_{x'_i}\partial_{y'_j}f),\qquad
 \ell(x'_i y'_j f)=\ell(\partial_{x_i}\partial_{y_j}f).
\]
Thus $\ell$ kills the degree-one boundaries by \eqref{eq:unitary-source}.
The same identity for $x_i$ gives
\[
 \ell(p_x^{r+1})=\sum_i\ell\bigl(\partial_{x'_i}(x'_i p_x^r)\bigr)
 =(n+r)\ell(p_x^r),
\]
since $p_x^r$ is homogeneous of degree $r$ in $x'$. The calculation for $p_y$ is
identical. Since $\ell(1)=1$, we have
$\ell(p_x^r)=\ell(p_y^r)=\prod_{a=0}^{r-1}(n+a)\ne0$.
\end{proof}

\subsection{The two components of the symbol calculation}

Let $R=\CC[x_1,\ldots,x_n,y_1,\ldots,y_n]$ and let
$\mathcal K_\bullet$ be the Koszul complex over $R$ with
$\partial e_{ij}=x_i y_j$. The common zero set of these monomials
is the union of the two $n$-planes $x=0$ and $y=0$. We write
$\CC[x]$ and $\CC[y]$ for the polynomial rings in the indicated variables.

\begin{lemma}\label{lem:unitary-ann}
Let $\overline R=R/(x_i y_i:1\le i\le n)$.
Projection onto the exterior coordinate of all off-diagonal generators,
in a fixed order, induces a vector space isomorphism
\[
 H_{d_0}(\mathcal K_\bullet)
 \simeq\operatorname{Ann}_{\overline R}(x_i y_j:i\ne j)
 =(x_1\cdots x_n)\CC[x]\oplus(y_1\cdots y_n)\CC[y].
\]
All homology in higher degrees vanishes.
\end{lemma}
\begin{proof}
The diagonal monomials form a regular sequence since they have disjoint
sets of variables. Augment their Koszul resolution to $\overline R$ and
tensor with the bounded free Koszul complex on the off-diagonal monomials.
This gives a quasi-isomorphism onto a complex of length $n^2-n=d_0$.
Its last term is a copy of $\overline R$, and its last cycles are exactly
the indicated annihilator.

The monomials not divisible by any $x_i y_i$ form a basis of $\overline R$.
Multiplication by a fixed monomial sends distinct basis elements to
distinct monomials or to zero. Thus we can test the annihilator one
monomial at a time. Let $A,B$ be the sets of indices of its $x$ and $y$
variables. They are disjoint. The condition is
\[
 i\ne j\quad\Longrightarrow\quad i\in B\ \text{or}\ j\in A .
\]
If $i\in A$, then $i\notin B$, so every $j\ne i$ belongs to $A$.
Thus $A$ is the full set. If $A$ is empty, choosing $j\ne i$ for each
$i$ shows that $B$ is the full set. Both possibilities give monomials
in the annihilator.
\end{proof}

Eliminating the diagonal equations singles out a basis and does not
preserve $K$. To compute its action, we construct representatives in the
original complex. Order the factors in each wedge by increasing index.
For a fixed column $j$ and a fixed row $i$ let
\[
 u_j=\sum_{i=1}^n(-1)^{i-1}x_i
       \bigwedge_{k\ne i}e_{kj},\qquad
 v_i=\sum_{j=1}^n(-1)^{j-1}y_j
       \bigwedge_{l\ne j}e_{il}.
\]
Let $Z_x=u_1\wedge\cdots\wedge u_n$ and
$Z_y=v_1\wedge\cdots\wedge v_n$.

\begin{lemma}\label{lem:unitary-koszul}
The cycles $Z_x,Z_y$ give the decomposition
\[
 H_{d_0}(\mathcal K_\bullet)=\CC[x]Z_x\oplus\CC[y]Z_y .
\]
Their lines have respective $K$-characters
$(\det E)^n(\det F)^{n-1}$ and $(\det E)^{n-1}(\det F)^n$.
\end{lemma}
\begin{proof}
On column $j$ the differential is $y_j$ times contraction by $x$.
The factor $u_j$ is the contraction of the column volume by $x$,
so a second contraction is zero. The rows give the same argument for
$v_i$. To obtain the exterior coordinate of all off-diagonal slots
in $Z_x$, column $j$ must omit precisely $e_{jj}$. The resulting
coefficient is $\pm x_1\cdots x_n$. Similarly $Z_y$ has coefficient
$\pm y_1\cdots y_n$. Lemma~\ref{lem:unitary-ann} now gives the
decomposition.

The first compact factor acts on each $u_j$ by $\det E$, since
the alternating map $\det E\to E\otimes\bigwedge^{n-1}E$ is equivariant.
To compute the second character, evaluate at $0\ne x\in E^*$.
Then $Z_x(x)$ spans $\det(\ker x\otimes F)$, on which the second
factor acts by $(\det F)^{n-1}$. This holds on a dense open set,
hence as a polynomial identity. Interchanging rows and columns gives
the asserted character of $Z_y$.
\end{proof}

Let $\mathcal K'_\bullet,Z'_x,Z'_y$ be the corresponding objects
in the primed variables and exterior generators. In the relative
complex $C_\bullet=C_\bullet(\mathfrak g,K;\cF)$ consider
\[
 v_m^+=p_x^m Z_x\wedge Z'_x,\qquad
 v_m^-=p_y^m Z_y\wedge Z'_y,\qquad m\ge0 .
\]
Here products of polynomial coefficients are understood in the
exterior products.

\begin{lemma}\label{lem:unitary-graded}
For the filtration of Lemma~\ref{lem:top-survival}, the symbols of
$v_m^+$ and $v_m^-$ form a basis of $H_d(\gr C_\bullet)$.
Their $K'$-weights are $(m+n,-m-n)$ and $(-m-n,m+n)$, respectively.
\end{lemma}
\begin{proof}
The two lists use disjoint variables. Exactness of compact invariants,
the K\"unneth formula over $\CC$ and Lemma~\ref{lem:unitary-koszul} give
\[
 H_d(\gr C_\bullet)
 =\bigl(H_{d_0}(\mathcal K_\bullet)\otimes H_{d_0}(\mathcal K'_\bullet)\bigr)^K .
\]
The primed generating lines have the inverse characters of the
unprimed ones. In particular the determinants in $Z_x\wedge Z'_y$
give the character $\det E\,(\det F)^{-1}$. In the mixed term
$\CC[x]Z_x\otimes\CC[y']Z'_y$, the scalar circle of the first
$\UU(n)$ has weight $m+n$ in $x$-degree $m$. In the other mixed
term it has weight $-m-n$ in $x'$-degree $m$. Both invariant spaces
are zero.

For the $x,x'$ term the determinant characters cancel. The invariants
in polynomial bidegree $(j,k)$ identify with
$\Hom_{\UU(n)}(S^k E,S^j E)$. This space is zero for $j\ne k$ and
is spanned by the identity for $j=k$, represented up to scalar by
$p_x^j$. The $y,y'$ term gives $p_y^j$ in the same way with $F$.
The exterior generators have trivial $K'$-action. Counting the
polynomial variables gives the indicated weights.
\end{proof}

\begin{lemma}\label{lem:unitary-lift}
The chains $v_m^\pm$ are cycles and their classes form a basis of
$\Theta_d(\mathbf1)$. In particular, as a $K'$-module,
\[
 \Theta_d(\mathbf1)=
 \bigoplus_{k\ge n}\bigl(\CC_{(k,-k)}\oplus\CC_{(-k,k)}\bigr).
\]
\end{lemma}
\begin{proof}
The multiplication part of the differential vanishes on the cycles
of the two Koszul complexes. In \eqref{eq:unitary-source} each
derivative term differentiates in $y$ or $y'$ on the positive branch
and in $x$ or $x'$ on the negative branch. It therefore vanishes as
well. For $v_m^+$ take $y=y'=0$ and $x=x'=(1,0,\ldots,0)$, and for $v_m^-$
interchange $x$ and $y$ throughout. At the indicated point of the zero
fibre the leading term is nonzero. Lemma~\ref{lem:top-survival} gives
nonzero classes. Their distinct weights imply linear independence.

Let $c\in F_s C_d$ be any cycle. By Lemma~\ref{lem:unitary-graded}
there is a linear combination $v$ of the displayed cycles in filtration
degree $s$ whose symbol represents the class of the symbol of $c$.
Thus $\gr_s(c-v)=\partial_{\gr}\bar u$ for some
$\bar u\in\gr_s C_{d+1}$. Choose $u\in F_s C_{d+1}$ lifting $\bar u$.
Then $c-v-\partial u$ is a cycle in $F_{s-1}C_d$. Repeating this step
terminates since $F_s C_d=0$ for $s<2d$. This proves spanning.
\end{proof}

\subsection{The two discrete series}

Let $D_{2n}^+$ and $D_{2n}^-$ denote the discrete series modules of $\UU(1,1)$
with trivial central character and extremal $K'$-weights $(n,-n)$
and $(-n,n)$, respectively. On the circle
$\operatorname{diag}(t,t^{-1})$ in $\mathrm{SU}(1,1)$ these are the
lowest weight $2n$ and the highest weight $-2n$.

\begin{theorem}\label{thm:unitary-top}
For $(\UU(n,n),\UU(1,1))$ with $n\ge2$ and trivial vacuum character,
let $d=2n(n-1)$. Then
\[
 \Theta_0(\mathbf1)\ne0,\qquad
 \Theta_d(\mathbf1)\simeq D_{2n}^+\oplus D_{2n}^-,\qquad
 \Theta_i(\mathbf1)=0\quad(i>d).
\]
The smooth lift in degree $d$ is $(D_{2n}^+)^\infty\oplus(D_{2n}^-)^\infty$.
In particular the last nonzero lift has two inequivalent irreducible quotients.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:unitary-ordinary} gives the first assertion and
Theorem~\ref{thm:pdall} gives the vanishing above degree $d$.
Write $w_m^\pm=[v_m^\pm]$. The noncompact roots of the target
are $\pm(1,-1)$. By Lemma~\ref{lem:unitary-lift} the weights
$(n-1,1-n)$ and $(1-n,n-1)$ are absent. Thus the spans of the $w_m^+$
and of the $w_m^-$ are separately stable. The target center acts
trivially on both.

Choose root operators $R_+,R_-$ and the diagonal element
$H=\operatorname{diag}(1,-1)$ in the target $\mathfrak{sl}_2$,
with $[R_+,R_-]=H$. On the polynomial space we may take
\[
 R_+=p_x-\sum_j\partial_{y_j}\partial_{y'_j},\qquad
 R_-=p_y-\sum_i\partial_{x_i}\partial_{x'_i}.
\]
Indeed the source compact invariants of the required weights and
degrees give the two terms in each formula. For example,
\[
 \left[A p_x+B\sum_j\partial_{y_j}\partial_{y'_j},X^+_{kl}\right]
 =(A+B)x_k\partial_{y'_l}.
\]
The two actions commute, so $B=-A$. Interchanging $x$ and $y$ and
transposing the source indices gives the other sign. For a pair of variables $u,v$ the identity
$[uv,-\partial_u\partial_v]=1+u\partial_u+v\partial_v$
shows that the scalar terms $n$ and $-n$ cancel in $[R_+,R_-]$.
The remaining operator counts the total $x,x'$ degree minus the total
$y,y'$ degree, which is $H$. Thus reciprocal rescaling of the root
vectors gives the displayed formulas.

The target acts only on polynomial coefficients. Consequently
$R_+w_m^+=w_{m+1}^+$ and $R_-w_m^-=w_{m+1}^-$, while the missing
weights give $R_-w_0^+=R_+w_0^-=0$. Since
$H w_m^\pm=\pm(2n+2m)w_m^\pm$, commuting the opposite root through
$m$ factors gives, for $m\ge1$,
\[
 R_-w_m^+=-m(2n+m-1)w_{m-1}^+,\qquad
 R_+w_m^-=-m(2n+m-1)w_{m-1}^- .
\]
Indeed $[R_-,R_+^m]=-\sum_{j=0}^{m-1}R_+^{m-1-j}H R_+^j$,
so the first coefficient is $-\sum_{j=0}^{m-1}(2n+2j)$. Interchanging
the roots replaces $H$ by $-H$. All these coefficients are nonzero. A nonzero submodule of
either branch contains a weight line, hence the extremal line and then
every weight line in that branch. This proves irreducibility. The
lowest and highest weights identify the two modules. To see the discrete series normalization,
consider the holomorphic disc model of weight $2n$ with measure
$(1-|z|^2)^{2n-2}\,dx\,dy$, where $z=x+iy$. For
$g^{-1}=\left(\begin{smallmatrix}a&b\\c&d'\end{smallmatrix}\right)$
in $\mathrm{SU}(1,1)$ the action is
\[
 f(z)\longmapsto(cz+d')^{-2n} f\bigl((az+b)/(cz+d')\bigr).
\]
For $w=(az+b)/(cz+d')$ we have
$1-|w|^2=(1-|z|^2)/|cz+d'|^2$ and $|dw/dz|^2=|cz+d'|^{-4}$.
Thus the action preserves the weighted norm. The monomials have
weights $-2n-2m$. Differentiating along the two root spaces gives,
up to scalar, $\partial_z$ and $z^2\partial_z+2nz$. The constant
therefore generates all the monomials. Its normalized matrix coefficient at
$\left(\begin{smallmatrix}\cosh t&\sinh t\\\sinh t&\cosh t\end{smallmatrix}\right)$
is $(\cosh t)^{-2n}$ by evaluation at zero. Its square is integrable
against the Cartan density $\sinh(2t)\,dt$ on $t\ge0$. This gives the
negative branch, and complex conjugation gives the positive one.
The even weights make $-I$ act trivially, so both extend to $\UU(1,1)$
with trivial central character. They are $D_{2n}^-$ and $D_{2n}^+$,
respectively. Reversing the sign of the additive character exchanges
the branches.

Finally Theorem~\ref{thm:compare} identifies the sum with the $K'$-finite
vectors of $Z_d(\mathbf1)$. Theorem~\ref{thm:cw} gives the asserted
decomposition of the smooth lift.
\end{proof}

\subsection{Cap product and the socle of the ordinary lift}

Let $\alpha_{ij},\beta_{ij}$ be the basis of $\mathfrak p^*$ dual to
$e_{ij},e'_{ij}$. Let $\kappa=\sum_{i,j}\alpha_{ij}\wedge\beta_{ij}$.
It vanishes on each summand of $\mathfrak p$ and pairs the two summands by
$\kappa(e_{ij},e'_{kl})=\operatorname{tr}(e_{ij}e'_{kl})=\delta_{ik}\delta_{jl}$.
This is the complexified invariant K\"ahler form of $G/K$ scaled to give the trace
pairing. It is a relative cocycle since $[\mathfrak p,\mathfrak p]\subseteq\mathfrak k$.

For a covector $\alpha$ let $\iota_\alpha$ be exterior contraction, with
$\iota_{\alpha\wedge\beta}=\iota_\beta\iota_\alpha$. On
$C_r=(\bigwedge^r\mathfrak p\otimes\cF)^K$ the boundary is
\[
 \partial=\sum_{i,j}\bigl(\iota_{\alpha_{ij}}\otimes X^+_{ij}
                         +\iota_{\beta_{ij}}\otimes X^-_{ij}\bigr).
\]
Contractions by covectors anticommute, so $\iota_\kappa$ commutes with $\partial$.
It preserves $K$-invariants and commutes with the target action on $\cF$.
Thus $\iota_\kappa^a=\iota_{\kappa^a}$ induces the cap product
$\kappa^a\cap-\colon\Theta_r(\mathbf1)\to\Theta_{r-2a}(\mathbf1)$ for $0\le2a\le r$.

\begin{lemma}\label{lem:unitary-cap-cycles}
Let $\varepsilon=(-1)^{d_0(d_0-1)/2}$, where $d_0=n(n-1)$. For every $m\ge0$ we have
\[
 \frac{\kappa^{d_0}}{d_0!}\cap v_m^+=\varepsilon p_x^{m+n},\qquad
 \frac{\kappa^{d_0}}{d_0!}\cap v_m^-=\varepsilon p_y^{m+n}
\]
in $C_0=\cF^K$.
\end{lemma}
\begin{proof}
Let $I,J$ be lists of $d_0$ distinct pairs of indices, ordered by column and then
by row. Let $e_I$ and $e'_J$ be the corresponding exterior products. Expanding
$\kappa^{d_0}/d_0!$ gives one term for each set of $d_0$ pairs. Moving all
$\beta$'s past the subsequent $\alpha$'s introduces $d_0(d_0-1)/2$ transpositions.
Evaluation on $e_I\wedge e'_J$ therefore gives $\varepsilon$ if $I=J$ and zero
otherwise.

In $Z_x\wedge Z'_x$ the two lists agree precisely when the two factors for
each column $j$ omit the same row $i$. The two signs $(-1)^{i-1}$ then cancel
and the coefficient from that column is $x_i x'_i$. Summing independently in
the $n$ columns gives $\varepsilon\prod_{j=1}^n(\sum_i x_i x'_i)=\varepsilon p_x^n$.
For $Z_y\wedge Z'_y$ order the pairs by row and then by column in both lists.
Each row must omit the same column $j$ in both factors and contributes
$\sum_j y_j y'_j=p_y$. Multiplication by $p_x^m$ and $p_y^m$ gives the two formulas.
\end{proof}

We recall the computation of Paul and Tan for the trivial source representation.
Let $\theta(\mathbf1)$ denote the irreducible quotient of the ordinary lift.

\begin{proposition}\label{prop:unitary-paul-tan}
For $(\UU(n,n),\UU(1,1))$ with $n\ge2$ and trivial vacuum character,
the Howe quotient $\cF/\mathfrak g\cF$ for the trivial representation has
each $K'$-type $\CC_{(k,-k)}$, $k\in\mathbb Z$, with multiplicity one and no others.
It contains submodules $V^+\simeq D_{2n}^+$ and $V^-\simeq D_{2n}^-$.
The quotient by $V^+\oplus V^-$ is $\theta(\mathbf1)$, of dimension $2n-1$,
with $K'$-types $\CC_{(k,-k)}$ for $1-n\le k\le n-1$.
\end{proposition}
\begin{proof}
Paul and Tan \cite[Lemma~3.5 and Theorem~3.6, pp.~366--368]{PT99} with $p=q=n$.
\end{proof}

For a target Harish--Chandra module $M$ let $\operatorname{soc}M$ be the sum of
its irreducible submodules.

\begin{theorem}\label{thm:unitary-cap}
For $(\UU(n,n),\UU(1,1))$ with $n\ge2$ and trivial vacuum character, let
$d_0=n(n-1)$ and let $\kappa$ be the invariant form normalized by the trace pairing.
Cap product gives an isomorphism of target Harish--Chandra modules
\[
 D_{2n}^+\oplus D_{2n}^-\simeq\Theta_{2d_0}(\mathbf1)
 \xrightarrow[\ \sim\ ]{\ \kappa^{d_0}\cap-\ }\operatorname{soc}\Theta_0(\mathbf1)
\]
and an exact sequence
\[
 0\longrightarrow\Theta_{2d_0}(\mathbf1)
 \xrightarrow{\ \kappa^{d_0}\cap-\ }\Theta_0(\mathbf1)
 \longrightarrow\theta(\mathbf1)\longrightarrow0,
 \qquad \dim\theta(\mathbf1)=2n-1.
\]
For every $0\le j\le d_0$ the map
$\kappa^{d_0-j}\cap-\colon\Theta_{2d_0}(\mathbf1)\to\Theta_{2j}(\mathbf1)$
is injective.
\end{theorem}
\begin{proof}
By Lemmas~\ref{lem:unitary-cap-cycles} and~\ref{lem:unitary-ordinary}, the two
extremal classes $[v_0^+]$ and $[v_0^-]$ map to the nonzero classes
$\varepsilon d_0![p_x^n]$ and $\varepsilon d_0![p_y^n]$. By
Theorem~\ref{thm:unitary-top} they generate inequivalent irreducible summands.
The map is injective on each summand and their images have zero intersection.

Since $K$ is connected, $\mathfrak k\cF$ is the sum of the nontrivial $K$-isotypic
components. Taking $K$-invariants in the action map
$\mathfrak p\otimes\cF\to\mathfrak p\cF$ gives
$\partial C_1=(\mathfrak p\cF)^K$ by exactness. Thus
\[
 \Theta_0(\mathbf1)=\cF^K/(\mathfrak p\cF)^K
 \simeq\cF/(\mathfrak k\cF+\mathfrak p\cF)=\cF/\mathfrak g\cF.
\]
For $p=q=n$ the vacuum weight $((p-q)/2,-(p-q)/2)$ in the model of
Paul and Tan is $(0,0)$ as in ours. With
$(x,x',y,y')=(z,\bar z,w,\bar w)$ the source operators in
\eqref{eq:unitary-source} and the target operators $R_+,R_-$ are
$S_{ij},T_{ij}$ and $E,F$ of \cite[(3.3), p.~363]{PT99}.
Negative transposition on the second compact block changes the basis
but preserves $\mathfrak k\cF$. Multiplicity one in
Proposition~\ref{prop:unitary-paul-tan} identifies the image lines of weights $(n,-n)$ and $(-n,n)$
with the extremal lines of $V^+$ and $V^-$. They generate $V^+\oplus V^-$,
which proves the exact sequence.

An irreducible submodule not contained in $V^+\oplus V^-$ would map isomorphically onto
$\theta(\mathbf1)$. It would contain the unique weight-zero line $\CC[1]$.
But the formula for $R_+$ in the proof of Theorem~\ref{thm:unitary-top} gives
$R_+^n[1]=[p_x^n]\ne0$, of weight $(n,-n)$ absent from $\theta(\mathbf1)$.
This proves the assertion about the socle. Finally,
\[
 \kappa^{d_0}\cap-=(\kappa^j\cap-)\circ(\kappa^{d_0-j}\cap-)
\]
on $\Theta_{2d_0}(\mathbf1)$. Since the composite is injective, so is
$\kappa^{d_0-j}\cap-$, including the identity for $j=d_0$.
For the opposite sign of the additive character, complex conjugation exchanges the two
series and interchanges $e_{ij}$ and $e'_{ij}$. It therefore takes $\kappa$ to $-\kappa$,
so the same conclusions hold.
\end{proof}

\end{document}